\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage[a4paper,textwidth=159mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{enumitem,booktabs,xcolor}
\definecolor{ink}{RGB}{10,72,86}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,
 pdftitle={Joint Sato-Tate for Elliptic Curves over Arbitrary Number Fields},
 pdfauthor={Wenxuan Chen},pdfsubject={Number theory and arithmetic geometry},
 pdfkeywords={Elliptic curves, Sato-Tate conjecture, strong Tate conjecture, Frobenius, algebraic cycles, number fields}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\OO}{\mathcal O}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathbb F}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\ve}{\varepsilon}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\CH}{CH}

\DeclareMathOperator{\gr}{gr}

\newcommand{\oaurl}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/build/main.tex}
\newcommand{\oapdf}{https://raw.githubusercontent.com/openai/math/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}
\newcommand{\HH}{\mathbb H}
\DeclareMathOperator{\id}{id}

\newcommand{\oasrc}[3]{\href{\oapdf\#page=#3}{p.~#3, \ifnum#1=#2 line~#1\else lines~#1--#2\fi}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip10pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip9pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\title[Joint Sato--Tate over arbitrary number fields]{%
Joint Sato--Tate for elliptic curves\\
over arbitrary number fields}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{20 December 2026}

\begin{document}
\begin{abstract}
\normalsize
Let $D$ be a number field. We prove the joint Sato--Tate law for
any finite family of pairwise geometrically nonisogenous elliptic
curves over $D$ without complex multiplication, in every Frobenius
class of a finite Galois extension of $D$. For each fixed nonconstant
product of symmetric power characters the sum over prime ideals of
norm at most $x$ is $O(\sqrt{x}\log(2x))$. We deduce the strong
Tate conjecture in every codimension for an abelian variety over $D$
which over an algebraic closure is isogenous to a product of elliptic
curves, allowing complex multiplication and arbitrary multiplicities.
The proof uses the arithmetic intersection theory of OpenAI.
At two places with different Frobenius fields we compare the ranks
of the same maps from sections to jets. The comparison rules out a
circle as the connected group of rotations for a curve without
complex multiplication.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Let $E$ be an elliptic curve without complex multiplication over a
number field $D$. At a place $v$ of good reduction write
\[
 q_v=\mathrm N v,\qquad
 a_v(E)=q_v+1-\#E(\F_{q_v}),\qquad
 z_v(E)=\frac{a_v(E)}{2\sqrt{q_v}} .
\]
We prove that the $z_v(E)$ have the semicircle distribution over
$D$. We allow any signature of $D$ and any field of definition
of the geometric isogeny class of $E$. We also prove independence
for any number of geometrically nonisogenous curves, including on
restricting the primes to a Frobenius class.

Two issues arise already for a single $E$. A rational prime can
permute the conjugates of its equation. Even when the prime splits
completely in a field of definition of all the data, knowing the
trace of a rotation does not specify its axis. Our main local
argument compares two such primes. It uses the difference between
their Frobenius fields to exclude a common circle of rotations.
We describe the comparison below.

\subsection{Main results}
Throughout, finite lists of curves, representations and fields are
fixed. Put
\[
 d\mu(z)=\frac{2}{\pi}\sqrt{1-z^2}\,dz\quad(-1\le z\le 1),
 \qquad
 U_m(\cos\theta)=\frac{\sin((m+1)\theta)}{\sin\theta},
\]
with the continuous values at the endpoints. The prime counting
function $\pi_D(x)$ counts finite places of $D$ of norm at most $x$.

\begin{theorem}[Joint Sato--Tate]\label{thm:joint}
Let $D$ be any number field and let $E_1,\ldots,E_h$ over $D$ be
pairwise nonisogenous over $\Qbar$, all without complex multiplication.
Let $L/D$ be a finite Galois extension, $C$ a conjugacy class in
$G=\Gal(L/D)$, and $S$ a finite set containing the bad and ramified
places. Write $\Frob_v$ for arithmetic Frobenius. For nonnegative
integers $m_i$, at least one positive,
\begin{equation}\label{in:moments}
 \sum_{\substack{q_v\le x,\ v\notin S\\\Frob_v\in C}}
       \prod_{i=1}^h U_{m_i}(z_v(E_i))
       \ll_{D,E_i,L,S,m_i} \sqrt x\log(2x).
\end{equation}
For every continuous $f$ on $[-1,1]^h$,
\begin{equation}\label{in:law}
 \lim_{x\to\infty}\frac{1}{\pi_D(x)}
 \sum_{\substack{q_v\le x,\ v\notin S\\\Frob_v\in C}}
 f(z_v(E_1),\ldots,z_v(E_h))
    =\frac{|C|}{|G|}\int f\,d\mu^{\otimes h}.
\end{equation}
\end{theorem}

For a smooth projective variety $X/D$ we use
$H^d(X)=H^d_{\mathrm{\acute et}}(X_{\Qbar},\Q_\ell)$ and write
$\Gamma_D=\Gal(\Qbar/D)$. The incomplete $L$-function uses
geometric Frobenius on cohomology. We omit a sufficiently large
finite set $S$, including all places above $\ell$. Write
$\CH^j_{\rm hom}(X/D)$ for the group of cycles of codimension $j$
defined over $D$, modulo homological equivalence. Ranks are taken
over $\Q$.

\begin{theorem}[Strong Tate]\label{thm:tate}
Let $A$ be an abelian variety over any number field $D$. Suppose that
over $\Qbar$ it is isogenous to a product of elliptic curves.
The curves may have complex multiplication and arbitrary
multiplicities. For every $0\le j\le \dim A$,
\begin{equation}\label{in:pole}
 -\ord_{s=j+1} L^S(H^{2j}(A),s)
   =\dim_{\Q_\ell} H^{2j}(A)(j)^{\Gamma_D}
   =\rank\CH^j_{\rm hom}(A/D).
\end{equation}
In every degree $d$, the quotient
$L^S(H^d(A),s+d/2)/\zeta_D^S(s)^{e_d}$ is holomorphic and nonzero
on $\Re s>1/2$, where $e_{2j}$ is the common value in
\eqref{in:pole} and $e_{2j+1}=0$.
\end{theorem}

The elliptic factors and the isogeny can first appear after
extension of $D$. For example, Section~\ref{sec:example} gives a
simple abelian variety $A/\Q$ of dimension eight. None of its
geometric elliptic factors has an isogenous model over a totally
real or CM field. The middle $L$-function of $A^2$ has a pole
of order $95$ at $s=9$. Products of divisors defined over $\Q$
account for $45$ dimensions. One further rational cycle, of
codimension two, suffices together with the divisors to generate
the other $50$ by products.

Here is the analytic statement used in both theorems. Fix
$\overline{\Q}_\ell\simeq\C$ and extend scalars as necessary.
For a continuous finite dimensional $\overline{\Q}_\ell$-representation
$M$ of $\Gamma_D$ suppose that over a finite extension $D'/D$ it
is a subquotient of a finite direct sum of
\begin{equation}\label{in:tensors}
  \left(\bigotimes_{i=1}^{d_\alpha} H^1(E_{\alpha i})\right)
                  (a_\alpha),\qquad
  E_{\alpha i}/D',\qquad d_\alpha-2a_\alpha=w
\end{equation}
for a common integer $w$. We allow empty tensors and Tate twists
of either sign. In particular the condition permits twists by
representations of finite image. Put $T_v=q_v^{-w/2}\Frob_v^{\rm geom}|M$
at the good places and write
\[
 e(M)=
 \begin{cases}
  \dim M(w/2)^{\Gamma_D}&\text{if $w$ is even},\\
  0&\text{if $w$ is odd}.
 \end{cases}
\]

\begin{theorem}[Pure subquotients]\label{thm:pure}
Under \eqref{in:tensors}, $M$ is semisimple. For $S$ sufficiently
large the function
\[
 \frac{L^S(M,s+w/2)}{\zeta_D^S(s)^{e(M)}}=
 \frac{1}{\zeta_D^S(s)^{e(M)}}
 \prod_{v\notin S}\det(1-q_v^{-s}T_v)^{-1}
 \qquad(\Re s>1)
\]
extends to a holomorphic function without zeros on $\Re s>1/2$.
Moreover
\begin{equation}\label{in:powers}
 \sum_{\substack{v\notin S,\ a\ge1\\q_v^a\le x}}
       (\log q_v)\big(\Tr T_v^a-e(M)\big)
      \ll_{D,M,S}\sqrt x\log^2(2x).
\end{equation}
\end{theorem}

The open half-plane contains the point needed for
\eqref{in:pole}. The proof gives no general continuation across
the line $\Re s=1/2$. To infer a cycle rank for a geometric
object one also needs algebraic cycles realizing the invariant
classes. Section~\ref{sec:cycles} treats this step, including the
case of a surjective algebraic correspondence.

\subsection{Relation to earlier work}
Harris \cite[p.~2]{Harris} asked about the independence of the
Frobenius angles of several elliptic curves and drew attention to
the case of three. For a single curve over a CM field, see
Allen et al.\ \cite[Theorem~1.0.1]{ACC}. For pairs and Frobenius
conditions see Goel \cite{GoelPairs,GoelSigned}. In particular
\cite[Open Question~5.1]{GoelPairs} asks about triple distributions
over CM fields via tensor product functoriality.
Theorem~\ref{thm:joint} gives the distribution by a different
argument. It does not construct the proposed automorphic transfers.

Tate's pole conjecture \cite[Conjecture~2]{Tate} is formulated as
in Li and Zhang \cite[Conjecture~1.2]{LZ}. Their Theorem~1.3
supplies the algebraicity needed for products of elliptic curves.
Their Theorem~1.4 proves the pole equality for arbitrary powers of
two elliptic curves and certain products involving three or four
curves over totally real or CM fields. Goel \cite[Theorem~C]{GoelTate}
treats products of two abelian surfaces under the hypotheses there.
Theorem~\ref{thm:tate} permits arbitrarily many distinct elliptic
isogeny classes, with no condition on the field of definition or
on the permutation of the factors.

Our starting point is the arithmetic intersection theory of
OpenAI \cite{OA}. We use its constructions of arithmetic systems,
section functors, quaternionic tests and restriction families.
For curves defined over $\Q$, the simultaneous construction in
\cite{First} leads to joint estimates and to \eqref{in:pole}
when the geometric elliptic factors have representatives over $\Q$.
There the distribution of each factor and separation of pairs
are available in advance. Here we need a way to determine the
group of rotations without these distributional inputs.

\subsection{Two places and one rank}
For a non-CM curve choose primes $p,r$ split completely in a
common field of definition. Choose places over them for which
\[
 \Q\big(\sqrt{a_p^2-4p}\big)\ne
 \Q\big(\sqrt{a_r^2-4r}\big).
\]
The notation $a_p,a_r$ refers to these places. If all the local
rotations at split primes belonged to one circle, a fixed rotation
$q$ at $p$ would occur with positive mass. The reason is that
the trace fixes at most two elements of that circle.

We compare maps $U_\sigma$ obtained by multiplying a section by
$\sigma$ and restricting two ordinary variables to jets at the
origin. The source depends on $q$ through a quaternionic test.
Let $T$ be the width parameter of the test. At $p$ the two jets
factor through a thickened Frobenius graph for a long local
interval. The degree cost of the jets bounds the difference
between generic and local ranks. This gives
$\rank U_\sigma/(2T)\to0$ uniformly in $\sigma$ along a sequence
of widths.

At $r$ the ratio of the imaginary parts of the two Frobenius
roots is a quadratic irrational. Two rational approximations
give independent integral relations on an auxiliary graph.
Their common zero scheme contains the required jets. To pass
from this calculation at large widths to the actual source we
prove an exactness criterion after eliminating null directions
of the quaternionic form. It follows that some $\sigma$ has
$\rank U_\sigma/(2T)\ge1/32$ at each of the same widths.
Sections~\ref{sec:widths}--\ref{sec:axis} give the comparison.

The remaining steps keep track of which curve occurs at each
embedding. Sections~\ref{sec:graphs}--\ref{sec:marks} construct
compatible coordinates and the simultaneous measurements.
Section~\ref{sec:generation} identifies the group generated by
the local rotations. Section~\ref{sec:haar} then recovers this
group from primes in distant intervals, and
Section~\ref{sec:estimates} gives the prime sum. The local
comparison of Section~\ref{sec:matching} returns the answer to
the original field.

\newpage
\begingroup
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Arithmetic inputs}\label{sec:inputs}

We specify the results used from \cite{OA} and the conventions
for passing between them. References to numbered statements in
that paper use the printed numbers. The linked page numbers locate the passages in the PDF.
The accompanying line ranges refer to the fixed \TeX{} source
in the bibliography and may span several pages. We use its
arithmetic systems and proofs of the geometric constructions,
in addition to the statements about individual curves.
We recall the rules needed below to identify the hypotheses
in each application.

\subsection{Bundles, cuts and local intervals}

The arithmetic system, with its matrix realization and separating
flags, is as in \cite[Chapters~4--6]{OA}. Its generic fibre is an
abelian category with a faithful additive real length $|\,\cdot\,|$.
Rank means the length of the generic image. A cut of a bundle is
a generic subobject. The distance between two such subobjects is
$|X|+|Y|-2|X\cap Y|$. A rank ultraproduct takes sequences of
bounded length and kills those of limiting length zero, with
length computed along the chosen ultrafilter. Finite diagrams
are taken componentwise before this quotient. In particular
a projection of a relation with kernel and cokernel tending to
zero in length becomes an isomorphism.

For a rational cut we use its saturated representative to
compute its arithmetic degree $d$. Degrees are additive on
bundle exact sequences and supermodular on cuts. A neutral
bundle is semistable of slope zero, so all its subbundles have
nonpositive degree. In the dual convention a cut with primal
annihilator $Y$ in $B$ has cost $d(B)-d(Y)$. This convention
interchanges subobjects and quotients as well as the ends of
local intervals. The cost is submodular, with the lower
semicontinuous extension in rank distance. We use degree
relaxation under strong extensions \cite[Theorem~5.62]{OA}.

Write $\mathcal P$ for the rational primes retained after a
fixed finite deletion. A local interval $[-b,0]$ at $p$ has
duration $b$, so that a model cut off at $p^j$ at scale
$\kappa$ has duration $(j/\kappa)\log p$. By
\cite[Theorem~6.66]{OA} ordinary local length is the mean of
evaluated lengths $|\,\cdot\,|_\omega$ for a probability $\Pr_p$.
A bundle interval, or the specialization of a rational cut,
has evaluated length equal to duration times rank. On local
objects from a number field $F$, an evaluation singles out
one place above $p$, with probability
$[F_v:\Q_p]/[F:\Q]$ for the sector of $v$. This follows by
applying the mean formula to the disjoint summands of a unit
interval. The choices are compatible under extension.
Probabilities push forward to the original ones under strong
extensions (\oasrc{36223}{36235}{594}).

If $u:A\to B$ is integral with generic kernel $X$ and generic
image $Y$, specialization gives containment of the local image
in the specialization of $Y$. The quantitative statement is
\cite[Lemma~5.24]{OA}, \oasrc{31498}{31502}{496}:
\begin{equation}\label{ip:loss}
 \sum_{p}\int\left(|I_p|\,|Y|-|\operatorname{im}u[I_p]|_\omega\right)
                  \,d\Pr_p(\omega)
       \le d_A(X)+d_B(Y)-d(A).
\end{equation}
Here $I_p$ are prescribed intervals at finitely many distinct
rational primes, of local weight one. This is why a rank computed
at one evaluation gives a lower bound on generic rank, whereas
an upper bound uses a positive mass of evaluations and the
degree term. At a fixed evaluation we also use the residue
category of \cite[Lemma~9.21]{OA}. It has an exact tensor
product multiplying lengths. Restriction to it preserves bundle
exact sequences and ranks of bundles. For linear constructions
from the reduced maps its length is the limit of the evaluated
length divided by $b$ as $b=2^{-j}\downarrow0$.

\subsection{Section functors}

A divided mark $x$ at level $m_0$ is the multiple $[m_0]z$
of a coordinate $z$ on its elliptic curve. Levels increase by
divisibility, with pullback by multiplication by the ratio.
A rational row on marks of one type defines a map to that
curve on this tower. Its square denotes the pullback of the
origin line, written as a symmetric matrix. Widths are the
resulting rational symmetric matrices, in blocks by curve
type, with Hermitian widths also used on the auxiliary Gaussian
curve. We use rigidified lines so that addition of widths gives
tensor product. The symmetric two-torsion ambiguity is killed
by passing to a doubled level (\oasrc{42789}{42803}{819}).

A domain of widths is nonempty and closed under nonnegative
diagonal increments. A pencil module is a linear functor on
the corresponding lines and their maps for which a generating
pair of sections $s,t$ of the degree-two origin line on any
axis, of width $d_0$, induces the exact sequence
\[
 0\to V(M)\xrightarrow{(s,t)}
 V(M+d_0)^{\oplus2}\xrightarrow{(-t,s)}
 V(M+2d_0)\to0 .
\]
In a left exact module only the kernel assertion is required.
We use the following parts of the section functor theorem
\cite[Theorem~8.7]{OA}, \oasrc{42826}{42832}{820}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An exact module extends to an exact functor on the
positive bundles, the summands of bundles filtered by lines
of the given domain. These include lines obtained by adding
a positive definite increment. We call this enlargement of
widths positive completion. Natural transformations and their
pointwise short exact sequences extend as well.
\item For targets with kernels there is a unique left exact
extension to all bundles, up to the specified identifications.
At a line one may compute it by presenting the line as a
kernel between sums of high diagonal lines.
\item External products are determined on separated widths.
Any additive invariant on the exact values gives an Euler
polynomial in the entries of the width, affine along each
square direction. This includes the length polynomial.
\end{enumerate}
The statements apply to several types on the same tower.
Marks on distinct curves are compared by adding tests and
taking derivatives of that polynomial, as in the next section.

\subsection{Log frequencies and restrictions}

The scalar variable in a restriction family is a width $w$.
A box $B=(I_0,H)$ consists of a short interval $I_0$ of log
frequencies and a thickness $H>0$. Write $t$ for log frequency
and $u$ for the coordinate in $[0,H]$, called age. An interval
of length at most $0.54$ suffices. For multiplier $\rho>0$ the
neutral source, or tape, has rank $\rho w$ at $w\ge0$. The
evaluation target, or slot, has rank $\rho H|I_0|$ and is
defined for every real $w$. We use the full restriction families
of \cite[Definition~6.25 and Lemma~6.55]{OA}, together with the
evaluation functors of \cite[Theorem~6.58]{OA}.
For disjoint intervals generic evaluation has rank
$\rho\min(w,\sum H|I_0|)$. The degree of the slot is affine
in $w$ with slope $\rho H\int_{I_0}e^t\,dt$. Fullness means
that the degree of the slot plus the degree of the evaluation
kernel tends to zero as $w$ tends to infinity.

In a crossing, intervals a distance $n\log p$ apart exchange
local data. If the smaller frequency at the lower end is
$\nu_-$, the available duration for a difference of thickness
$\Delta H$ is $\nu_-\Delta H\log p$. Restrictions, changes
of width and crossings commute on their common domains.
Sections~\ref{sec:graphs}--\ref{sec:marks} determine how the
curve labels and their phase coordinates move in this operation.
The scalar estimate used at the end is the rectangle bound
\cite[Lemma~11.13, (11.8)]{OA}, including its input on the
ordinary Riemann hypothesis.

\section{Quaternionic coordinates for homomorphisms}\label{sec:graphs}

Write $k=\Qbar\subset\C$ and let $(E_i)_{i\in I}$ be a finite
list of elliptic curves over $k$. We distinguish the labels even
when two curves coincide. Choose a finite Galois extension $F/\Q$
over which the models and all geometric homomorphisms between them
are defined. Such a field exists since, on complex lattices, each
homomorphism group embeds in $M_2(\Z)$. We may enlarge $F$ and
discard finitely many rational primes. In particular we take short
integral equations and retain primes unramified in $F$, greater
than three, of good reduction for every model.

Our aim is to read the graph of a homomorphism as a quaternion,
in coordinates that work before and after reduction. Two graphs
determine a real inner product. A cycle of three graphs determines
the order of multiplication, which matters as soon as Frobenius
moves between distinct labels.

\subsection{Ordinary sections over a number field}

We use the matrix realization of \cite[\S5.8]{OA}. Denote its
division level by $m_0$ and its scale by $\kappa=m_0^2$, with
$m_0$ eventually divisible by every fixed positive integer.
Grade $a$ means that dimensions are divided by $\kappa^a$.
Logarithmic matrix sizes are divided by $\kappa$ in every grade.
Write $\Theta_i$ for the rigidified origin line with the doubling
metric of \cite[\S6.6]{OA}. A divided mark on an ordinary factor
with coordinate $Z$ is $[m_0]Z$.

\begin{lemma}\label{gr:horizontal}
The ordinary section systems, torsion translations and jet flags
of \cite[Lemma~6.62]{OA} are available simultaneously for the
curves $E_i$. In particular at a positive definite rational width
$A$ on $a$ copies of one curve the ordinary module has rank
$\det A$ in grade $a$. On a single factor of width $c$ the packet
of jets at $P$ of depth $0<b\le c$ has rank $b$ and cost at most
\[
       b\big(c\widehat h(P)+C b\log(ec/b)\big).
\]
At retained places its reduction is given by the model jets.
The torsion estimates \cite[(6.20)--(6.21)]{OA} hold at the
respective embeddings. The constants may be chosen for the
fixed list of curves.
\end{lemma}

\begin{proof}
We detail the change of ground field in the coordinate construction
(\oasrc{35923}{35966}{583}). The rigidified metric identities follow
from uniqueness under doubling at every place. On a CM block we
may allow Hermitian widths over its endomorphism field. Clear
denominators into the actual endomorphism order and take even
multiples to remove symmetric lines in $\operatorname{Pic}^0$
of order dividing two, as in \oasrc{42801}{42803}{819}. For integral
widths with entries bounded by $N$, diagonalization in fixed
dimension uses an isogeny and diagonal entries of polynomially
bounded size in $N+2$. Indeed elimination uses a bounded number
of field operations, and the degree of the cleared matrix is
the squared absolute value of its determinant on complex lattices.
The degree persists on good fibres. Ample vanishing follows by
pulling back by large integers prime to the characteristic and
splitting by trace. Riemann--Roch after the isogeny gives the
determinant formula and base change at the good places.

Let $\mathcal L$ be the $\OO_F$-lattice of sections in the finite
geometric unit balls. Locally this is the model lattice at every
good place. At each exceptional finite place the comparison over
the completed algebraic closure in \oasrc{35931}{35943}{583} works over
the local discrete valuation ring. For a diagonal line the
translations of order the corresponding degrees give one-dimensional
character spaces over an extension of polynomially bounded degree.
Taking the trace of a vector with one maximal coordinate normalized
to one bounds the inverse distortion on each character space by this
degree times a fixed local factor. The character projectors cost at
most the group order. Pullback along the diagonalizing isogeny
preserves the geometric sup norm and gives a saturated sublattice,
so the logarithmic error is $O(\log(N+2))$ locally.

At infinity use Euclidean or Hermitian norms equivalent to the sup
norms up to polynomial factors, using a maximal determinant basis
of the unit ball and complexifying the real forms. Every nonzero
lattice section has sup norm at least one at some infinite place.
Evaluate at a torsion tuple off its divisor and apply the product
formula to an isometrically trivialized power of the fibre.
There are lattice sections spanning over $F$ with polynomial
bounds at \emph{all} infinite places. In degree $n$ on a curve pull
a fixed integral pencil of degree two back by
$[\lfloor\sqrt{n/8}\rfloor]$. Its degree $m$ is asymptotic to
$n/4$. Multiplying sections of degree $n-m$ by the pencil spans,
by vanishing in degree $n-2m$. Each step costs a bounded factor at
all embeddings and the recursion has logarithmic depth. Take
products and then trace down the isogeny.

Here is the lattice argument when $\mathcal L$ need not be free.
In the direct sum of the archimedean completions choose a shortest
nonzero vector $v_1$ of the lattice. Divide out its saturated
$F$-line, using orthogonal projection at each place, and repeat.
The quotient is a lattice since the line is defined over $F$.
At step $j$ write $v_j$ for the projected shortest vector,
$l_j$ for its length in the direct sum, and
$\mathfrak a_j v_j$ for the intersection with its $F$-line.
Then $\mathfrak a_j\supseteq\OO_F$. Put $d_F=[F:\Q]$ and
$e_v=[F_v:\R]$ for $v\mid\infty$. Minkowski's theorem in this
line gives
\[
 l_j\le C_F\left(
 \frac{\prod_{v\mid\infty}\|v_j\|_v^{e_v}}
      {[\mathfrak a_j:\OO_F]}\right)^{1/d_F}.
\]
Indeed the expression under the root is the covolume up to the
fixed covolume of $\OO_F$. Since $\|v_j\|_v\le l_j$, every local
length is comparable to $l_j$, and the index is bounded in terms of
$F$. Only finitely many fractional ideals occur. Splitting the
successive projective quotients gives lifts $v'_j$ with
$\mathcal L=\bigoplus_j\mathfrak a_j v'_j$.

The spanning sections give polynomial upper bounds for all $l_j$,
and the product formula bounds $l_1$ below by an inverse polynomial.
In the quotient at step $i$ apply Minkowski's theorem to the lattice
from steps $i,\ldots,j$. Its minimum is $l_i$. With $r=j-i+1$ the
covolume computed by orthogonalization gives
\[
        l_i\le C_F\sqrt r\left(\prod_{a=i}^j l_a\right)^{1/r}.
\]
Thus deleting the first term from the mean of
$\log l_i,\ldots,\log l_j$ decreases it by at most
$\log(C_F\sqrt j)/(r-1)$ when $r>1$. The initial mean is at least
$\log l_1-\log(C_F\sqrt j)$, so $\log l_j\ge-O_F(\log^2(N+2))$.
In the triangular reduction of \oasrc{35959}{35964}{585} a change to
$v'_i$ by a multiple of $v'_j$, $j<i$, uses a coefficient in
$\mathfrak a_j\mathfrak a_i^{-1}$. Round simultaneously at all
infinite places in bounded fundamental domains for this finite
list of ideals. Splitting into two diagonal blocks and a shear,
each stage contributes $O_F(\log(N+2))$ to the log norms of the
shear and its inverse. There are $O(\log(N+2))$ stages. This
proves the logarithmic comparison in both directions at infinity.
At finite places the ideals add bounded errors on a fixed finite
set. Omit this set when requiring model bases.

All these errors vanish in the matrix normalization. Thus the
ordinary coordinates and tensor identifications follow from
\cite[Lemma~5.54 and Corollary~5.55]{OA}. For jets over a fixed
point field, saturate the row flag and split its rank one quotients.
Represent their inverse ideal classes by a finite list of integral
ideals prime to any prescribed finite list of retained places.
Taking generators after this multiplication gives integral rows
with a common bounded denominator for the inverse matrix. At the
prescribed places proper prefixes give exactly the model jets by
Riemann--Roch on the reduction. Balance the orthogonal row lengths
by units and apply triangular reduction at infinity. In the product
formula for the leading coefficient the additional ideal factors
above contribute only $O_F(1)$. The disc estimates at the origin
and the degree two correction for translation in
\oasrc{35980}{36017}{586} apply at each embedding, giving for row $j$
in degree $n$ the log size bound
\[
 n\widehat h(P)+Cj\log(en/j)+o(n)
\]
with zero second term at $j=0$. The error is uniform in $j$ for a
fixed point and point field. The constant $C$ can be taken over
the fixed conjugate models since local weights add under extension.
This gives the cost and specialization assertions by
\oasrc{36019}{36023}{587}. Translation by a fixed torsion point is
isometric on sufficiently divisible lines. The complex changes of
basis of \oasrc{36027}{36064}{587} can be made at each embedding on its
own torus of area one, simultaneously for all the labels there.
\end{proof}

\subsection{Tests joining distinct types}

For an Euler polynomial write $u(x)$ for the derivative in the
square direction $x^2=x^*x$ and put
$e(x,y)=u(x-y)-u(x)-u(y)$ for two forms of one type. We use
$\mathcal Q=\{1,\mathbf i,\mathbf j,\mathbf i\mathbf j\}$ in
$\HH=\C\oplus\C\mathbf j$. The unit quaternions are identified
with $\SU(2)$ and the complex units of norm one with $\T$.

\begin{proposition}\label{gr:tests}
In one strong extension of the arithmetic system with the matrix
realization and separating flags there are neutral tests $W_q$
for every ordered pair of types $E_i,E_j$ and every unit
quaternion $q$. The marks $(a,b)$ have these respective types.
The test is a pencil module of length $A+B$ on diagonal widths
$Aa^2+Bb^2$ of positive sum. If $P$ is the Euler polynomial of
an external product of tests forming a cycle, then
\begin{equation}\label{gr:cycle}
 \left(\prod_{\nu=1}^r e(b_\nu,a_{\nu+1})P\right)(0)
       =-2\Re(q_r\cdots q_1),\qquad a_{r+1}=a_1 .
\end{equation}
A reversed test has conjugate label. All CM actions may be
normalized by the fixed tangent space embeddings into $\C$.
These conclusions persist under further strong extensions.
\end{proposition}

\begin{proof}
We give the extension of \cite[\S\S8.6--8.9]{OA} to several types.
The point is to obtain the cycle identity also when successive
edges use different curves. Keep one extra type
$M\colon Y^2=X^3-X$, even if it occurs in the given list.

\emph{Paired marks.}
Use the paired $M,M$ construction of \cite[Proposition~8.35]{OA}
in our system. Its comparison of Gaussian orientations
(\oasrc{43584}{43664}{851}) uses ordinary sections on $M$, the
matrix and degree rules on the prime sectors, and arbitrary
neutral spectator arrows. These data are present before introducing
any restriction diagrams for the $E_i$. For each $E_i$ take the
single realization in the proof of that proposition
(\oasrc{43548}{43580}{849}). More explicitly, on $a$ variables take
ordinary sections on $E_i^a$ of width $\kappa s C$ for $C>0$,
where $s$ is a small positive rational square, and zero otherwise.
The action on a mark is by pullback under $[\sqrt{s}\,m_0]$.
Lemma~\ref{gr:horizontal} gives rank $s^a\det C$, the tensor
identifications and zero normalized cost for fixed section maps.
Use the auxiliary indices of that proof on every axis. With $c$
colours, $a'$ states and repetition count nearest to $1/(ca's)$
per axis, repeated colours cost a fraction at most $\binom a2/c$,
and the total rank tends to $\det C$ by taking $s$ sufficiently
small after the indices have been fixed.

For a finite list choose $t_j=jT$ with $T$ torsion of sufficiently
large order. The wall of depth $b$ along $\ell$ multiplies by
the section of divisor $\kappa sb[\ell=t_j]$ and translates the
corresponding state index by $b$ on its cyclic grid. Use the least
colour in the support to orient the column and to store the
state, as in \oasrc{43572}{43576}{850}. Translation by torsion on the
divisible lines gives a budget $O(sb)$ on the fixed list. The
cover follows by the Koszul sequence for distinct fibres.
The sum relation $t_{j+l}=t_j+t_l$ gives the two triangle
inclusions by containment of the intersection in the third fibre
and ample vanishing after the two decrements. The discarded
repetitions and the twists for integrality disappear in the
trimmed limit.

Apply \cite[Theorem~7.2]{OA} to the auxiliary curve $M$ in the
tensor category generated by this wall diagram with neutral
coefficients, as in \oasrc{43664}{43676}{855}. Transfer from the first
block to the second across the diagonal, leaving the third block
free. The $M$ and $E_i$ actions on the last two blocks $x,y$ at
width
\[
             C=A(x)+B(y)+T_0\sum_{\nu=1}^n(x_\nu-y_\nu)^2
\]
commute. Indeed, postcompose by the monic product of walls in
the sums $x_\nu+y_\nu$ of thickness $T_0$ to reach a split width,
where they act on separate factors. Normalizing by $T_0^{-n}$ and
taking $T_0\to\infty$ gives length $\det(A+B)$ when $A+B>0$
by the substitution $x=y+u/\sqrt{T_0}$. This construction of
the paired modules uses only the single realization for each
$E_i$. The inert prime comparison is confined to $M,M$.
All finite requests can be taken together by the limit argument
of \oasrc{43698}{43706}{856}.

\emph{One choice of coordinates.}
Pass to the common extension of \cite[Theorem~8.21]{OA} as in
\oasrc{43713}{43719}{857}, retaining the infinitely many coprime
places for \cite[Theorem~8.30]{OA}. Take countably many positions
of each kind
\[
             B:M\longrightarrow M,\qquad X_i:E_i\longrightarrow M .
\]
For the latter reverse the paired marks. At each finite stage
take the sum over all permutations within each list and divide
lengths by the group order using a neutral tensor factor. Take
the external product, freeze unused edges at width $\id/2$ and
let the list lengths tend to infinity. Merging the $M$ variables
in the positive completion
preserves the split calculations by \cite[Theorem~8.7]{OA}.
The common default object has length one. At a diagonal width the
length on a finite pattern is $\prod_\nu(A_\nu+B_\nu)$. For two
distinct positions of the same kind in one copy the derivative
$e(a,a')e(b,b')$ at the default width is $-2$ by $\det(A+B)$.
On two $B$ positions the derivative
$e(\mathbf i a,a')e(\mathbf i b,b')$ is zero by the conjugation
symmetry of the paired $M,M$ module.

The proof of \cite[Proposition~8.37]{OA} gives the joint Euler
polynomials for this finite set of kinds. We spell out the
uniformity used here. On any finite number of external copies,
repeat each test of a width on fresh positions of its prescribed
kinds and copies. Any fixed moment of these empirical measurements
has a proportion $O(1/N)$ of repeated choices for $N$ repetitions
per test. For distinct choices permutation invariance gives the
Euler polynomial on the block sum of the tested widths, as in
\oasrc{43769}{43782}{859}. These moments determine the law on all
rational patterns. Interpolation on a basis of squares then gives
the random polynomial, separately affine in square directions,
nonnegative on positive widths, multiplicative on disjoint patterns
at split widths and of degree two under scaling the two marks of
one edge. For the projectors one can take measurements outside
any prescribed finite pattern in every list. The comparison of
two measurements on disjoint positions by grading repeated
copies, and the graph test for a natural splitting
(\oasrc{43784}{43818}{860}), therefore apply with all the permutation
groups. This realizes the joint law by integral projectors,
compatibly with passage to sublists of external copies.

Use fresh edges in each word, allowing the step $\mathbf i$ at
$M$. Define the trace by the negative of the cyclic derivative
in \eqref{gr:cycle} on the random polynomial. The proof in
\oasrc{43828}{43863}{862} uses the polarized square relation only
at a common vertex. Thus $|t|\le2$ by expanding the products of
signed squares around a loop, and for loops at one vertex
\[
           t(U)t(V)=t(UV)+t(UV^{-1}).
\]
A backtrack has mean trace two by the two-position computation,
so has trace two almost surely and cancels. The commutator of
$B$ with $\mathbf i$ has mean trace zero. Restrict each copy to
the positive mass event where this trace is less than two.
On loops based at $M$ the trace algebra is $\HH$ by
\oasrc{43865}{43879}{864}. Indeed modulo the trace radical
$x+x^*=t(x)1$, and the component of $B$ perpendicular to $\C$
has positive squared norm. Normalizing it gives $\mathbf j$.
A vector orthogonal to $1,\mathbf i,\mathbf j,\mathbf i\mathbf j$
anticommutes with all three imaginary units and hence vanishes.

In a chosen copy put \emph{all} the $X_i$ equal to one. They
form a tree through the vertices, so closing every other arrow
along this tree and cancelling backtracks gives its quaternion.
Changes of coordinates between two such choices belong to
\[
       \big(\T\times\prod_{i\in I}\SU(2)\big)/\{\pm(1,\ldots,1)\}.
\]
Indeed the rotation at $M$ is fixed up to sign by the perpendicular
component of $B$, and the tree fixes the remaining rotations.
The changes are Borel functions of the two-copy traces and form
a cocycle on all finite powers by uniqueness.

By \cite[Theorem~8.30]{OA} these changes are $s_a s_b^{-1}$
for a single integral group label on the restricted default
object. Its projectors split the frame at all widths. Indeed
on two copies the first label is the change of coordinates
times the second label. Both factors preserve the first copy's
filtration prefixes and commute with its permutations, the first
by the joint law and the second by externality. Their event
projectors commute since the change is itself the ratio of the
two separate labels. The same assertions pass to the product
by rectangle approximation, and tensoring with the second
nonzero copy is faithful. This is the splitting criterion in
\oasrc{43891}{43899}{865}. Restrict to neighbourhoods shrinking to a
support point $(s_0,\beta)$ of the joint label consisting of $s$
and the normalized $B$, with $\beta\notin\C$. Divide by the
default mass and take the limit. On products the relative rotations
now tend uniformly to one. The expectation rule on summands in
\oasrc{43901}{43907}{865} gives the deterministic loop rule with
$B=\beta$ and every $X_i=1$.

\emph{Passing to arbitrary labels.}
Write $q=z+z'\beta$ with $z,z'\in\C$. Follow $X_i$, the step
from $a$ to $za+z'b$ on a $B$ edge, and the reverse of a fresh
$X_j$. Approximate $z,z'$ by Gaussian rationals. For successive
pairs $(x_\nu,y_\nu)$ on this path of length $l$ use the width
\[
 W(x_1,y_l)+n\sum_{\nu<l}(y_\nu-x_{\nu+1})^2+n^{-1}\id
\]
and divide lengths by $n^{l-1}$. Each difference has a single
type. The coefficient of the product of the transition parameters
is the limit by separate affinity. At a diagonal derivative it
uses successive input squares or successive output squares,
giving one in either case. In a cycle the two occurrences required
at every edge force the bracket at every transition. Thus the
calculation of \oasrc{43916}{43948}{866} gives \eqref{gr:cycle},
including reversed paths. One common limit functor is used for
all choices and their finite external products.

For an individual test its external square on two symmetric
blocks has polynomial $\det(X+Y)$ by the two-cycle calculation.
The left exact extension therefore has length $A+B$ for $A+B>0$
by \oasrc{43950}{43986}{868}. In that argument the bound $16t^2$ for
the product increment at $(r,-r),(-r,r)$ uses only the same test
twice and forces the length to vanish on $A+B=0$. Convexity
then gives the assertion and equality in the pencil sequences.
Finally conjugate the coefficient embeddings separately at each
CM vertex by the rule in \oasrc{43055}{43061}{829}. On arrows this
replaces $q$ by $t_jqt_i^{-1}$, preserving all cyclic traces.
Exact monoidal transport preserves these calculations by the
uniqueness in \cite[Theorem~8.7]{OA}.
\end{proof}

For two marks $x,y$, let $w_q(x,y)$ adjoin a test $(a,b)$ of
their respective types, apply $e(x,a)e(b,y)$ and then set the
two new rows and columns to zero. Extend from $\mathcal Q$ by
real linearity. The identities of \cite[Proposition~8.13 and
Corollary~8.14]{OA} now hold for the whole list. The determinant
calculation for the first formula below uses two types at a time,
and the contraction of two consecutive tests closes a path by a
third test (\oasrc{43032}{43040}{828}). Thus
\begin{align}
 e(x,x')e(y,y')&=-\tfrac12\sum_{q\in\mathcal Q}
                  w_q(x,y)w_q(x',y'), \label{gr:contract}\\
 (w_q(x,y)P)(W)&=-2\Re\big(qH_W(x,y)\big). \label{gr:form}
\end{align}
Here $H_W$ is Hermitian, left linear in the first variable and
positive semidefinite for length on the pencil domain. Linking
any basis multiple to a common type is possible by
Proposition~\ref{gr:tests}, as required in the proof of positivity
(\oasrc{43067}{43086}{830}). For a test with ordered marks $(Y,X)$
and label $q$ the two-cycle identity gives $H_W(X,Y)=q$ and
both diagonal entries are one.

\subsection{The length polynomial of a product of graphs}

Use the principal polarizations to take duals. Put $\deg 0=0$.
At $p$ and a local evaluation $\omega$ write $\bar E_i$ for the
geometric reduction at the selected place and $\widetilde\phi$
for a specialized homomorphism. We use the residue category of
\cite[Lemma~9.21]{OA}. It has characteristic zero. A fixed nonzero
scalar is invertible there, whereas matrix entries of valuation
at least $\delta\kappa$ for a fixed $\delta>0$ vanish, with
$v(p)=1$. A unit minor gives a lower bound on image length by the
normalized rank modulo the maximal ideal (\oasrc{44884}{44892}{902}).

\begin{lemma}\label{gr:graph}
An ordinary homomorphism $\phi:E_i\to E_j$ gives a neutral
pencil module $G_\phi$ with marks $x,y$ of types $E_j,E_i$ and
length $A\deg\phi+B$ at positive diagonal widths $A,B$.
In the residue category each homomorphism
$s:\bar E_i\to\bar E_j$ and $d>0$ gives on a sufficiently high
diagonal tail a pencil quotient $G_{s,d}$ of the ordinary pair,
of length $d(A\deg s+B)$. The ordinary pair's map to the tensor
product of the two jet quotients at $P,P'$ factors through it if $\bar P=s\bar P'$
and the sum of the depths is less than $d$.

Take $a\le3$ graph factors, allowing both kinds in the residue
category. Use $d_\nu=1$ for an ordinary graph and its thickness
for a thick graph. Let $Y$ be the product of the source curves
and $\iota$ the product of the graph embeddings, with the image
coordinate first. Use the specialized maps on ordinary graphs in
the residue category. For a width $W$ regarded as a divisor class
before scaling, the length Euler polynomial is
\begin{equation}\label{gr:poly}
             P(W)=\left(\prod_{\nu=1}^a d_\nu\right)
                    \frac{(\iota^*W)^a}{a!}.
\end{equation}
Here the numerator denotes the top intersection number on $Y$.
Cross terms between marks of the same type on different factors
are allowed.
\end{lemma}

\begin{proof}
For the ordinary graph take sections on $E_i$ with
$x=[m_0]\phi(Z)$ and $y=[m_0]Z$. The pullback of the diagonal
line is the origin line of degree $\kappa(A\deg\phi+B)$ by
rigidification and divisibility, also for $\phi=0$. Fixed sections
pulled back from a fixed tower level have budget zero by
Lemma~\ref{gr:horizontal}. Base point free pencils remain so on
pullback, and positive degree gives exactness on sections by the
Koszul sequence. The normalization here is grade one. At good
places these maps extend over the models by the extension property
of abelian schemes, as in \oasrc{44919}{44923}{904}. The degrees are
unchanged by constancy of the degree of the pulled back line.
Consequently the same matrices, after clearing fixed denominators,
describe the ordinary graph over the local ring. Its length
polynomials with any tests are preserved by the exact tensor
functor to the residue category and \cite[Theorem~8.7]{OA}.

For the thick graph work over a fixed unramified extension
sufficient to define $s$ on the special fibre. One can take a
localization of a number field by adjoining roots of unity of
order prime to $p$. Write $Z_s$ for the graph in the special
fibre and $\mathcal I$ for its ideal on the product model. It
is a fibre of $(Q,P)\mapsto Q-sP$ on the special fibre, hence
smooth with trivial normal line there even for inseparable $s$.
Locally $\mathcal I=(p,l)$ with $\bar l$ a nonzero divisor.
Thus for $r\ge1$
\[
 \mathcal I^r\cap(p)=p\mathcal I^{r-1},\qquad
 \mathcal I^r/p\mathcal I^{r-1}=\OO(-rZ_s)
\]
on the special fibre in the second identity. Put
$m=\lfloor d\kappa\rfloor$ and let $\mathcal L$ be the scaled
diagonal line. For all sufficiently large $A,B$ the lines
$\bar{\mathcal L}(-rZ_s)$ are ample for $0\le r\le m$, since
$r/\kappa\le d$.
Ample vanishing and Nakayama's lemma first give
vanishing of higher cohomology for $\mathcal L$ over the local
ring. The displayed sequences then give it for
$\mathcal L\mathcal I^r$ by induction and lift sections of
$\bar{\mathcal L}(-rZ_s)$ to this sheaf.

Choose a special fibre basis adapted to the vanishing filtration
through order $m$. Lift each vector at its largest available
order, and quotient the resulting model basis by the order $m$
lifts in the residue category. As in \oasrc{44909}{44917}{904}, this
quotient kills any integral matrix with columns in
$H^0(\mathcal L\mathcal I^m)$. Indeed, subtract the top lifts
modulo $p$, divide by $p$ and iterate. The coordinate of order
$r<m$ is divisible by $p^{m-r}$. Except in the last
$\ve\kappa+O(1)$ layers these entries vanish in the residue
category. Each layer has dimension $O(\kappa)$ by Riemann--Roch
on $Z_s$. The exceptional length in grade two is $O(\ve)$,
which suffices by letting $\ve\downarrow0$. Thus the quotient
is independent of the lifts and respects section actions.
At the indicated pair of points $\mathcal I$ lies in the ideal
generated by a local uniformizer and the two jet parameters. A
positive gap $\eta$ between $d$ and the total depth forces every
surviving jet coefficient of the top lifts to be divisible by
$\eta\kappa-O(1)$ powers of that uniformizer. This proves the
factorization even after a fixed ramified extension.

In the quotient bases the integral matrices reduce to the section
maps on $mZ_s$. Filter by its graph ideal. Every layer gives a
line of degree $\kappa(A\deg s+B)$ on the graph. This gives the
claimed length and proves exactness of the reduced complexes for
basic pencils chosen to remain base point free. Any two bases of
the degree two pencil differ by an invertible constant matrix in
the residue category. Since the ranks of consecutive arrows are
bounded below by their normalized reduced ranks and the terms have
the prescribed lengths, the represented complexes are exact.

For the product use grade $a+\#\{\text{thick factors}\}$. By
K\"unneth, multiplication between diagonal values in the product
reduces to ordinary multiplication on the product of graphs with
the indicated thickenings. Indeed, a section of a diagonal
increment is a sum of exterior products, with integral coefficients
for an integral section in model bases. For $W$ near a sufficiently
high diagonal, its restriction to $Y$ remains ample. Filtering each
thick factor as above gives $\prod_{\rm thick}\lfloor d_\nu\kappa\rfloor$
layers with the same line on $Y$. Ample vanishing and
Riemann--Roch give dimension $\kappa^a(\iota^*W)^a/a!$ per layer.
The normalized dimension is therefore \eqref{gr:poly} in the limit.

For clarity, to compute the represented length at a mixed width,
embed its line at a fixed sufficiently divisible level in a sum of
high diagonal lines with locally free cokernel, then embed that
cokernel in another such sum. Use relative generation of the duals
after large ample twists over the local ring. Pull back the two
embeddings to higher levels. On the positive completion the desired
value is the kernel between the two diagonal sums by
\cite[Theorem~8.7]{OA}. Restriction preserves both subbundle
embeddings, so the kernel of the reduced matrix on sections is
exactly the space just counted. The lower bound on image length
gives the upper bound \eqref{gr:poly} on represented length.
In characteristic zero the generic matrix rank gives equality
directly. In the residue category there is equality on the diagonal.
Both polynomials are affine in each direction given by a square
since a divisor pulled back from a curve has square zero. In
coordinates given by a basis of such directions, average their
nonnegative difference over the vertices of any sufficiently small
box about the diagonal. The average is zero, so the difference
vanishes at every vertex. Varying the box proves the polynomial
identity, as in \oasrc{44919}{44927}{904}.
\end{proof}

\subsection{Composition from three graphs}

\begin{proposition}\label{gr:coords}
For every ordered pair of labels there are real linear isometries
into $\HH$ for the degree quadratic form
\[
 \begin{split}
 b &: \Hom_k(E_i,E_j)\otimes_\Z\R\longrightarrow\HH,\\
 b_\omega &: \Hom_{\overline{\F}_p}(\bar E_i,\bar E_j)
                      \otimes_\Z\R\longrightarrow\HH .
 \end{split}
\]
The second map is defined at every local evaluation of every
retained prime. Both maps preserve identities, composition and
duals, with quaternion conjugation for duality, and
$b_\omega(\widetilde\phi)=b(\phi)$. On CM endomorphisms $b$
is the tangent space embedding. Given isogenies
$\phi_i:E_o\to E_i$ from one representative in each geometric
isogeny class, with $\phi_o=\id$, we may arrange simultaneously
that $b(\phi_i)=\sqrt{\deg\phi_i}$. On $G_{s,d}$ the row
$x-b_\omega(s)y$ is null for the length form.
\end{proposition}

\begin{proof}
For either graph put $b(s)=H(x_s,y_s)/d_s$ temporarily, taking
the form at a sufficiently high diagonal. For parallel maps $s,u$
use separate graph factors. Equations \eqref{gr:contract} and
\eqref{gr:poly} give
\begin{align}
 \frac{e(x_s,x_u)e(y_s,y_u)P}{d_sd_u}
 &=-2\Re\big(\overline{b(s)}b(u)\big) \notag\\
 &=\deg(s-u)-\deg s-\deg u. \label{gr:inner}
\end{align}
Indeed the two contractions on the right of
\eqref{gr:contract} act on separate factors at the split width.
Geometrically $e(y_s,y_u)$ is the diagonal of the two sources
minus the two coordinate divisors. The other bracket has degree
zero on each coordinate divisor and the displayed degree on the
diagonal.

Two copies of $s$ give $|b(s)|^2=\deg s$. Using different
thicknesses or widths gives the same inner product, hence the
same quaternion. The same computation on the reduction of an
ordinary graph and the thick graph of its reduction gives
$b_\omega(\widetilde\phi)=b(\phi)$, since the ordinary graph's
tested polynomial is preserved. Formula \eqref{gr:inner} identifies
the entire Gram matrix with the polarization of degree. Thus all
real linear relations are respected and the maps extend as
isometries. The diagonal entries of the form are $d_s\deg s,d_s$.
It follows by positivity that $x_s-b(s)y_s$ is a null row.

Now take $s:i\to j$, $t:j\to l$, $u:i\to l$ in one fibre, keeping
the three positions distinct even if labels repeat. Consider
\[
          T=e(x_s,y_t)e(x_t,x_u)e(y_s,y_u)P .
\]
First contract the first and third brackets by
\eqref{gr:contract}. This gives
$-\tfrac12\sum_q w_q(x_s,y_s)w_q(y_t,y_u)$, with the middle
bracket still to apply. In the second contraction write
$w_q(y_t,y_u)$ using fresh marks $(a,b)$ as $e(y_t,a)e(b,y_u)$.
Contract $e(x_t,x_u)e(y_t,a)$ to obtain
$-\tfrac12\sum_v w_v(x_t,y_t)w_v(x_u,a)$.
The remaining path from $x_u$ to $y_u$ takes first $v$ and then
$q$, so gives $w_{qv}(x_u,y_u)$ by \oasrc{43038}{43040}{828}.
At each step the isolated graph and its test split off from the
other factors before taking their derivatives. We obtain
\begin{align}
 \frac{T}{d_sd_td_u}
 &=-2\sum_{q,v\in\mathcal Q}
      \Re(qb(s))\Re(vb(t))\Re(qv b(u))\notag\\
 &=-2\Re\big(\overline{b(t)b(s)}\,b(u)\big), \label{gr:order}
\end{align}
since $\sum_q\Re(qz)q=\bar z$.

For the geometric calculation use source variables $P_1,P_2,P_3$.
Taking $e(y_s,y_u)$ leaves the diagonal $P_1=P_3$. On either
coordinate correction one of the other brackets vanishes
numerically. On this diagonal the remaining brackets are
$e(sP_1,P_2)$ and $e(tP_2,uP_1)$. The first gives the graph
$P_2=sP_1$ minus the two pullbacks of origin classes. The second
is numerically trivial on every coordinate fibre, leaving
\[
             \frac{T}{d_sd_td_u}=\deg(ts-u)-\deg(ts)-\deg u .
\]
These are intersections of pulled back line classes and include
zero and inseparable homomorphisms. Set $u=ts$ and compare with
\eqref{gr:order}. The two vectors $b(t)b(s)$ and $b(ts)$ have
inner product and squared norms all equal to $\deg(ts)$, proving
the composition law. An idempotent of norm one is one, and
$s^\vee s=[\deg s]$ gives duality.

For an endomorphism $\lambda$ in characteristic zero the derivative
on its graph in the direction $(x-\lambda y)^2$ vanishes by
\eqref{gr:poly}. By \cite[(8.7)--(8.8)]{OA} it is
$|b(\lambda)-\iota_i(\lambda)|^2$ with the chosen tangent
embedding $\iota_i$. This also identifies rational endomorphisms
by linearity. An isogeny between CM curves intertwines the two
fields by the identity on tangent scalars, so $b(\phi_i)$ commutes
with $\C$ in this case. Set
$t_i=\overline{b(\phi_i)}/\sqrt{\deg\phi_i}$. The simultaneous
change $q\mapsto t_jqt_i^{-1}$ on test labels from $i$ to $j$
changes the graph coordinates in the same way by
\eqref{gr:form}. It preserves the CM embeddings, and gives the
claimed normalization before and after reduction.
\end{proof}

\subsection{Relative Frobenius}

Suppose $I$ is a $\Sigma=\Gal(F/\Q)$-set with
$E_{gi}={}^{g}E_i$ as models. Write
$K_0=\SU(2)^I\rtimes\Sigma$ as pairs $(U,g)$ with $U$ a
quaternionic monomial matrix having a unit block in row $gi$,
column $i$. Multiplication uses ordinary matrix multiplication
and the given group law in $\Sigma$.

\begin{corollary}\label{gr:frob}
At each retained $p$ let $f\in\Sigma$ be arithmetic Frobenius
at the place selected by $\omega$. The relative Frobenius maps
$\Phi_{p,i}:\bar E_i\to\bar E_{fi}$ define a Borel element
$k_p=k_{p,\omega}=(U_p,f)\in K_0$ by
\[
       (U_p)_{fi,i}=h_{p,i}=p^{-1/2}b_\omega(\Phi_{p,i}).
\]
For $n\ge1$ and $\phi:E_i\to E_j$,
\begin{align}
 (U_p^n)_{f^ni,i}
   &=p^{-n/2}b_\omega(\Phi_{p,f^{n-1}i}\cdots\Phi_{p,i}),
                                      \label{gr:power}\\
 h_{p,j}b(\phi)&=b({}^{f}\phi)h_{p,i}. \label{gr:equiv}
\end{align}
If $f^ni=i$, twice the real part of the block in
\eqref{gr:power} is
$p^{-n/2}(1+p^n-\#\bar E_i(\F_{p^n}))$.
\end{corollary}

\begin{proof}
Use Proposition~\ref{gr:coords}, $\deg\Phi_{p,i}=p$ and the
naturality identity
$\Phi_{p,j}\widetilde\phi=\widetilde{{}^{f}\phi}\Phi_{p,i}$.
For a return to $i$, the composite $\Pi$ is the $p^n$ power
Frobenius. Then
\[
 2\Re b_\omega(\Pi)=1+p^n-\deg(1-\Pi)
                  =1+p^n-\#\bar E_i(\F_{p^n})
\]
since $1-\Pi$ is separable with the indicated kernel.
For measurability fix $p$ and work on each of the finitely many
sectors over $F$. The graph of relative Frobenius is defined over
the corresponding residue field. Choose one thickness and high
rational widths. Its quotient, the four tests and the kernel
presentations for a finite interpolation grid use fixed matrices
on that sector. Their lengths are Borel functions of $\omega$ by
\cite[Lemma~9.21]{OA}. Interpolation and \eqref{gr:form} give the
four real coordinates, proving the assertion.
\end{proof}

\subsection{Crossing between different horizontal curves}

We give the local implication used in Section~\ref{sec:marks}.
It requires only the separate calibration of the two bands. The
relative Frobenius goes from the horizontal curve of the upper
band to that of the lower band.

\begin{proposition}\label{gr:cross}
Suppose the slots split by colours $g\in\Sigma$ and on colour $g$
an active vertical mark $y$ of type $i$ has packet labels on
$E_{gi}$. Assume the packet, pencil and restriction rules of
\cite[\S\S6.1--6.3 and Lemma~9.10]{OA} on these pieces. A dual
crossing down by $n\log p$ carries an upper colour $g'$ and label
$P'$ to $g=f^ng'$ and $P=f^nP'$, using the selected place on
the torsion field. Suppose the Borel phase projections for the
unit quaternions $\gamma_i$ have the following properties.
\begin{enumerate}
\item They specialize with their graphs, respect subbands, thickness
inclusions, active packets and pencils, and admit the simultaneous
approximations of \cite[\S9.6]{OA} for an event and its complement
by increasing trial tests. Any fixed finite set of trial axes can
be omitted and the approximations allow bounded changes to the
cone thresholds.
\item On a paired cone with a fresh horizontal mark $z$ of type
$gi$ the length form on each marginal phase part is given by
\eqref{mk:calibration}, also on specialization. In particular its
value on $\alpha y+\beta z$ is the integral of
$|\alpha\sqrt{\nu}\,\gamma_i+\beta|^2$ against a finite positive
measure independent of the vertical width, where $\nu=e^t$.
\end{enumerate}
Then at each evaluation the crossing to the upper band intertwines
the projections by
\begin{equation}\label{gr:crossing}
        g'=f^{-n}g,\qquad
        \gamma_i'=\gamma_i(U_p^n)_{gi,g'i}.
\end{equation}
In particular for $M_{i,gi}=\gamma_i$ with all other entries
zero, the change is $(t,(M,g^{-1}))\mapsto
(t+n\log p,(M,g^{-1})k_p^n)$ on every allowed interval.
\end{proposition}

\begin{proof}
Fix the evaluation and use the quotient by objects of evaluated
length zero. We adapt \cite[Proposition~9.30]{OA}. On a local
interval of duration $b$ the dual slots in the two bands interleave
by increasing thickness at each crossing by
$\Delta=b/(\nu_-\log p)$, where $\nu_-$ is the lower band's
infimum frequency. Their composites are thickness inclusions,
strict for cutting intervals. All comparisons in their common
increasing union can thus be made in finite stages.

First the two systems of projectors commute in this union.
Act on a lower slot by crossing up, applying an upper projector
and crossing back. The two permutations cancel on every finer
colour and label. For any finite list of lower trials use upper
readings omitting those axes. Upon removal of the corresponding
auxiliary factors the comparison acts externally to the lower
horizontal curves and test factors, which we keep fixed through
both crossings. Hence it preserves the summands and carries each
generating rectangle of a lower cone of slope $\lambda$ into the
cone with threshold increased by $2\lambda\Delta$. Naturality on
the pencil diagram, extended by \cite[Theorem~8.7]{OA}, gives
the same assertion for the pencil tests. Simultaneous approximation
for this bounded displacement (\oasrc{45094}{45108}{910}) gives
preservation of both summands of every lower projection. This
proves commutation. The same comparison applies to an active
cone with a fresh horizontal factor.

In the residue category we can make the thickness gap arbitrarily
small. For each fixed gap the crossings act on the tail of the
dyadic intervals and commute with subdivision. Truncation of the
finitely many earlier terms does not alter the residue object.
At equal thickness the two slot images in a common enlargement
coincide, since their sum is contained in arbitrarily small
enlargements of either and length is continuous. The same
argument identifies subbands, vertical markers and matched
packets. Letting the threshold displacement tend to zero gives
preservation of both active cones by the other band's projectors,
as in \oasrc{45157}{45161}{913}.

The products of the commuting projections give a joint law of
$(\nu,\gamma_i,\gamma_i')$ at this evaluation. For countable
additivity on the rectangle algebra, approximate a decreasing
sequence of finite unions with empty intersection from inside by
finite unions of compact rectangles, using the marginal laws with
arbitrarily small summable errors. Some finite intersection of
the compact approximants is empty, giving continuity at the empty
set. The mass fractions are independent of the vertical width $A$.
Indeed a projected length is affine in $A$ by pencil exactness and
lies between zero and the ambient length $C A$ for every $A>0$,
so is proportional to $A$.

Use horizontal marks $z,z'$ on $E_{gi},E_{g'i}$ respectively.
For the matched labels the relation in the special fibre is
$\bar P=\Psi\bar P'$, where $\Psi$ is the relative $p^n$ power
Frobenius from $g'i$ to $gi$. Put
$h=p^{-n/2}b_\omega(\Psi)=(U_p^n)_{gi,g'i}$.
Choose paired cone thresholds on $(y,z)$ and $(y,z')$ large
enough to include the matching rectangles of depth one on each
axis throughout the box. On a sufficiently high open rectangular
tail in the three widths $A,c,c'$ the primal map to any fixed
list of triple jet quotients of depth one factors through each of
the two paired cone quotients tensored with the remaining
horizontal factor. It also factors through the vertical slot
tensored with $G_{\Psi,d}$ for $d>2$ by Lemma~\ref{gr:graph}.
All three initial arrows are epimorphisms of pencil modules.
They remain so on joint parts, since the projections preserve
the vertical packets and cones and act externally to the two
horizontal factors. The factorizations and surjections persist
on positive completion by \cite[Theorem~8.7]{OA}.

Suppose a compact product cell of positive joint fraction $\eta$
misses the graph $\gamma'_i=\gamma_i h$. Fix $c,c'$ and $A_0$
in the tail and choose an integer $A_1>A_0cc'/\eta$. Take the
list given by $A_1$ distinct vertical packets exhausting the slot
at $A_1$, each with its two matching horizontal packets.
For this same list let $r(A)$ be the image length on the cell.
Then
\[
         r(A_0)\le C A_0cc'<C A_1\eta=r(A_1).
\]
At $A_1$ the vertical projections split the source and each pair
of horizontal quotient maps is surjective, proving the equality.

Subdivide the three coordinates of the cell into parts of
diameter at most $\ve$. Using representatives $B,\gamma,\gamma'$
fixed for the individual parts, take the rows
\[
 u_1=y-\sqrt B\,\gamma z,\qquad
 u_2=y-p^{n/2}\sqrt B\,\gamma' z',\qquad
 u_3=z-p^{n/2}h z'.
\]
Since
\[
 u_1+\sqrt B\,\gamma u_3-u_2
       = p^{n/2}\sqrt B\,(\gamma'-\gamma h)z',
\]
we can express $y$ as a sum of left multiples of the three rows
with coefficients bounded uniformly in the subdivision.
Apply \cite[Lemma~9.16, (9.21)]{OA} to each part. Its proof
(\oasrc{44705}{44719}{896}) represents the four basis multiples of
every marker on a single designated type, which is available by
Proposition~\ref{gr:tests}. It bounds the increase of $r$ by a
constant times the integral from $A_0$ to $A_1$ of the sum of
the three forms on their respective rows.

The third term is zero by Proposition~\ref{gr:coords}. For the
first term hold $B,\gamma$ fixed and sum over the upper parts.
By positivity we may include the whole upper marginal, giving the
lower form times $c'$. Its integrand is $O(\ve^2)$ by the lower
calibration. For the second term reverse the summation and use
the upper calibration. The two measures have fixed finite masses.
Consequently $r(A_1)-r(A_0)\ll (A_1-A_0)\ve^2$, a contradiction
as $\ve\downarrow0$. A countable cover of the complement by
compact product cells proves \eqref{gr:crossing} in the residue
category, simultaneously for the finite set of labels.

Finally take a lower projector times the complement of its
corresponding upper projector. This idempotent in the common
union vanishes in the residue category. On an interval of positive
integer duration $D_0$ realize it twice by $a:X_0\to X_1$ and
$a':X_1\to X_2$ with fixed thickness increases at each crossing.
Then $a'a=\iota a$ for the thickness inclusion $\iota$. Filter
$H=\operatorname{im}a$ inside $X_1$ by subdivision into intervals
of duration $b=2^{-n'}$. Strictness of $\iota$ gives
$\gr H\subseteq\operatorname{im}(\gr a')$ on each step,
identifying $\gr H$ with its image under $\gr\iota$.
By compatibility with shifts each such image has length $o(b)$
by \cite[Lemma~9.21]{OA}. Summing the $D_0/b$ bounds gives
$|H|=0$. Cutting the interval and comparing maps in a common
thicker target proves vanishing for every allowed duration and
gap (\oasrc{45206}{45212}{915}). Exchanging the two projections gives
the other inclusion. Formula \eqref{gr:crossing} is exactly
multiplication by $U_p^n$ on the right, with finite coordinate
$g^{-1}f^n$.
\end{proof}

\section{The group of the conjugate curves and local comparison}\label{sec:matching}

Frobenius can return to the isogeny class of a curve before it
returns to its label. The trace at the later return would then
give only the trace of a power. We close the path at the first
return to the class by means of a geometric isogeny.

\subsection{The relations imposed by homomorphisms}
Use the list of Section~\ref{sec:graphs}, including all conjugates,
and take $F$ large enough to contain $D$ and the CM fields.
Write $\Sigma=\Gal(F/\Q)$ and $\Sigma_D=\Gal(F/D)$. The labelling
satisfies \({}^g E_i=E_{gi}\) for $g\in\Sigma$. For instance, for a
curve over a subfield $L$ of $F$ one can index the conjugate
equations by the embeddings $L\hookrightarrow F$.

Use the matrices
\[
 a+b\mathbf j\longmapsto
 \begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix}
 \qquad(a,b\in\C)
\]
on the planes $V_i=\C^2$. In each geometric isogeny class choose
a representative $o$ and isogenies $\phi_i:E_o\to E_i$, with
$\phi_o=1$. Use the bases of Proposition~\ref{gr:coords} in which
\begin{equation}\label{ma:bases}
 b(\phi_i)=\sqrt{\deg\phi_i}\,1,\qquad
 b(c)=\diag(\iota_i(c),\overline{\iota_i(c)})
 \quad(c\in C_i=\End^0_{\Qbar} E_i).
\end{equation}
Here $\iota_i$ is the tangent space embedding and a superscript
zero denotes rational coefficients. Transport along an isogeny
identifies these embeddings, by its nonzero differential.
Every rational homomorphism within the class has the form
$\phi_j c\phi_i^{-1}$ with $c\in C_o$, so all these matrices
have algebraic entries.

In $K_0=\SU(2)^I\rtimes\Sigma$ write $(U,g)$ so that the
only nonzero block in column $i$ is $h_i=U_{gi,i}:V_i\to V_{gi}$.
Thus the product with $(U',g')$ on the right has block
$h_{g'i}h'_i$ in column $i$. We retain $g$ even if its permutation
of $I$ is trivial. Define the closed subgroup
\begin{equation}\label{ma:K}
 K=\{(U,g)\in K_0:
     h_j b(\phi)=b({}^g\phi)h_i
     \text{ for all }\phi\in\Hom_{\Qbar}(E_i,E_j),\ i,j\in I\}.
\end{equation}
Let $K_D$ be the inverse image of $\Sigma_D$ in $K$. There is an
exact sequence
\begin{equation}\label{ma:kernel}
 1\longrightarrow N\longrightarrow K\longrightarrow\Sigma
   \longrightarrow1,\qquad
 N=\prod_{o\ \text{non-CM}}\SU(2)
       \times\prod_{o\ \text{CM}}\T ,
\end{equation}
where $\T$ is the diagonal circle and the products range over the
chosen representatives.

Indeed, at each representative choose $h_o=1$ unless $g$ acts on
the CM field by conjugation, in which case take $h_o=\mathbf j$.
These blocks intertwine the endomorphisms. Put
\[
                   h_i=b({}^g\phi_i)h_o b(\phi_i)^{-1}.
\]
The isogenies have equal degrees on the two sides, so $h_i$ is
a unit quaternion. The description of rational homomorphisms
proves \eqref{ma:K}. This gives a lift with algebraic entries of
each $g$. For $g=1$ the free choices at $o$ are exactly the
centralizers of $C_o$, proving \eqref{ma:kernel}. Two CM curves
with the same imaginary quadratic field are geometrically isogenous,
since after scaling their complex lattices are commensurable in that
field. Thus each CM class is fixed by $\Sigma$, which acts on its
circle through the quadratic character of the field.

Replacing $\SU(2)$ by $\SL_2$ in this construction gives an
algebraic group $K^{\rm alg}$ over $\Qbar$, with kernel $N^{\rm alg}$
given by the same products of $\SL_2$ and diagonal tori. Write
$K_D^{\rm alg}$ for the inverse image of $\Sigma_D$.
The groups $N,K,K_D$ are Zariski dense in the corresponding
algebraic groups. This follows on the kernel from the density of
the circle in the torus and the complex span of
$\mathfrak{su}_2$ in $\mathfrak{sl}_2$, and then on every component
by the lifts just constructed.

\subsection{The action on Tate modules}
Fix a coefficient isomorphism $\overline{\Q}_\ell\simeq\C$ and
use it to compare matrices. On the covariant rational Tate modules
$V_\ell E_i$, choose symplectic bases over $\overline{\Q}_\ell$
using one generator of $\Q_\ell(1)$ for all Weil pairings.
At a CM representative put the two eigenlines in the order
\eqref{ma:bases}. Both occur once, as one sees from the action on
the rational homology of the complex torus, and we can scale the
second basis vector to give pairing one. Transport the bases by
$\phi_i/\sqrt{\deg\phi_i}$. Since an isogeny multiplies the pairing
by its degree, these bases are symplectic and give \eqref{ma:bases}
on all the Tate modules. See \cite[Ch.~I, \S\S12--13]{MilneAV}.

For $\sigma\in\Gamma_{\Q}$ let $\sigma_i$ denote its map from
$V_\ell E_i$ to $V_\ell E_{\sigma i}$, and write $\chi_\ell$ for
the cyclotomic character. On the double cover
$\widetilde\Gamma_{\Q}=\{(\sigma,z):z^2=\chi_\ell(\sigma)\}$
we obtain a homomorphism
\begin{equation}\label{ma:lift}
 t(\sigma,z)\in K^{\rm alg}(\overline{\Q}_\ell),\qquad
 g=\sigma|_F,\qquad h_i=z^{-1}\sigma_i .
\end{equation}
Indeed the determinant of every $\sigma_i$ is $\chi_\ell(\sigma)$
and naturality gives \eqref{ma:K}. We use the inverse images
$\widetilde\Gamma_D$ and $\widetilde\Gamma_F$ on this cover.

\subsection{First return to an isogeny class}
At a retained prime $p$ use an auxiliary $\ell\ne p$.
Take the place $w$ selected by a
local evaluation $\omega$, and write $f\in\Sigma$ for arithmetic
Frobenius there. By Corollary~\ref{gr:frob} the relative Frobenius
maps $\Phi_{p,i}:\bar E_i\to\bar E_{fi}$ give
\[
 k_p=(U_p,f)\in K,\qquad
 (U_p)_{fi,i}=p^{-1/2}b_\omega(\Phi_{p,i}).
\]
Indeed \eqref{gr:equiv} gives exactly \eqref{ma:K}.

\begin{proposition}\label{ma:local}
For an arithmetic Frobenius lift $\sigma$ at $w$, the elements
$k_p$ and $t(\sigma,\sqrt p)$ are conjugate by $N^{\rm alg}(\C)$.
Here $\sqrt p$ corresponds to the positive real root. The
$N$-conjugacy class of $k_p$ contains a representative with
algebraic entries. Its $K$-conjugacy class is independent of the
evaluation.
\end{proposition}
\begin{proof}
Consider a cycle of $f$ on the set of geometric isogeny classes.
Let $i$ be the chosen representative of its initial class, $h$ the
cycle length, $\alpha=\phi_{f^h i}:E_i\to E_{f^h i}$ and
$d=\deg\alpha$. For a block matrix $U$ over $f$ compare the returns
\[
              B(U)=\sqrt d\, b(\alpha)^{-1}(U^h)_{f^h i,i}.
\]
For the two elements in the proposition these are the realizations,
multiplied by $\sqrt d\,p^{-h/2}$, of the same rational endomorphism
\begin{equation}\label{ma:return}
 a=\widetilde\alpha^{-1}\Phi_{p,f^{h-1}i}\cdots\Phi_{p,i}
                           \in\End^0(\bar E_i).
\end{equation}
Here the tilde denotes reduction. On the quaternion side we use
composition and specialization in
Proposition~\ref{gr:coords}. On the Tate side specialization of
torsion of order prime to $p$ identifies the maps of $\sigma$
with the relative Frobenius maps. It applies to all the curves at
the same place.

In both realizations $a$ has determinant $\deg a$ and trace
$1+\deg a-\deg(1-a)$. These identities follow by applying the
norm or the Weil pairing to $a$ and $1-a$, and extend to rational
endomorphisms by clearing denominators. If the characteristic
polynomial has a double root, that root is rational and the
quaternion is scalar. Faithfulness then makes $a$ itself scalar.
Thus the two matrices are semisimple. For a non-CM class they
are conjugate in $\SL_2(\C)$, since a change of basis can be
rescaled to determinant one. On the compact side the return can
be diagonalized in $\SU(2)$ with algebraic eigenvalues.

For a CM class the endomorphism $a$ intertwines the specialized
field with its transform by $f^h$. If this action is trivial, the
centralizer of the field in $\End^0(\bar E_i)$ is the field itself.
Indeed under the real linear embedding of Proposition~\ref{gr:coords}
the centralizer after extension to $\R$ lies in the complex plane
inside $\HH$, so its rational dimension is at most two.
Consequently $a$ belongs to the specialized field. The two
matrices agree in the ordered bases of \eqref{ma:bases}.
If the action is conjugation, both returns are antidiagonal with
determinant one. Conjugation by $\diag(v,v^{-1})$ multiplies the
upper right entry by $v^2$, proving conjugacy in the diagonal
torus. On the compact side a unit $v$ brings the return to
$\mathbf j$.

To assemble the conjugacy, write $u_j,v_j$ for the source blocks
of the two systems. Starting with the conjugating matrix $B_i$ at
the initial class, set
\[
                    B_{fj}=v_j B_j u_j^{-1}.
\]
Within a class transport by $B_k=b(\phi)B_j b(\phi)^{-1}$ along
any isogeny $\phi:E_j\to E_k$. This is independent of $\phi$
because $B_j$ centralizes $C_j$. Equation~\eqref{ma:K} shows that
the two transport rules agree, and the return comparison is
precisely the consistency condition at the last step. This
constructs an element of $N^{\rm alg}$. The same procedure with
unitary bases puts the first $h-1$ arrows along the orbit of $i$
equal to those of a fixed algebraic lift of $f$. Once the return
is in the algebraic form above, the last arrow is algebraic too.
Equation~\eqref{ma:K} determines all remaining blocks in these
classes. This proves the assertion about algebraic entries.

Changing the place conjugates the Frobenius lift up to inertia,
which acts trivially here. Thus the resulting compact elements
are conjugate in $K^{\rm alg}(\C)$. They are conjugate in $K$
as well. Indeed the polar decomposition of a conjugating matrix
has unitary part in $K$ with the same finite label, by factoring
off a compact lift and decomposing each factor of $N^{\rm alg}$.
The positive part commutes with the initial unitary matrix, so the
unitary part alone effects the conjugacy.
\end{proof}

In particular, when $p$ splits completely in $F$, writing
$\mathfrak p=w|_F$, we have simultaneously for every $i$
\begin{equation}\label{ma:split}
       \Tr (U_p)_{i,i}
          =\frac{p+1-\#E_i(\OO_F/\mathfrak p)}{\sqrt p}.
\end{equation}
In a CM coordinate the first eigenvalue is $\iota_i(\lambda)/\sqrt p$
where $\lambda\in C_i$ specializes to Frobenius. Its polynomial
$X^2-(p+1-\#E_i(\OO_F/\mathfrak p))X+p$ shows that $\lambda$
is an algebraic integer of norm $p$. Each $\mathfrak p$
occurs in a sector of positive measure
$[F_{\mathfrak p}:\Q_p]/[F:\Q]$ in the construction of
Section~\ref{sec:marks}. Thus for each such place the joint
support contains a point with all these prescribed traces, since
the trace conditions are closed.

\section{Coefficient colours and simultaneous phase projections}\label{sec:marks}

For an axis of type $i$ we use the same vertical curve $E_i$ at every
coefficient embedding. On the colour $g\in\Sigma$ its horizontal
partner is $E_{gi}$. Thus a single vertical axis can be paired with
two different horizontal curves at the two ends of a crossing.
The graph relating those curves is the one in
Section~\ref{sec:graphs}. This choice is needed already when specifying
the Taylor rows in the construction of the restriction family.

Write $B=(I_0,H)$, $\ell=|I_0|$, $m=\ell H$,
$\nu=e^t$, $\nu_-=\inf_{I_0}\nu$, $\nu_+=\sup_{I_0}\nu$ and
$\bar\nu=\ell^{-1}\int_{I_0}\nu\,dt$. We use the dual convention
for cuts of slots, so thickness increases by inclusion.
At $w=m$ write $c_B$ for their cost divided by the full slot rank.
In particular $c_B\ge0$ by evaluation from a neutral source.

\begin{proposition}\label{mk:phase}
There is a common full restriction family of positive multiplier
with the following properties, first for $G=K_0$ and then, by a
change of phase, for $G=K$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Borel sets of $(t,x)\in\R\times G$ give commuting projections
on generic slots, compatible with subbands, age prefixes and changes
of scalar width. Their graphs specialize to the corresponding graphs
on every good local interval. Ranks on age grades, divided by the
multiplier, give a locally finite measure $\lambda(dt,dx,du)$ with
marginal $dt\,du$. At each evaluation the normalized lengths of the
specializations are the corresponding masses times the duration.
\item At $p\in\mathcal P$ and evaluation $\omega$ the coordinate
change from the lower to the upper band is
\begin{equation}\label{mk:transport}
     (t,x)\longmapsto(t+n\log p,xk_{p,\omega}^{\,n}),\qquad n\ge1 .
\end{equation}
Here $k_{p,\omega}\in K$ is the element of
Section~\ref{sec:matching}, the same for all axes, bands and powers.
The crossing maps intertwine the corresponding projections in
either direction on every interval of allowed duration. More
precisely, fix a Borel part and its translate. Denote the two
dual pieces at thickness $b$ on an interval of duration $d$ by
$J_-(b,d),J_+(b,d)$. We work modulo objects of evaluated
length zero. In a common thicker slot, writing
$\eta=\nu_-\log p$ for the lower band, we have
\begin{equation}\label{mk:packet}
 J_-(b,d)\subseteq J_+(b+d/\eta,d),\qquad
 J_+(b,d)\subseteq J_-(b+d/\eta,d).
\end{equation}
These inclusions are strict for cutting the interval.
\item Let $v$ be a real linear function of the real components
of the quaternionic matrix entries and the indicators of the
finite labels. For fixed sufficiently small $\ell$, every
$\delta>0$ and every bounded interval $A$,
\begin{equation}\label{mk:layer}
 \int_A c_B\{v(x)-\delta u/H>s\}\,ds
       \ll_{A,v,\ell,\delta}\nu_- H .
\end{equation}
The constants may also depend on the fixed curves and field.
\end{enumerate}
\end{proposition}

We prove the assertions for $K_0$ first. We will use the frame
argument in Section~\ref{sec:haar} only after proving separation
on $K_0$. That argument uses the hypotheses just stated on the
initial group.

\subsection{A single system of coefficient rows}

We adapt the construction in \cite[\S\S3--5]{First} and
\cite[\S\S6.12--6.40]{OA}. We specify where it depends on the
field of definition. Put $d_F=|\Sigma|$. For a finite list of
vertical axes $\alpha$ of types $i(\alpha)\in I$ take rational
symmetric matrix widths
\[
 A=\bigoplus_{i\in I} A_i,\qquad
 \rho(A)=\prod_i\Delta(A_i),
 \qquad
 \Delta(A_i)=
 \begin{cases}\det A_i&A_i>0,\\0&\text{otherwise}.\end{cases}
\]
An empty block has determinant one. A wall column is primitive
and supported on one type. Point columns are signed axes and sums
of two signed axes on distinct coordinates of one type. Put
$[v]=vv^t$ and $a(v)=(v^tA^{-1}v)^{-1}$ for $A>0$.

The unmarked system we construct has multiplier $\rho(A)$.
In the generic dual slot at every scalar width $w$ it has
a decomposition into rational cuts
\begin{equation}\label{mk:colours}
 S_B^\vee(w)=\bigoplus_{g\in\Sigma} C_g(B,w),
       \qquad |C_g(B,w)|=\rho(A)m/d_F .
\end{equation}
Each summand carries the packet rules of \cite[\S6.3]{OA} with
point labels on $E_{gi}$ for columns of type $i$. We give the
construction and prove the corresponding estimates below. The
decomposition concerns slots. We use the full source $T(w)$,
of rank $w\rho(A)$, for all colours together.

Fix $r\ge1$ axes, initial widths $R\,\id_r,W$ with $R,W$ positive
integers and a Galois coefficient field $L_0/\Q$ containing $F$.
Take the internal limit over $n$ divisible eventually by every
fixed integer. Apply \cite[Proposition~6.111]{OA} once to the
product basis of
\[
 \left(\bigotimes_{\alpha=1}^r
  H^0(E_{i(\alpha)},nR\Theta_{i(\alpha)})\right)\otimes_F L_0 ,
\]
where the inner tensor is over $F$. With $M_n=(nR)^r$ multiply
the units by $R^r/[L_0:\Q]$, as in \oasrc{38259}{38264}{665}. Thus
$m_n$ coefficient coordinates have multiplier $\lim_n m_n/n^r$.
There is one scalar width, one log frequency and one age $u$.

At any place of $L_0$ with embedding $\iota$, the coefficient
colours are the embeddings $\iota\sigma$ with
$\sigma\in\Gal(L_0/\Q)$. Group them by $g=\sigma|_F$.
The partition is an isogeny to the sum of the quotient slots
in the primal convention, locally an isomorphism at primes
unramified in $F$ (\oasrc{37744}{37766}{644}). This condition permits
ramification in $L_0$. The place selecting $\iota$ and the index
$\sigma$ have different roles. In each sector of places we retain
every colour.

A wall or a fixed vertical point uses the same coefficient matrix
on all colours. For a horizontal label $P\in E_{gi}(L_0)$ put
\begin{equation}\label{mk:row}
       Q_\sigma=\sigma^{-1}P\in E_i(L_0)
                      \qquad(\sigma|_F=g)
\end{equation}
in the row matrix of type $i$. A refinement by a Galois field
containing $F$ and $P$ makes this a fixed point on each part.
The cut on $C_g$ is the sum over these parts. This formula deals
also with points not rational over $F$. Conversely a fixed vertical
point $Q$ is obtained by taking $P=\sigma Q$ on each part of a
sufficiently fine finite partition and joining them. Hence all
the fixed vertical tests are available in the horizontal convention
of \cite[\S6.23]{OA}, \oasrc{38266}{38277}{666}.

We recall how the rows give the required finite diagrams. At an
index with wall entries $t_{v,j}$ and prime entries $s_p$ the
remaining widths are $A=R\,\id_r-\sum t_{v,j}[v]$ and
$w=W-\sum s_p$. The prime entries act on the scalar coordinate.
For $A>0$ take an empty frame, one point column, or signed coordinate
columns on distinct axes orthogonal for $A^{-1}$. Complete those
columns to rational orthogonal bases block by block, clearing
denominators and making each column primitive. If $V_i$ are the
resulting matrices and $a_\alpha$ the spans of all their columns,
the isogeny $\prod_i V_i^t$ has degree $b=\prod_i\det(V_i)^2$ and
\[
        A=\sum_\alpha a_\alpha[v_\alpha],\qquad
        b\prod_\alpha a_\alpha=\rho(A).
\]
A fixed positive twist supplies $b$ sections forming a basis on
the generic fibre of this finite map. Multiplying by them after
pullback embeds $b$ copies of the product space of degrees
$na_\alpha-O(1)$ into the residual space. The normalized dimensions
agree in the limit. These are the residual coordinates of
\cite[\S6.24]{OA}, with the ordinary bases of
Lemma~\ref{gr:horizontal} on each factor.

For the outer prime $L$ use the walls $[L]v^ty=jT_{i,k}$,
with one point of order $k$ in each block and the same point for
all its walls. The section with divisor $k[jT_{i,k}]$ pulled back
by $[L]v^t$ is raised to the power $nt_{v,j}/(kL^2)$.
The changes in logarithmic size, including denominators, are
$O_k(n/L^2)+o_n(n)$ for a fixed diagram. Indeed the rigidified
metric is preserved under pullback, and logarithmic bounds add
under products. As in \oasrc{38342}{38354}{668} one may normalize the
sections for a given local calculation to have nonzero reduction
at every place above its fixed good prime. Choose $k=k(L)\to\infty$
sufficiently slowly for the first $k$ requirements on the countable
lists of diagrams and primes. Absorb the vanishing extra scalar
width by the identity projections of \cite[\S6.23]{OA}.

Here are the details ensuring that the cut descriptions are
independent of these choices.
\begin{itemize}
\item The grid test of \cite[Lemma~6.125]{OA} applies after
a unimodular change in each block. Enlarge the line to a product
of degree $nc$ on each axis by a section nonzero generically on
the locus being tested. On the free coordinates use more than
$2rc/\epsilon$ distinct points each with jets of length
$\lfloor n\epsilon/r\rfloor$. By the degree bound their product
detects the first nonzero normal coefficient. The order on the
locus is therefore at least the grid order minus $n\epsilon$.
This also covers loci defined entirely in one block.
\item For wall orders in units of $n/L^2$ take $\epsilon=L^{-3}$.
At fixed $w>0$ subdivide a band of length $1/2$ into $L^2$
equal subbands, each of thickness $L$ and mass $1/(2L)$,
hence usable for large $L$ (\oasrc{38404}{38408}{670}). On each
use the test $(d(1-u/L)-L^2\sum_\alpha y_\alpha)_+$ for
required order $d$ in these units. Restrict to the prefixes
$u\le2w$ in all subbands. Their total mass is $w$, so they
jointly exhaust the tape at width $w$ (\oasrc{38429}{38437}{671}).
On these prefixes the
loss in order is bounded by $2wd/L+1/L+o_n(1)$ besides the
positive test level. Letting the level tend to zero and thinning the
divisors by an arbitrarily small amount thus bounds the codimension
of the tested join by $w\rho(A')$ for the thinned width $A'$.
The residual injection gives the other inequality at $A$.
Continuity gives equality, also on reaching the first singular
block, after which the quotient is zero. Taking the same grids
for recurring components gives the join rule for indices.
The triangle test of \cite[\S6.26]{OA} involves two walls and
their sum in one block. Their intersection loci are of the above
form by Smith reduction. The common $T_{i,k}$ gives the required
incidence, the coefficient of $st$ in
$\det(A-s[v]-t[v'])$ acquires the other determinants as factors,
and the vanishing of $H^1$ for the positive residual width used
to lift the two local equations follows by the product formula
for cohomology. Thus both area comparisons there have that same
factor.
\item For the jet profile $u+\sum\beta_\alpha y_\alpha<t_0$
on the residual coordinates, $y_\alpha$ denotes normalized Taylor
order. The comparisons of \oasrc{38569}{38609}{675} take place on
each fine colour with the fixed points \eqref{mk:row}. A single
noncoordinate column uses a grid of accuracy $1/L$ on its fibre.
The finite \'etale change of variables preserves the weighted
order in the normal parameters. Multiplication by the matrix
of auxiliary sections shifts it by at most the order of its
determinant, by the adjugate identity, and the wall factors shift
it by $O(n/L^2)$. These errors vanish after normalization and the
successive limits. Positive levels have continuous ranks by
integration in $u$. This proves independence of the completion
of the frame and compatibility with further projections. Since
\eqref{mk:row} respects sums and negation, the same argument gives
the incidence for signed sums.
\end{itemize}

\subsection{One restriction of the Gaussian lift}

On a fine colour the down sets of $u,(y_\alpha)$ have their
product volume fractions by the tensor basis of jet rows.
Distinct points on an axis give independent prefixes through its
span $a$, by Riemann--Roch below the degree and continuity at the
endpoint. The intersection fraction of prefixes at two distinct
points of depths $s,t\le a$ is $(s+t-a)_+/a$. Thus simultaneous
bases for two flags on each axis give the joint volume rule with
coordinates $y,a-y$ on that axis. The bases are used only for
ranks. This proves the inputs of \cite[Lemma~6.116]{OA},
\oasrc{38018}{38043}{656}, including when the points are defined only
over $L_0$ and we group fine colours afterwards.

Write $R_{L_1}=\log|\Delta_{L_1}|/[L_1:\Q]$ for the log root
discriminant. For an age cutoff $b_0$ and column cutoffs
$b_\alpha$ the height
per unit rank on one colour of a fixed Galois field $L_1$
containing $F$ and the labels is bounded by
\begin{equation}\label{mk:height}
 \begin{aligned}
 \mathcal B(w;b_0,\boldsymbol b)=\bar\nu\Big[&
  w+\sum_\alpha a_\alpha\widehat h_{g i(\alpha)}(P_\alpha)\\
  &+C\Big(b_0\{\log(2/\ell)+R_{L_1}\}
       +\sum_\alpha b_\alpha\log(ea_\alpha/b_\alpha)\Big)\Big].
 \end{aligned}
\end{equation}
Indeed the shifts for the jet matrices add, conjugation preserves
canonical height, and the discriminant in \cite[(6.65)]{OA} is
that of the colour field. In this formula and the integrated
additivity estimate \cite[(6.58)]{OA} unused axes have no effect
on the constants. For the latter apply the proof of
\cite[Proposition~6.121]{OA} with the selected curves, points
and spans fixed. On a fixed grid, the small spanning columns
for the annihilators of prefixes are obtained on each selected
factor by removing the point divisor and using a pencil of degree
two. Take their tensor products and identity matrices on all
other factors. This adds only the selected logarithmic bounds.
The resulting uniform width thresholds for the two radix
splittings give the same $o(\rho(A))$ error in (6.58).

At a good sector with arithmetic Frobenius $f$ the passage up
$n_0\log p$ matches $(\sigma,P)$ with
$(f^{-n_0}\sigma,f^{-n_0}P)$, so the coefficient point is
unchanged. Here we take the labels over an unramified subfield
and use a lift of $f$ if needed. For a change of point in the same
colour the local coordinates read $\iota P,\iota Q$. If the
congruence depth is $j$ in powers of $p$, a Taylor coefficient
of order $l$ of a section vanishing to order $k>l$ at the other
point is divisible by $p^{j(k-l)}$. This gives the two comparisons
of \cite[Lemma~6.118]{OA}, \oasrc{38060}{38076}{657}. In the presence
of wall packets of total depth $d<a$ on that column, work in the
same residual basis at both widths. At a retained prime $p\ne L$
the extra multiplier has order at most $nd/L^2$ at any residue
point since $[L]$ is \'etale. At finitely many distinct residue
points of total depth $b\le a-d$, the jet matrix before this
multiplication has residue rank $nb-O(1)$ by Riemann--Roch.
After multiplication a unit minor of size $nb-O(n/L^2+1)$
remains. By \cite[(6.73)]{OA} the relative loss tends to zero on
each fixed local interval, as in \oasrc{38635}{38653}{678}. This proves
the independence required for mixed lists of points and walls.

We verify that a single cut and scale in the proof of
\cite[Proposition~6.128]{OA} recover all these tests. Fix $r,R,W$.
For an integer parameter $N_0$ tending to infinity take
\[
 T=N_0^{100(r+1)},\qquad k_0^2\asymp N_0T^2,\qquad
 k_0\ \text{a power of two}.
\]
Choose $F\subseteq F_*\subseteq L_0$ Galois over $\Q$, with
$F_*$ exhausting the fixed number fields sufficiently slowly,
$[F_*:\Q]\le\log N_0$ and
$L_0=F_*((E_i[k_0])_{i\in I})$, $R_{L_0}\le N_0$.
Indeed for any dyadic $k$ the degree over $F$ of the joint
division field is at most $k^{4|I|}$ and ramification is confined
to a fixed finite set. The bound for the different in
\oasrc{36353}{36357}{598} gives log root discriminant $O_{F,I}(\log k)$
for $k\ge2$, also with any fixed additional field on changing
the constant. Galois stability follows from the presence of all
conjugates.

In the probability units of \oasrc{38660}{38683}{679} apply the common
Gaussian lift to the one initial tape. A simplex on a specified
colour has score $(1-u/H-\sum y_\alpha/B_\alpha)_+$ and zero
elsewhere. The laws and bounds (6.99)--(6.100) of \cite{OA}
follow from the preceding volume, height and local comparisons.
In particular a change of point in an aperture $H\le B_\alpha$
uses parameter $B_\alpha\nu_-j\log p$, and a translation by
$\log p$ uses $H\nu_-\log p$ for the lower band. At fixed data
the distance before lifting is $O(\sqrt{\text{parameter}})$,
uniform in the replacement point. The lift is isometric.
We detail the uses of the point lists in the remaining argument.

\emph{The search.} Use the identity colour of $F_*$ for every
small simplex. The lists consist of $T^2N_0^4$ negative integer
centres and the $k_0^2$ points of $E_{i(\alpha)}[k_0]$ on each
axis. A point outside $F_*$ still gives a flag by \eqref{mk:row}.
Two candidates remain distinct on every finer colour. Band
overlaps give precisely the fractional overlap covariances since
the scores on the overlap use the same ages. Independence of
prefixes for the distinct centres through total mass one follows
from \cite[Proposition~6.111]{OA}. For a point list it persists
after grading by earlier axes. Complete the depths to total $R$
on that axis. At either endpoint of an earlier grade the
intersections are independent and their ranks sum to its rank
by the volume formula applied to each label separately. This
splits the endpoint and then the grade. Iterate and shorten back
to the required depths. A reserved point of infinite order on each
curve supplies the reverse prefixes for every later choice by
the two point formula. Thus the chains of \oasrc{39345}{39370}{699}
have the same cell masses and can be completed before choosing
subsequent labels. The selection and trace averaging in
\cite[\S\S6.37--6.39]{OA} use these masses and covariances,
sampling without replacement within each list. Permutations of
the candidates there are choices in the search. They need no
realization by field automorphisms. This proves the same lower
bound (6.110) and its equality implication for arbitrary bounded
first flags independent of the auxiliary scales.

\emph{Moving the lists.} For the small simplices use primes with
$f|_{F_*}=1$. Then $f^{-1}$ permutes each division list, and
\[
          (f^{-1}\sigma)^{-1} f^{-1}P=\sigma^{-1}P .
\]
The full product of lists is preserved. For a specified test
colour $a$ on a fixed field $L_1\supseteq F$, prescribe
$f|_{L_1}=a$. The translated colour is the identity there and
$f^{-1}P$ is on the original vertical curve. We may now retain
the smaller test on the identity colour of $F_*$. At fixed
$N_0$ and scales the weighted Chebotarev count in
\oasrc{38894}{38913}{685} gives factors $1/[F_*:\Q]$ and
$1/[L_1:\Q]$, respectively. Indeed the local degree weights
distribute the places above each prime uniformly over its
Frobenius class. The digit and auxiliary ramp tests use all
colours. There is no factor for the joint division field.

For the subsequent replacements the points under comparison
are all on the corresponding $E_i$. Take multiples of a fixed
algebraic point of infinite order there, included eventually in
the exhaustion. A subsequence converges at all the finitely
many omitted places including the infinite ones. A fixed
translation by another multiple avoids every comparison point
at those limits, since each equality excludes at most one
translate. For the resulting points $P'$ and the finitely many
current comparison points $P$ we have, with the local degree
weights $n_v$,
\[
   \sum_{v\ {\rm retained}} n_v j_v\log p_v
       =\widehat h_i(P'-P)+O(1)
       =(1+o(1))\widehat h_i(P').
\]
This uses the double pole of the abscissa and the height pairing.
Choosing each height after the centre and the preceding heights
makes the other terms in the height bracket at most
$R\widehat h_i(P')/N_0$. The auxiliary comparison on this axis
uses a division point and $P'$ in reverse order coordinates.
These are the parameters and inequalities of
\oasrc{38919}{38945}{686}. Thus the comparison of ranks, equality in
the search bound and recovery of pair laws in
\cite[\S\S6.32--6.34]{OA} apply to this one lift.

Use the resulting inner filter at each $L$, then the outer
filter in $L$, for both the diagrams and the relaxed heights.
Each fixed outer test is a finite expression in the specified
coloured simplices, constants and digit flags. The minimizers
for a sector of weight $\omega_0$ with bounds $A_0,B_0$ on the
two references are bounded by $A_0+\omega_0 B_0$ and depend only
on $L,N_0$. Hence the arbitrary flag assertion just verified
applies to them. The change of units and transfer in
\oasrc{39697}{39728}{711} give the same heights and local charges on
specified strict levels and on the index quotients, by
\cite[Lemma~6.85 and Proposition~6.87]{OA}.

In particular, to transfer an inclusion through duration
$\eta_0(t'-t)$ use the first score at threshold $t'$ times
$\eta_0$, supported on its colour, and the matched support at
$t'$ as target. The charge against the target equals the trace
exactly when the strict levels reduce into it through their
respective durations. For independence the charge of the join
of the preceding supports against every positive integer dilation
of the next flag must vanish. On a prefix of duration $b$ the
level above $b/n$ of the undilated flag exhausts its support as
$n\to\infty$. This proves the converse by continuity of reduction.
Thus both tests of \oasrc{37200}{37207}{625} transfer also with prescribed
colours. Finite intersections on a frame have the volume ranks
by the midpoint calculation of \cite[Lemma~6.96]{OA} applied on
each colour. These arguments include the empty frame.

\subsection{Packets on a single colour}

Assemble the diagrams by \cite[Proposition~6.100]{OA} with the
block indices of \cite[proof of Proposition~3.1]{First}. To recall
the averaging, choose signed indices lifting the finitely many
widths under consideration. Each arrow induces a translation by
the difference between the resulting index and the chosen lift
of its target, of degree zero. Average over growing cubes in the
finitely generated free abelian group of these differences.
To obtain an initial index dominating the finite list for each cube,
cancel off-diagonal entries using signed pair sums inside each
block and raise the diagonal entries and the scalar width.
The translations add in composites and lose a vanishing fraction
of summands. This preserves all block commutations and all the
prescribed colour relations. Exhaust the axes by padding with
identity widths. The full empty frame is the original scalar
box, so the slot bound, maximal rank and fullness use all colours
together. The one-colour empty frame gives \eqref{mk:colours}
at large width by its rank and the independence just proved.
For each fixed $p$ this works on local intervals when $H\log p\le w$.
Transport to any width by a radix at another prime, using the
commuting isogenies and their local inverses there. The same
transport gives the colour decomposition on subboxes.

For a column $v$ of type $i$ on colour $g$ write $Y_{g,v}(P,b)$
for the packet of depth $b$ at $P\in E_{gi}(\Qbar)$. In the row
coordinates its condition is $y<b$, obtained on the age prefix
by letting $\beta\to\infty$ in $u+\beta y<\beta b$.
The fractions on this colour are those in \cite[(6.6)]{OA},
including wall labels. Indeed the wall increments preserve the
colour and their ranks on it are given by the determinant
difference divided by $d_F$. The point and wall independence
through the span was checked above. For this direct sum assertion
on reduction at $p$ we require the point labels to be defined
over a field unramified at $p$, with distinct labels on any one
column having distinct reductions at every place above $p$
(\oasrc{37153}{37160}{624}). Dyadic torsion labels satisfy both
conditions at the retained primes. For a single unramified
label $P$ we can complete its depth to the span using $P+T$
with $T$ a nonzero torsion point of order prime to $p$, enlarging
the unramified field if necessary (\oasrc{36366}{36368}{599}).
On diagonal widths the joint fractions for point packets on
different coordinate axes are products, and intersections under
these local hypotheses specialize exactly. Complete each selected
point packet to a partition into point packets on its axis. Each generic
intersection specializes into the intersection of the local parts.
These latter intersections are independent, by grouping by one
axis at a time. The specialized generic intersections exhaust
the length, proving equality. This argument also identifies the
specialized graph of each partition projection, using the
diagonal on its image and zero on its complement.

In the direction from a higher band to a lower band the labels
of a dual crossing transform by
\begin{equation}\label{mk:labels}
          (g',i,P')\longmapsto(f^n g',i,f^nP')
\end{equation}
for a displacement $n\log p$ and dyadic torsion labels. At fixed
colour the contact comparison gives inclusion of the triangles
of \cite[(6.27)]{OA} at $P,Q$ with thresholds $t_0,t_0+\epsilon$
through duration $\nu_-\epsilon L_v(P,Q)$, where
$L_v(P,Q)=\tfrac12\log^+|X(P-Q)|_v$ in that horizontal curve.
Both statements follow from the transferred comparisons by taking
prefixes and passing to the packet limits as in
\cite[\S6.16]{OA}. For contact we use only fields of labels
unramified at the prime being tested.

We need the sharp coefficient of $w$ in the cost, also on the
individual colours. For a single column, or coordinate columns
at diagonal widths, put $a_\alpha=a(v_\alpha)$,
$0<b_\alpha\le a_\alpha$. On $C_g$ we claim
\begin{equation}\label{mk:sharp}
 \frac{f\big(\bigcap_\alpha
          Y_{g,v_\alpha}(P_\alpha,b_\alpha)\big)}{|C_g|}
 \le \left(\prod_\alpha b_\alpha/a_\alpha\right)
                 \mathcal B(w;H,\boldsymbol b).
\end{equation}
Here $f$ denotes cost and the empty intersection is $C_g$ itself,
with $L_1=F$ allowed. To see this, work on one colour of $L_1$
and extend the scores by zero elsewhere. The proof of (6.59) in
\oasrc{37259}{37273}{627} first takes place on that colour. Indeed for
the scores $f_j$ the truncated minimum $g_*=\min(\epsilon,\min_j f_j)$
leaves a remainder $\sum_j f_j-g_*$ which is a maximum of allowed
sums and shifts. Submodularity by sorting, followed by (6.58)
for this remainder and $g_*$ in the first system, bounds the
integrated height of the minimum in the second by that in the
first up to $o(\rho(A))$.

Choose a common threshold $s\in[0,\epsilon]$ after averaging the
integrated estimate over the finite diagram, before passing to
its limit (\oasrc{37401}{37408}{632}). Continuity of the volume in
the threshold still holds with the fixed colour factor.
Use the simultaneous conditions
\[
             u<H-s,\qquad u+\beta y_\alpha<\beta b_\alpha-s
\]
in a sufficiently thick box at a large width $w'$. Fullness
bounds the difference between the slot and tape costs by $o(1)$
for the fixed box. For these fixed levels the cuts split over
subbands and are invariant under the radices. Their cost therefore
changes by their rank times $\bar\nu(w'-w)$, exactly the change
of the upper bound by \cite[Lemma~6.55]{OA}. This is the
cancellation in \oasrc{37471}{37492}{635}. Sum over fine colours
above $g$ at large width, using independence and submodularity.
The slopes add, so the same bound holds at $w$. Taking
$\beta\to\infty$, $\epsilon\downarrow0$ and $w'$ sufficiently
large at each step proves \eqref{mk:sharp} by lower semicontinuity.

For a grid with labels of order dividing a power of two $k\ge2$
take $L_1=F((E_i[k])_i)$. All the point heights vanish.
The discriminant bound above and summation of \eqref{mk:sharp}
over any subset of the grid cells at $w=m$ give
\begin{equation}\label{mk:grid}
  \frac{f(\text{join of cells})}{|C_g|}
     \ll \nu_-\log k
               \left(\frac H\ell+\sum_\alpha\frac{a_\alpha}{k^2}\right).
\end{equation}
Nonnegativity of costs justifies the summation. The constant is
independent of the number of axes.

The diagonal criterion \cite[Proposition~6.73]{OA} applies
within $C_g$ with the ordinary horizontal curve $E_{gi}$.
We spell out why its proof can be used on this cut. Prefix
intersections and induced packets on age grades commute with
specialization by the partition argument. At the three consecutive
spans in \oasrc{36382}{36389}{600} the Koszul sequence of the two walls
splits by colour generically. Its last map is onto on triangles
in each colour, by the one-column packet calculation. In the
slope argument use the saturated bundle on $C_g$. Saturating a
subcut there agrees with saturation in the whole dual slot.
The bound \eqref{mk:sharp} and the contact inequalities hold in
every sector with the horizontal points $P,Q$ as written. Thus
the sums of contact depths in \cite[(6.32)]{OA} use all places
with their original weights. In a fixed field enlarged to contain
the auxiliary points, the $H R_{L_1}$ term divided by the growing
point height tends to zero. Ordinary jet interpolation uses
Lemma~\ref{gr:horizontal} on $E_{gi}$. Consequently the slope,
interpolation and final concavity comparisons of
\cite[\S\S6.10--6.11]{OA} hold with every vertical rank multiplied
by $1/d_F$. In particular (6.8) holds with denominator the rank
of this colour times the horizontal width, also for a signed sum
column.

\subsection{Sections and the colour decomposition}

Apply Proposition~\ref{gr:tests} in the system just obtained.
Its separated flags and common places come from the realization
in \cite[Lemma~6.101]{OA}. We keep these quaternionic tests
through the subsequent strong extensions. Their Euler polynomials
are preserved by exact tensor transport and uniqueness of the
section functors \cite[Theorem~8.7]{OA}. Now give each vertical
block the section action for its own $E_i$. The action theorem
\cite[Theorem~7.2]{OA} allows any elliptic curve over $\Qbar$
(\oasrc{39754}{39765}{714}).

We use the argument of \cite[Proposition~4.1 and Remark~4.2]{First}
for the walls and the successive markings. Here is the required
naturality. Symmetrize within each type by normalized sums over
permutations, retaining the colour labels. When marking block
$i$, first construct the spectator equations of
\cite[Proposition~8.18]{OA} with the other blocks omitted.
Adjoining fixed widths $B_j$ on those blocks multiplies the
rank of every matrix of paths in the equations by
$\prod_{j\ne i}\Delta(B_j)$. Indeed the wall isomorphisms of
\cite[Lemma~6.36]{OA} compare finite sums at each positive
rational width with finite sums at identity width, intertwining
the active maps. A block failing positive definiteness gives zero. Thus adjoining
the other blocks acts exactly on the subquotients defined by
projections of solution spaces (\oasrc{43132}{43154}{832}). The
other walls and earlier sections give natural transformations.
In particular an earlier pencil remains exact on each such
subquotient. It is exact on generators, left exact on the kernel
of a matrix, and the three length multipliers add by affinity of
the determinant along the pencil direction. This gives exactness
on the kernel, then on projected kernels and their quotients.
The same applies to two wall labels on one column. Hence one
spectator filtration gives all the section graphs and preserves
the earlier covers.

For a main column choose a complete packet partition separately
in each colour, allowing wall packets, and take their direct sum.
At a retained prime $p$ every local use of such a partition
is subject to the unramified and distinct reduction conditions
above. The point labels used for the measurements are dyadic.
The spectator maps preserve each part at split widths, since the
main span is unchanged. They intertwine these projectors both
generically and locally. Thus each projector preserves the
solutions to the spectator equations and their coordinate
projections, in particular every filtration endpoint. For a dual
endpoint $U$ and a part $Y$ we have
\[
 \operatorname{sp}(U\cap Y)\subseteq
               \operatorname{sp}(U)\cap\operatorname{sp}(Y).
\]
The sums of the two lengths over the partition are both $d|U|$
on duration $d$, giving equality term by term. Subtraction at
adjacent endpoints gives the same assertion on each grade. The
rank of each colour is recovered on the sum of all grades.
The grade of each rectangle lies in the intersection of the
graded point packets. Completing to point packet partitions shows by
total length that these inclusions are equalities. This preserves
the incidence relations and grades the grid joins exactly.
The wall triangles pass by equality of the lengths of the sums
of wall images, since their meets are the product images.
By supermodularity
\[
        d(Y)\le d(Y\cap U)+d(Y+U)-d(U)
\]
for the degree in this orientation, so costs on the grades sum
to at most the original cost. For the diagonal estimate tensor
the filtration with the full horizontal bundle of $E_{gi}$.
Each new generating rectangle maps into the grade of the old
one. The same inclusion for finite joins preserves the rank
bound, as in \oasrc{44022}{44028}{870}.

At split widths the representatives of the section graphs on
the auxiliary block are constructed before adjoining the main
axes, and so are their lifts through the spectator filtration.
Extending them by the main block leaves these lifted cuts
invariant under the partition projectors just considered.
On grading one recovers the projectors onto the graded summands
of the same decomposition (\oasrc{44048}{44050}{872}).

Finally the diagonal transfer from auxiliary axes to the desired
axes uses stabilized cokernels of difference walls and correcting
wall maps (\oasrc{43103}{43126}{831}). All split by colours. The
normalized cokernel of a correcting map on a colour is bounded
by that of the full map, which tends to zero. For rational packet
depth $b$ use on that colour the primal annihilator subsystem at
width $A-b[v]$ of \cite[Lemma~6.52]{OA}. Its proof uses the
one-column rule, wall maps and lengths, already verified in each
colour. The shift avoids the auxiliary axes. Compose with
restriction before taking the limit, so that the section sends
the subsystem into the image of its stabilized restriction.
The correcting isomorphisms in the limit preserve these images
on both systems. Dualizing gives packet preservation, and
continuity gives all real depths. In each normalized limit the
empty frame bound, \eqref{mk:grid} and the single packet bound
of \cite[(6.9)]{OA} control the cuts at fixed widths. Thus degree
relaxation and specialization in \oasrc{44030}{44034}{871} apply.
This proves the required marked packet rules, including
\eqref{mk:labels}, after all blocks have been treated. From here
on only dyadic labels are needed.

\subsection{Measurements with a fixed vertical curve}

Fix $g,i$. A trial pairs a vertical marker $y$ of type $E_i$,
width $a$, with an ordinary horizontal marker $z$ of type $E_{gi}$,
width $c$. On $C_g$ match the packets at the same point of
$E_{gi}[2^\infty]$. A cone of threshold $e$ and slope $\lambda_0$
is the join over subboxes of the matched rectangles of depths
$b,b'$ satisfying
\[
       \lambda_0 u+\nu b+b'\le e,\qquad \lambda_0\ge\nu .
\]
The vertical depth $b$ here is unscaled. For more pairs we sum
their depth contributions. A cell means a subband and an age
interval, the latter taken as a grade of prefixes.

We explain the applicability of \cite[Proposition~9.6 and
Lemma~9.10]{OA} to this pairing. In the proof of the paired
restriction formula the reflection of a label, comparison with
two ordinary systems and interpolation on the ordinary diagonal
all take place on $E_{gi}$. The vertical input consists of the
packet partitions, product fractions, shortenings and the
diagonal bound on this colour. In particular the ordinary
diagonal in \oasrc{44185}{44203}{876} is on two copies of $E_{gi}$.
All these comparisons therefore apply. On a cell the rank
fractions for unions and intersections of the resulting tests
are computed by replacing $\nu b+b'$ for each distinct pair by
a conditionally independent uniform variable on
$[0,H_{a,c}]$, where $H_{a,c}=\nu ac/(\nu a+c)$, retaining the
same variable for repeated tests of a pair. The formula also
holds locally. In the open range $e-\lambda_0u<H_{a,c}$ on
the closed cell the primal quotients and differences of nested
tests are pencil modules. Indeed shortening is onto on rectangles,
the pencil maps cover them jointly and the length is separately
affine by $ac/H_{a,c}=a+c/\nu$. On a part invariant under subband
and packet projections on the paired axes use its own mass on
$(t,u)$ in this calculation, by \oasrc{44426}{44438}{886}.

For two disjoint trials of the same $(g,i)$ we need the vanishing
mixed derivative in the directions
$(y_1\pm y_2)^2,(z_1\pm z_2)^2$ with equal signs.
In the proof of \cite[Lemma~9.13]{OA} the intermediate line
\[
     n(y_1\pm y_2)^2+n(z_1\pm z_2)^2+b(y_1^2+z_1^2)
\]
is an external product. The two unimodular substitutions are made
on the vertical block of type $i$ and on the horizontal block
of type $gi$, respectively. By signed incidence the vertical
image is in the packet at $P_1\pm P_2$ of summed depth.
For the horizontal jets the parameter of the signed sum belongs
to $(x_1,x_2)$ in local parameters at the two points, and
$(x_1,x_2)^{l_1+l_2-1}\subseteq(x_1^{l_1},x_2^{l_2})$ for positive
jet lengths $l_1,l_2$. Thus the image lies in the paired cone
on the sum variables at threshold $e_1+e_2$. The diagonal bound
on this column gives the image bound
\[
          R_g(bn)^2(e_1+e_2)(1+\nu_-^{-1})/n
\]
of \cite[(9.17)]{OA}, with $R_g$ the rank of the colour at the
four unit widths. The local bound acquires the duration, since
the specialized kernel lies in the local kernel. The comparison
by pencils above and below the indicated line in
\oasrc{44567}{44573}{891} now bounds the growth in the two directions
together by a linear function. Separate affinity and nonnegativity
give zero mixed derivative.

For each $(g,i)$ and each pair of positive rational squares
$(a,c)$ reserve infinitely many separate vertical axes of type
$i$. Enumerate all these trials together. For every trial adjoin
on the entire family the horizontal factor and the direct sum
\[
   \bigoplus_{q,\epsilon_1,\epsilon_2}
        W_q[1,1]^{\oplus4},\qquad
 q\in\{1,\mathbf i,\mathbf j,\mathbf i\mathbf j\},\quad
 \epsilon_1,\epsilon_2\in\{1,-1\}.
\]
The two marks of $W_q$ have types $E_i,E_{gi}$ in this order.
We read the trial only on $C_g$. Take the initial products in
one trimmed ultrapower as in \oasrc{44966}{44982}{906}. In detail,
for $a=m_1/n_1$ use $m_1$ copies of a neutral factor whose
product with the auxiliary factors, with this multiplicity,
has rank one. To omit the trial remove that product, use $n_1$
copies of the neutral factor and allow the vertical width to
vary. Restoration uses
\[
 W(m_1/n_1)^{\oplus n_1}
 \simeq W(1/n_1)^{\oplus m_1 n_1}
 \simeq W(1)^{\oplus m_1}
\]
on this axis, by the monomials of a pencil of step $1/n_1$.
The maps commute on separate axes and preserve the colours and
other packet partitions, as do their inverses by equality of
lengths. Coherent omission of any finite list follows from
\cite[\S5.9]{OA}. In particular one may leave a vertical axis
active and adjoin different temporary horizontal partners at the
ends of a crossing. The permanent factors stay fixed.

Let $r_1,r_2$ be the marks of the test and $\delta_0=1/100$.
The two pencil steps are
\[
 \delta_0(\sqrt a\, y+\epsilon_1 r_1)^2,\qquad
 \delta_0(\sqrt c\, z+\epsilon_2 r_2)^2 .
\]
Each is within one type. Take $e<\inf H_{a,c}/4$ and
$\lambda_0\ge\nu_+$ constant. The steps with either sign
stay in the positive completion since each is bounded by
$2\delta_0$ times its diagonal block. In the two successive
doublings take as positive outcome the dual cut of the pencil
quotient at the positive twist. Success requires both positive
outcomes and the cone. Its label is $\epsilon_1\epsilon_2 q$.

On diagonal widths the colour projections are natural idempotents
on the generic and local pencil diagrams. By
\cite[Theorem~8.7]{OA}, \oasrc{42826}{42832}{820}, they extend to
the positive domain. We check specialization of the trial law,
since taking just one colour of a pencil quotient could affect
the comparison of twisted lines. Regard an initial event in
$C_g$ as a cut of the full dual slot and take its primal quotient.
Present a completed line by a kernel between sums of high
diagonal lines, with matrix $M:S\to T$ on the full values.
If $K_S,K_T$ define the event quotients there, the length on
the completed line is
\[
                         |M^{-1}K_T|-|K_S|.
\]
The specialization of the preimage is contained in the local
preimage, whereas $K_S$ specializes with its prescribed length.
Hence the normalized length cannot decrease. At interior diagonal
widths there is equality by the paired formula. Average the
nonnegative difference over the vertices of a small parallelepiped
centred at such a width with edges in square directions spanning
the width space. Separate affinity gives zero average, hence
equality locally and then everywhere by polynomial identity.
This works also in the residue category.

Taking differences gives the lengths on the initial grades.
For the pencil outcomes the two filtrations of doubled lines
give the grades at the signed twists. On adjoining one atom of
an upper set of outcomes, the increase in length is at most that
of the corresponding initial grade on the corresponding pencil
line. These bounds sum to the whole length by the two filtrations,
so each is attained. This is the argument of
\cite[Lemma~9.25]{OA}, \oasrc{45004}{45022}{907}. It gives a consistent
law on each colour for trials on separate axes of a fixed type,
with increasing Boolean tests realized by sums and intersections
and distance equal to the probability of symmetric difference.
Successive inclusions under specialization are equalities by
these lengths. The statements extend by metric completion.
No integral lift of the colour idempotent on the tape was used.

\subsection{The joint projections and their calibration}

Here we give the measurement calculation to specify the normalization
of the forms used in Proposition~\ref{gr:cross}. Use probability
conditional on $g$. Put $D_0=(e-\lambda_0u)_+/\nu$ and
$\beta_0=\delta_0^2/(64\sqrt{ac})$. With $I_q^\pm$ the indicators
of success with labels $\pm q$, set
\[
 J_q=(I_q^++I_q^-)/2,\qquad
       -2\beta_0\Re(qV)=(I_q^+-I_q^-)/2 .
\]
These four real equations specify the quaternion $V$. Conditional
on $(t,u)$ within the colour, the moments for distinct trials
are
\begin{align*}
  \E J_q&=A_0=\frac{(2+4\delta_0+\delta_0^2)D_0(c+\nu a)}{64ac},
     &\E (J_qJ'_{q'})&=A_0 A'_0,\\
  &&\E(V\cdot V')&=\nu D_0D'_0 .
\end{align*}
Indeed the cone polynomial before adjoining the test has diagonal density
$D_0(c+\nu a)$ per unit multiplier. The test factor has length
two at $(1,1)$. Averaging the two square increments over signs
gives the additional terms $4\delta_0,\delta_0^2$ times that
density. For the difference only the product of the two mixed
increments survives. It gives the mixed entry of the cone by
the contraction of \cite[(8.8)]{OA}. For two trials the half
sums use the product of the diagonal densities. In the scalar
product the contraction is
\[
 \tfrac14\sum_q w_q(y,z)w_q(y',z')
                 =-\tfrac12 e(y,y')e(z,z')
\]
by \cite[Proposition~8.13]{OA}. Averaging the two vanishing
derivatives proved above gives density $-2\nu D_0D'_0$ for the
product on the right before its coefficient. These calculations
are on each cell, with the normalization of
\oasrc{45049}{45060}{909}.

For identical trials with $e>\lambda_0 H$ and large enough
widths, the means of $V/(\sqrt\nu D_0)$ converge in $L^2$.
Indeed the conditional scalar product between distinct normalized
terms is one, so the squared distance of means on disjoint
batches of sizes $m_1,m_2$ is $O(1/m_1+1/m_2)$. Comparing with
a fresh batch proves independence of the choice of trials and
admissible parameters. Write $\gamma_i$ for the limit on $C_g$.
Then $\E(|\gamma_i|^2\mid t,u)=1$ and for an omitted trial
$\E(V\cdot\gamma_i\mid t,u)=\sqrt\nu D_0$. The empirical
frequencies for the two labels converge in $L^2$ to
\begin{equation}\label{mk:rates}
          A_0\mp2\beta_0\sqrt\nu D_0\Re(q\gamma_i).
\end{equation}
Indeed the centred $J_q$ are pairwise orthogonal, as are the
differences $V-\sqrt\nu D_0\gamma_i$ on distinct trials.

To remove age from these tests let $e\to\infty$ with fixed slope
and $a,c$ asymptotic to sufficiently large fixed multiples of $e$.
The rates become $A_*(t)\mp B_*(t)\Re(q\gamma_i)$ in the limit,
with continuous coefficients and $B_*>0$. The same limits hold
under bounded displacements of $e$. Thresholding a frequency of
success is an increasing test, so the two signs realize both
directions of any coordinate inequality with null boundary,
using subbands to approximate the continuous thresholds. Choose
faces null for the sum of any finite list of relevant laws.
The same tests then approximate each Borel part and separately
its complement on all those boxes and widths. They give complementary
cuts by the isometry. A third batch omitting both finite sets
of axes compares any two approximations, as in
\oasrc{45086}{45110}{910}. The graph of the projection specializes
by the diagonal and zero decomposition used above.

Such a projection intertwines section arrows and shortenings on
any fixed active axes. Indeed use trials off those axes. The
arrows respect all generating rectangles and hence the cone
tests, and respect the twisted pencil quotients by naturality
in \cite[Theorem~8.7]{OA}. Apply the same approximations to the
two ends and use continuity of images in rank distance. The
argument applies also to a projection for a partition into point
packets on an omitted axis. Its parts split the other point packets by the product
fractions, and it commutes with the actions on the trial axes.
Thus every point packet on an omitted axis is preserved.

In particular projections for different types commute. Omit the
finite list of trials used in a test of the second type. The
projection of the first type acts externally to their auxiliary
factors on restoration. It preserves their rectangles by the
preceding packet argument and their pencil tests by the same
extension of natural transformations. Thus it preserves both
limiting cuts of the second type. This proves commutation
generically and on reductions. Form products on each colour
and take the direct sum over colours. Finite intersections
specialize with equality, by independence of the local parts
and equality of total lengths.

For clarity, the resulting masses on finite unions of rectangles
are countably additive. For a decreasing sequence with empty
intersection approximate each term from inside by finite unions
of compact rectangles using marginal regularity with errors of
arbitrarily small sum. Some finite intersection of the compact
approximants is empty. Thus the masses decrease to zero.
The same argument includes the age variable, assigning ranks
to successive grades by subtraction on prefixes. The law has
$(t,u)$ marginal $dt\,du$ after restoring the box mass and
summing the colour contributions. No splitting in age is needed.
Completion in rank distance gives projections for all Borel sets
in frequency and phase. They agree on subboxes, preserve age
prefixes and intertwine changes of scalar width by the common
approximations at the two ends. On any active axis the projected
rank is affine in the positive width by pencil exactness and
bounded between zero and a constant times the width. Hence its
constant term is zero, and normalization removes the dependence
on every active width. Theorem~6.66 of \cite{OA} gives the asserted
lengths at every evaluation.

For a cone on an active pair, the normalized rank and Hermitian
form on a cell restricted to any joint phase part $W$ are
\begin{equation}\label{mk:calibration}
       \int_W D_0(c+\nu a)\,d\lambda_*,
       \qquad
       \int_W D_0|\alpha\sqrt\nu\,\gamma_i+\beta|^2\,d\lambda_* ,
\end{equation}
where the row is $\alpha y+\beta z$, the multiplier is taken
at unit widths on the pair, and $\lambda_*$ is the raw rank
measure, including the colour mass. Here $|\gamma_i|=1$ almost
everywhere. We give the argument since the conditional moments
alone do not identify the mixed entry on joint parts.

The rank follows from the invariant part of the paired formula.
On the single phase the mixed entry is the integral of the
omitted $V$, since the projector acts externally to its test.
Positivity \cite[Corollary~8.14]{OA} bounds its norm by the
geometric mean of the diagonal entries, the integrals of
$\nu D_0,D_0$. Subdivide in $t$ and then test on all cells
and phase parts. It follows that
$|V_0|\le\sqrt\nu D_0$ for $V_0=\E(V\mid t,u,\gamma_i)$
within this colour. Expanding
$\E(|V_0-\sqrt\nu D_0\gamma_i|^2\mid t,u)$ gives an upper bound
of zero by the two limit moments. Taking $D_0>0$ gives
$|\gamma_i|\le1$, hence equality by its second moment.
This proves the formula on the single phase. As in
\oasrc{45120}{45137}{911}, the mixed entry is independent of the
two widths by the vanishing of a square derivative followed
by a mixed derivative with a common endpoint. This extends
the calculation from the trial range to the open pencil range.

On a part $A$ of the single phase where $\sqrt\nu\,\gamma_i$
is within $\epsilon$ of $s_0$, positivity and additivity bound
the form on $W\cap A$ at $y-s_0z$ by
$\epsilon^2\int_A D_0\,d\lambda_*$. Its value on $z$ is
$\int_{W\cap A}D_0\,d\lambda_*$. Cauchy--Schwarz therefore
bounds the error in the mixed entry on $W\cap A$ by
$2\epsilon\int_A D_0\,d\lambda_*$. Sum over a finite such
partition and let $\epsilon$ decrease to zero. Continuous
thresholds and slopes $\lambda_0(t)\ge\nu$ follow by lower
approximation of the thresholds and upper approximation of
the slopes on subbands. The two diagonal entries of the
difference tend to zero, hence so does the mixed one.
The specialized formula follows by the same kernel comparison
at twisted lines, now with the projected cone as initial event.

\subsection{Transport and the cost of separating phases}

On colour $g$ put $x_*=(M,g^{-1})$ with $M_{i,gi}=\gamma_i$
and other entries zero. This defines the raw phase in $K_0$.
All the hypotheses of Proposition~\ref{gr:cross} now hold, by
\eqref{mk:labels}, the simultaneous approximation with omitted
axes and \eqref{mk:calibration}. In particular its two temporary
partners are $E_{gi}$ and $E_{g'i}$ with $g'=f^{-n}g$, and
$(f^n\sigma)^{-1}(f^nP')=\sigma^{-1}P'$ on the fine colours.
Hence the new entry is $\gamma_i(U_p^n)_{gi,g'i}$.
The finite label changes to $g^{-1}f^n$, giving exactly
\eqref{mk:transport}. All components use the same evaluation.
The sector of every fixed field is selected consistently under
restriction and has its local degree weight by the barycentre
formula of \cite[Theorem~6.66]{OA}. For a fixed evaluation we
may pass from rectangles to Borel parts by approximation in the
sum of the source measure and the pullback of the target measure.
This proves intertwining simultaneously on finite partitions.
The dual crossings increase thickness by $d/\eta$ on duration
$d$, in either direction. Their path rule and strictness for
interval cuts give \eqref{mk:packet} by passing to the corresponding
summands. This uses no invariance of the rank measure under the
translation.

We next prove \eqref{mk:layer} on $K_0$. First work on $C_g$,
measuring the cost of a subcut in the full dual slot and dividing
by $|C_g|$. The empty frame case of \eqref{mk:sharp} gives
$O_{F,\ell}(\nu_-H)$ for the colour, a subband and an age
prefix, using $w=m$ also on the smaller boxes. For a subband
of length $l$ this uses boundedness of $l\log(2/l)$. For the
summand and pencil events on the whole slot the same bound
per unit rank follows from their restriction family sequences,
as in \oasrc{45274}{45278}{917}. The kernel of the primal quotient
has nonnegative degree at $m$ by generic evaluation from its
own neutral source. Intersect with $C_g$ using submodularity
and nonnegativity. The ratio of the normalizing ranks is $d_F$.

For the cone event we justify the use on a single colour of
\cite[Proposition~9.11]{OA}. In the approximation by translations
of \oasrc{44503}{44531}{889} enlarge the vertical width to a rational
$a'$ just above $a+c/\nu_-$. Take the saturated subbundle on
the colour as source, with the horizontal factor on $E_{gi}$.
The initial cut at threshold $t_0$ is the sum over $0<u_0\le H$
of the coloured prefixes through $u_0$ tensored with the horizontal
packet at the offset of depth $(t_0-\lambda_0u_0)_+$. Its cost
per source rank is $O(\nu_-H/\ell+c)$ by the prefix bound and
the ordinary packet bound, summing the degree identity for
products over a lower set as in \oasrc{44505}{44508}{889}.

For averaging over $[T-D_1,T]\subseteq[0,\inf H_{a,c}/4]$ put
$S=\nu_-a+c$, $s=D_1 2^{-j}$ and choose a power of two $k$
with $k^2\asymp S/s$ and $\nu_+ a'/k^2\le s/4$.
Translate on the horizontal factor by the vertical grid label
and then shorten the vertical axis. The two inclusions with
threshold errors $s/4$ in the averaging argument follow from
$\nu a'>\nu a+c$ and the rectangle replacement of
\cite[Lemma~9.8]{OA} on this colour. For the pole bound decompose
the integral torsion translations by characters. On each
summand a binary digit of the exponent acts by two roots of
unity on complementary unions of cells in $C_g$. Its graph
is the sum of the two scalar graphs. Integral shears and
\eqref{mk:grid} bound its cost by the sum of the two grid costs.
The source cost is nonnegative, and the final shortening
restricts integrally to the saturated colour subbundles. Thus
the total pole per unit source rank is
\[
           \ll \nu_-(\log k)^2(H/\ell+a'/k^2).
\]
The summation of poles with weights $2^{-j}$ in
\oasrc{44484}{44501}{888} and the source to target ratio
$a'/a\to1+c/(\nu_-a)$ give the mean cone cost bound
\[
 \ll \left(1+\frac c{\nu_-a}\right)
      \left\{c+\left(\frac{\nu_-H}{\ell}+D_1\right)
                         \log^2(S/D_1)\right\}.
\]
The colour fractions have cancelled.

For nonnegative bounded variables whose strict upper sets belong
to the closure of the increasing tests put
$\mathcal C(X)=\int_0^\infty c_B\{X>s\}\,ds$, using the current
normalization on the colour. This is subadditive. Sort a sum of
indicators by successive maxima and minima, decreasing total cost
by submodularity. The output consists of the level indicators of
the sum. For general variables use equal mesh sizes with offsets
chosen by averaging the costs, then lower semicontinuity and
Fatou's lemma. Uniform bounds pass under bounded convergence
in probability since levels converge in measure at continuity
thresholds. All strict levels are recovered by right continuity.
Shifting by constants gives the bound on bounded level intervals
for signed variables. A bounded Lipschitz function of $t$ with
uniform Lipschitz constant has this bound with either sign, by
expressing step approximations using prefixes and suffixes.
Multiplication by such a nonnegative function preserves the
bound. For $X\ge0$ use
\[
 \mathcal C(X\one_E)\le\mathcal C(X)+\|X\|_\infty c_B(E)
\]
on its successive levels and sum with the mesh weights.
For signed $X$ shift first and subtract the corresponding multiple
of the function afterwards. The same proof works for a bounded
nonnegative multiplier satisfying the integrated bound with
either sign. The variable $-u/H$ has it by age prefixes.

Fix a large $M_0$, use rational squares $a,c$ sufficiently close
to $100M_0H,100M_0\nu_-H$ and take $\lambda_0=2\nu_-$.
Use two ranges of thresholds $e_j=b_j M_0\nu_-H$ with
$1\le b_1\le2$, $3\le b_2\le4$. Both satisfy the cone condition
and the preceding mean bound is $O_{M_0,\ell}(\nu_-H)$ on each.
By Fatou's lemma applied to the batch averages of cone costs
choose one threshold in each range with this bound along an
unbounded sequence of batch sizes. Success is an intersection
with the summand and pencil events. Thus subadditivity and
\eqref{mk:rates} give the integrated bound for each limiting
rate. Positive Lipschitz rescaling gives the variables
\[
 (b_j-2u/(M_0H))\big(A_1(t)\pm\Re(q\gamma_i)\big),\qquad
 A_1(t)=\frac{(2+4\delta_0+\delta_0^2)(c+\nu a)}
                    {2\delta_0^2\sqrt{\nu ac}} .
\]
The rescaling factor $32\sqrt{\nu ac}/(\delta_0^2 M_0\nu_-H)$
and $A_1$ are uniformly bounded and Lipschitz. Add opposite signs
at the two thresholds, divide by $b_2-b_1$ and subtract the
term in $A_1$ independent of age. This gives
\[
       \pm\Re(q\gamma_i)
           -\frac{4A_1(t)}{(b_2-b_1)M_0}\frac{u}{H}.
\]
By increasing $M_0$ we may add a nonnegative Lipschitz multiple
of $-u/H$ to obtain any prescribed positive age coefficient.
This is the calculation of \oasrc{45298}{45321}{918}.

These last levels are strict subgraphs on the corresponding
single phase and age. They give the same cuts in the joint
system, by pulling back the phase partitions and approximating
from below by simple profiles. Hence we can add the signed tests
with nonnegative weights on a fixed colour, distributing any
desired age coefficient among them. Finite labels are constant
there. Taking the join over the colours proves \eqref{mk:layer}
on $K_0$.

\begin{lemma}\label{mk:sep}
For $G=K_0$ or $K$, a compact subset $A$ of an open set $O\subseteq G$
and fixed sufficiently small $\ell$, there is a lower semicontinuous
profile $P$ with
\[
     H\one_{I_0\times A}\le P\le H\one_{I_0\times O}
\]
whose slot kernel is rational and whose slot cost at $w=m$,
divided by the multiplier, is $O_{A,O,\ell}(\nu_-H^2)$.
\end{lemma}
\begin{proof}
Given \eqref{mk:layer} for the group in question, separate each
point of $A$ from each point of $G\setminus O$ by a real affine
function of the matrix entries and the finite indicators, greater
than two near the former and negative near the latter. Take
finite minima for fixed first point and then a finite maximum
by compactness. The resulting continuous function $\varphi$
has these bounds on the two compact sets. The empty cases use
the zero or full profile. By submodularity the bound applies to
$\varphi-u/H$, since the age term is common. For some $s\in(0,1)$
the strict upper set has normalized cost $O(\nu_-H)$. Take
\[
           P=H\one_{I_0}\min(1,(\varphi-s)_+).
\]
The cut of its strict subgraph is obtained by increasing simple
approximations with age prefixes. Its finite cost gives rationality,
and multiplication by $m$ gives the bound.
\end{proof}

\subsection{Choosing the phase in the subgroup}

We have proved Proposition~\ref{mk:phase} and Lemma~\ref{mk:sep}
on $K_0$. The rotations already belong to $K$ by
Section~\ref{sec:matching}, so $x_*K$ is fixed under every
crossing. Apply Lemma~\ref{ha:frames} with $G=K_0$ and
$L=\R\times K$. Its proof through the frame comparison uses only
the assertions just proved on $K_0$. A translated limit exists by
the uniform mass bound on bounded strips, and every such limit is
supported in $L$ since all rotations lie in $K$. Thus each Borel
set of cosets gives an integral splitting on the source and slots.
In particular its cost per unit slot rank at $m$ is $O(\nu_-H)$.
The costs add to the full slot cost and both are nonnegative.
The local projections are the original ones since their graphs
specialize.

Every coset has a representative in $\SU(2)^I$ since $K$ maps
onto $\Sigma$. Choose such representatives $s(c)$ measurably,
for instance by taking successively the first member meeting
the coset in refining finite closed covers of $\SU(2)^I$ of
mesh tending to zero. The tests are Borel by compactness.
Put
\[
                  x=s(x_*K)^{-1}x_* .
\]
This keeps the finite label and gives a phase in $K$. Pull
back Borel parts and push forward the rank measure. The coset
is unchanged in \eqref{mk:transport}, so the entire transport
and specialization rules persist.

For \eqref{mk:layer} left multiplication by the inverse
representative acts orthogonally on the matrix coordinates.
The covector for a given test now depends measurably on the
coset and is bounded. Enclose its range in a cube and use the
multilinear interpolation weights at the vertices to write it
as a Borel convex combination of finitely many fixed covectors.
Each weight and its negative satisfy the integrated bound by
the integral splitting of coset parts. The multiplication rule
above applies to each vertex test with the same term $-\delta u/H$.
The weights sum to one, preserving this term exactly. This proves
\eqref{mk:layer} on $K$ and hence Lemma~\ref{mk:sep} there.
Only the raw phase was needed for \eqref{mk:calibration}.

\section{Positive widths after imposing quaternionic relations}
\label{sec:widths}

In the next four sections all marks are divided and have the same curve type.
We work in the primal convention, so restriction to jets is a
quotient. The problem will be to prove that a Koszul complex of
sections remains exact when the widths of some terms cease to be
positive definite as real matrices. We first give a criterion
which sees the relations imposed by the graphs and the tests.

\subsection{Eliminating null directions}
Let $\mathcal V$ be a pencil module on $s$ divided marks in a
$k$-linear abelian category with faithful additive length and the
exact action by tests of \cite[\S9.4]{OA}. We use this in the
residue category of Lemma~9.21 of that paper. Assume that the
domain includes every positive definite rational symmetric width.
Denote the left exact extension by $\mathcal V^0$, its length by
$l$, and the Euler polynomial on the original widths by $P$.
Write $H_M$ for the quaternionic length form at $M$.
As in Section~\ref{sec:graphs}, it is left linear in its first
entry. We use $u^*$ for conjugate transpose and write $A^*MA$
for restriction of a form to the columns of $A$.

\begin{proposition}\label{wd:compress}
Let $A\in M_{s,r}(\HH)$ have full column rank. Suppose at one
positive definite rational width $M_0$ that
\begin{equation}\label{wd:rad}
 uA=0\quad\Longrightarrow\quad u H_{M_0}u^*=0
 \qquad(u\in\HH^{1\times s}).
\end{equation}
At every rational symmetric $M$ with $A^*MA\succ0$ one has
$l(M)=P(M)$, and the left exact extension is a pencil module
on this domain. If $P$ is homogeneous of degree $r$, then
\begin{equation}\label{wd:moore}
 P(M)=\frac{P(I_s)}{\det_{\HH}(A^*A)}
                      \det_{\HH}(A^*MA)
 \qquad(A^*MA\succ0),
\end{equation}
where on positive Hermitian matrices $\det_{\HH}$ denotes the
product of the real eigenvalues.
\end{proposition}

\begin{proof}
\emph{The length on quaternionic forms.}
Use \cite[Proposition~9.19]{OA}, \oasrc{44726}{44737}{897}.
For each mark adjoin three copies with labels $i,j,ij$.
The map from real symmetric widths on these $4s$ marks to
quaternionic Hermitian forms takes the square of a row with
quaternionic label $u$ to $u^*u$. It is onto over $\Q$ in the
basis $1,i,j,ij$, by polarization. A rational element $h$ of its
kernel is a relation. On the domain consisting of old positive
widths plus relations, translation by $h$ identifies the section
actions. This domain is closed under nonnegative diagonal increments,
since each new coordinate square has the same image as the
corresponding old one. By uniqueness of left exact extension
\cite[Theorem~8.7]{OA}, the identification holds at every width:
apply the theorem to the functor precomposed with tensoring by the
line of width $h$. Restricting to the old marks likewise gives the
old left exact extension tensored with the common factor of length
one in Proposition~9.19. Indeed restriction to the old tower by
pullback preserves left exactness and the two functors agree on
the original domain. Both assertions may be checked using the
finite kernel presentations of \cite[\S8.1]{OA},
\oasrc{42907}{42913}{824}.

Thus the extended length defines a function $\widetilde l$ on
rational quaternionic Hermitian matrices which agrees with $l$
on old widths. It is convex and nondecreasing along each square
$u^*u$. For convexity use the left exact pencil sequence of any
positive rational step in this direction, on a sufficiently
divisible level. For monotonicity, a negative secant slope would
make the lengths unbounded to the left by convexity. But each
earlier value injects into two copies at the fixed later value by
the first map of a pencil. Rational positive semidefinite matrices
are sums of such squares with nonnegative rational coefficients
by elimination. On a bounded box in a basis of rational squares
the lengths are therefore bounded between zero and the length at
a large scalar matrix. Taking a slightly larger box and bounding
the one-variable secant slopes in each direction gives a local
Lipschitz bound. Consequently $\widetilde l$ extends continuously
to real Hermitian matrices, with the same monotonicity and
convexity, also along irrational squares.

On the positive cone this function is the Euler polynomial
$\widetilde P$ of the enlarged module, factored through the map
to Hermitian matrices. In fact any positive rational image has a
positive definite lift: reserve a small positive diagonal on all
$4s$ marks and lift the remaining positive matrix by sums of
rational squares. The lift lies above an old positive diagonal
by a positive definite increment. The Euler polynomial is
constant along the kernel, since translations preserving the
positive cone locally preserve lengths there. Polynomial
continuation and continuity give the assertion. The polynomial
$\widetilde P$ is affine on every line in a square direction.

\emph{The radical.}
At $M_0$ the derivative in direction $u^*u$ is $uH_{M_0}u^*$
by the pullback of the tested form in Proposition~9.19.
This derivative is nonnegative at every positive definite point
and itself separately affine in a basis of square directions.
If $uA=0$, its value at $M_0$ is zero. On every sufficiently
small box centred at $M_0$ that value is the average over the
vertices. Hence the derivative vanishes at every vertex and,
by varying the box, identically. At each positive definite point
the linear differential is represented under the real trace pairing
by a positive semidefinite Hermitian matrix. Since each row with
$uA=0$ lies in its radical, the differential vanishes also on
$u^*v+v^*u$ for all $v$. In a basis adapted to the image of $A$,
these matrices span the kernel of $M\mapsto A^*MA$. Thus
$\widetilde P$ factors through $A^*MA$.

\emph{Return to a possibly indefinite width.}
If $A^*MA\succ0$, choose rows $u_j$ whose adjoints form an
orthonormal basis of $(\operatorname{im} A)^\perp$. For large
$B>0$ the matrix $M+B\sum_j u_j^*u_j$ is positive definite by
the Schur complement. Remove the added squares one at a time.
On a line $V+t u_j^*u_j$ the polynomial is constant. If equality
of length and polynomial holds at $t=B,2B$, it holds at zero by
\[
 2\widetilde l(V+Bu_j^*u_j)-\widetilde l(V+2Bu_j^*u_j)
       \le \widetilde l(V)\le\widetilde l(V+Bu_j^*u_j).
\]
Formally, induct on the number of remaining squares needed to
make the width positive, using the induction hypothesis at both
$B$ and $2B$. Back on the original rational widths this gives
$l=P$. Every basic pencil is left exact there and its alternating
sum of lengths is zero by affinity. Faithfulness of length gives
surjectivity at the last term. This proves pencil exactness
on the asserted domain.

If $P$ is homogeneous of degree $r$, sandwiching $tM$ for
$M\succ0$ between positive scalar matrices proportional to $t$
gives $\widetilde P(tM)=O_M(t^r)$ both at zero and at infinity.
It follows that $\widetilde P$ is homogeneous of degree $r$.
The polynomial in the compressed matrix is affine in square
directions since $u\mapsto uA$ is onto. In any orthonormal
basis it is separately affine on the diagonal. Homogeneity
forces a constant times the product of the $r$ diagonal
entries, with the constant determined at the identity and hence
independent of the basis. Diagonalize the compressed matrix and
evaluate at the original $I_s$ to obtain \eqref{wd:moore}.
\end{proof}

\begin{remark}\label{wd:product}
For the external products below, the radical condition is
checked on the split diagonal. The restriction of the form
to each block is its own form multiplied by the lengths of the
other blocks, by taking the tests on that block first. A null row
of a block is then a null row for the whole form by positivity.
If the lengths on positive diagonal rays are homogeneous of
degree $r$, the same holds on the full positive cone by comparison
with scalar matrices as above.
\end{remark}

\subsection{Exactness of a shifted complex}

\begin{lemma}\label{wd:complex}
Suppose a finite complex of pencil modules is pointwise exact
on a common tail of sufficiently large diagonal widths. Its
terms may be translated, with the $j$th term evaluated at
$M+L_j$ for a fixed rational symmetric $L_j$. Assume the
arrows on the tail commute with section actions. If each
left exact extension at $M+L_j$ lies in a domain of pencil
exactness closed under nonnegative diagonal increments, then
the extended complex at $M$ is exact.
\end{lemma}

\begin{proof}
Tensoring the argument of a functor by a fixed line preserves
left exactness. Thus uniqueness identifies the extensions of
the translated terms with the translates of their extensions.
On the common tail successive images are pencil modules:
start at the left end of the complex and take cokernels of
injections between the short exact pencil sequences. Theorem~8.7
of \cite{OA} extends the resulting short exact sequences to
the positive completion. In particular the complex is exact at
$M+nD$ for any fixed strictly positive diagonal $D$ and
sufficiently large $n$, even when $M$ has off-diagonal entries.

Use the reconstruction of \cite[\S8.1]{OA},
\oasrc{42889}{42913}{823}. In the indicated abelian category of
additive sheaves take the \v Cech complex in each column. A
term indexed by a product $f$ of one or both basic sections on
each axis is the filtered colimit of
$\mathcal V_j^0(M+L_j+nD_f)$ under multiplication by $f$,
where $D_f$ is its strictly positive diagonal width.
Along the original complex every such row is exact by eventual
exactness and exact filtered colimits. In each column, pencil
exactness at the indicated starting width and every forward
diagonal translate gives the original value in degree zero and
zero higher cohomology. Indeed one can take the two sections
to their $n$th powers, resolve one axis at a time by its
pencil, and then pass to the colimit. The two computations of
the cohomology of this finite double complex give the result,
since the embedding is exact and reflects exactness.
\end{proof}

We shall also use the case of a pencil module of constant length
on a large diagonal tail. Its left exact extension has that length
at every width. Along one coordinate, convexity and monotonicity
extend constancy backwards from a half-line. Apply this successively
in the diagonal coordinates and then bound any symmetric width
above and below by diagonal ones. The basic pencils are exact by
the equality of lengths. Thus an exact sequence of such modules
on the tail stays exact everywhere by Lemma~\ref{wd:complex}.

\section{The first place: an upper bound for the rank}\label{sec:upper}

Fix an elliptic curve $E$ with no CM, with a model over $F$.
Use its ordinary sections and the tests of Section~\ref{sec:graphs}
in one arithmetic system. Take a retained prime $p$ split
completely in $F$ and a place $v\mid p$. In the sector of $v$ let
$\pi_p$ be the $p$-power Frobenius of the reduction and write
$\alpha_\omega=b_\omega(\pi_p)$. In particular
$|\alpha_\omega|^2=p$. Suppose for a unit quaternion $q$ that
\begin{equation}\label{up:atom}
 \Omega=\{\omega\text{ over }v:\ \alpha_\omega=\sqrt p\,q\},
 \qquad \Pr_p(\Omega)=\eta>0 .
\end{equation}
We use the probability on the whole evaluation space at $p$.

\subsection{The maps to be compared}
Take the test $W$ with ordered marks $(Y,X)$ of label $q$,
so $H_W(X,Y)=q$ and $X-qY$ is a null row.
The two diagonal entries of the form are one. Let $z,w$ be two
ordinary variables with divided marks $x=[m_0]z,\ y=[m_0]w$ at
scale $\kappa=m_0^2$. Let $\mathcal V$ be the external product
of their ordinary section modules with $W$, extended to positive
definite widths. For positive rational $T,s,a,b$ with
$T\ge2$, $1\le s^2\le 2p$, $a<T$, $b<Ts^2$, put
\begin{align}
 L&=T(X-x)^2+T(Y-sy)^2+a x^2+b y^2,\label{up:L}\\
 B&=3T(X^2+Y^2+x^2+s^2 y^2).\label{up:B}
\end{align}
Both $L$ and $B-L$ are positive definite, by the two real blocks
on $(X,x)$ and $(Y,y)$. Denote by $J_z(c)$ the primal jet
quotient at the origin of depth one at width $c>1$, and likewise
for $w$. These jets are taken in $z,w$ themselves, before
multiplication by $m_0$. For any section $\sigma$ of the line
of width $B-L$ on the division tower, form the integral map
\begin{equation}\label{up:map}
 U_\sigma:\mathcal V(L)\xrightarrow{\ \sigma\ }\mathcal V(B)
       \longrightarrow
 \mathcal B:=W(3T,3T)\otimes J_z(3T)\otimes J_w(3Ts^2).
\end{equation}
The last object has rank $6T$. Let $R_\sigma$ be the rank of
the generic image. We normalize by $2T$, the length of the test
at the starting widths $(T,T)$.

\begin{proposition}\label{up:bound}
Under \eqref{up:atom}, for all real $c>0$ and $d>c+2$,
\begin{equation}\label{up:ineq}
 \frac{R_\sigma}{2T}
 \le d\left(pa+b+\frac T2|s-\sqrt p|^2\right)
              +\frac{C_E\log(2pT)}{\eta c\log p}.
\end{equation}
Here the constant depends only on the fixed ordinary system.
In particular the estimate holds for all choices of $\sigma$
at these widths.
\end{proposition}

The proof requires the graph at a positive duration. Its value
in the residue category alone would give no factor $c\log p$
against the degree cost.

\subsection{Thickened graphs for a finite interval}\label{up:graphs}
We give the construction for any nonzero endomorphism $\psi$ of
the special fibre defined over the residue field. We use it twice,
with different primes and thicknesses. In the product of the two
good models over the unramified local ring, write $Z$ for the
special-fibre graph of $\psi$ (first coordinate the image), $I$
for its ideal in the model, and $n=\deg\psi$.
For positive rational diagonal widths $A_1,A_2$, let
$\mathcal L$ have ordinary degrees $\kappa A_1,\kappa A_2$.
For $0<c<d$ use the modules
\begin{equation}\label{up:model}
 G_{d,c}(A_1,A_2)
    =H^0\big(\mathcal L\otimes\OO/(I^m,p^k)\big),
 \qquad m=\lfloor d\kappa\rfloor,\quad k=\lfloor c\kappa\rfloor.
\end{equation}
Here and below model computations are made before flat extension
of scalars. We retain $p$ in these ideals after extension.

Locally $I=(p,f)$ with $\bar f$ a nonzero divisor. Reduction
modulo $p$ gives $I^m\cap(p)=pI^{m-1}$, and iteration gives
$(I^m:p^j)=I^{(m-j)_+}$. The $j$th graded piece for powers of
$p$, $0\le j<k$, is therefore the restriction of the line to
$(m-j)Z$ on the special fibre. The conormal line of $Z$ there
is trivial, since the graph is a fibre of the smooth difference
map. The further filtration has $m-j$ pieces, each of degree
$\kappa(n A_1+A_2)$ on $Z$. All higher cohomology vanishes on
these pieces. In particular taking sections respects the
filtrations. Reduction to $k'<k$ is surjective on sections and
is exactly quotient by $p^{k'}$: the kernel sheaf is the image
of multiplication by $p^{k'}$, whose domain can be taken with
exponents $m-k',k-k'$ by the colon identity. The map to this
domain from the original sheaf is surjective on sections by
the same positive-degree filtrations. These arguments also
apply when the thickness is decreased with duration fixed
and still smaller than the new thickness.

We describe the passage to the arithmetic category explicitly.
The number of generators is $O(\kappa^2)$ by reduction modulo
$p$. At grade two present the modules by matrices between free
modules on a common interval of duration $b_0\log p$ with
$b_0\ge c$ for all the diagrams in question. Take cokernels
of the relations in the local category. A module map lifts on
free generators and respects the relations, so the induced
map on cokernels is independent of the lift. This also identifies
different presentations by lifting the identity both ways.
Increasing $b_0$ gives the same object since the relation $p^k$
cuts out the final interval of duration $c\log p$,
by \cite[Corollary~5.55]{OA}, \oasrc{32360}{32364}{527}.
To compute image lengths one appends the lifted columns to the
target relations and subtracts the image length of the relations.
The elementary divisor formula thus preserves exact sequences:
it gives the limiting ordinary module length divided by
$\kappa^3$ and multiplied by $\log p$, at each evaluation selecting
the given place (\oasrc{32386}{32386}{528}, \oasrc{36233}{36235}{594}).
On other sectors take zero. In particular
\begin{equation}\label{up:finite}
 |G_{d,c}(A_1,A_2)|_\omega
     =(\log p)(cd-c^2/2)(nA_1+A_2)
\end{equation}
on the selected sector. Integral maps are enough for this
calculation. Fixed changes of frame and clearing fixed denominators
have valuation cost $o(\kappa)$ in either direction.

The separated positive widths in \eqref{up:model} give a pencil
module. Indeed use basic pencils generating on the good model.
The Koszul sequences remain exact on the closed subscheme,
and the higher vanishing above gives exactness on sections.
A different basis of the fixed pencil effects only a fixed
change of coordinates. Tower multiplication is compatible with
these presentations by rigidification on the good model.
The ordinary sections map naturally to this pencil module at
all separated positive widths.

Let $c\log p$ tend to zero through dyadic durations with $d$
fixed. These local objects form a system in the proof of
\cite[Lemma~9.21]{OA}, \oasrc{44843}{44879}{901}. The generator
bound is uniform, and by the reduction calculation above
the comparison after halving has zero kernel. It suffices to
use the tail $2^{-j}<d\log p$. One may set the earlier values
to zero since a finite change gives negligible error in the
system of that lemma. Denote the
resulting residue module by $G_d$. At the selected evaluation
its length is $d(nA_1+A_2)$. At sufficiently large widths the
ordinary restriction is onto. In fact all the lines on the
special fibre obtained by subtracting $iZ$, $0\le i\le m$,
are then ample. Vanishing and lifting as in
\oasrc{44901}{44911}{903} give surjectivity first to the quotient
by $I^m$, then to \eqref{up:model}. The lifts of order $m$
used to define the graph quotient of
Lemma~\ref{gr:graph} are killed. Thus that quotient maps onto
$G_d$ and the lengths agree. This identification is natural
since the two maps are quotients of the same section map.
By uniqueness of extension and equality of Euler polynomials
the form of $G_d$ on the whole positive domain has matrix
\begin{equation}\label{up:form}
 d\begin{pmatrix}
 n& b_\omega(\psi)\\
 \overline{b_\omega(\psi)}&1
 \end{pmatrix}.
\end{equation}

\subsection{Factoring the map and estimating the image}
Now take $\psi=\pi_p$. In the local factorizations at $p$ we
restrict every object and map to the direct summand of the unit
interval indexed by $v$. This leaves all evaluated lengths on
$\Omega$ unchanged (\oasrc{32360}{32364}{527} and
\oasrc{36233}{36235}{594}). For $d>c+2$ and large $\kappa$ we have
at the origin, in local parameters $z_0,w_0$,
\[
 I^m\subseteq(p,z_0,w_0)^m
          \subseteq(p^k,z_0^\kappa,w_0^\kappa).
\]
Consequently the simultaneous restriction to the two jets at
$B$, on the entire interval of duration $c\log p$, factors
through \eqref{up:model}. The map is the reduction of the
integral jet quotient in \eqref{up:map}: choose the ordinary
jet rows of Lemma~\ref{gr:horizontal} to span the integral
model jets at the prescribed place. The Taylor map kills
the generic kernel of the quotient and hence its saturated
representative, since the target is a bundle. The size bound
on the rows is absorbed by a twist away from this place.
Their reduction is onto by Riemann--Roch, so the elementary
divisor formula identifies their image on every interval with
the reduced quotient, by equality of lengths
(\cite{OA}, \oasrc{36019}{36023}{587}). The same comparison applies
to the product of the two quotients.

Let $\mathcal M_{d,c}$ be the external product of
$G_{d,c}$ with the integral test $W$, extended from split
widths. The pencil sequences of $W$ are bundle exact sequences
and remain exact on tensoring with local objects. Tensoring
by each value of $W$ is exact as well
(\cite{OA}, \oasrc{31219}{31222}{488}, \oasrc{31488}{31490}{495}).
Theorem~8.7 of \cite{OA} now applies to these products and
their natural maps. The reduction of $\mathcal V$ maps to
$\mathcal M_{d,c}$ at every positive definite width, since
this holds on all split positive diagonal widths. In particular
the square for multiplication by the same $\sigma$ from $L$
to $B$ commutes. This, together with the jet factorization
at $B$, bounds the local image length in \eqref{up:map}
by $|\mathcal M_{d,c}(L)|_\omega$.

Put $C_\omega=2T(pa+b)+T^2|sq-\alpha_\omega|^2$. In the
residue category the length at $L$ of $W\boxtimes G_d$ is
$d C_\omega$. Indeed Proposition~\ref{wd:compress} applies with
the substitutions $X=qY$, $x=\alpha_\omega y$ by
\eqref{up:form} and Remark~\ref{wd:product}. The coefficient is
$d$ on comparing the diagonal widths. In the two variables
$Y,y$ the diagonal entries are $2T$ and $T(p+s^2)+pa+b$,
and the squared norm of the off-diagonal entry is
$T^2|\bar q\alpha_\omega+s|^2$. Their determinant gives the
claimed length.

To recover an upper bound at positive duration put
$F(d,c)=|\mathcal M_{d,c}(L)|_\omega$. For $0<c'<c$ the colon
identity gives on the separated widths
\[
 0\longrightarrow G_{d-c',c-c'}\longrightarrow G_{d,c}
       \longrightarrow G_{d,c'}\longrightarrow0.
\]
The first map is multiplication by $p^{\lfloor c'\kappa\rfloor}$.
Rounding by a layer contributes zero normalized length.
These are natural maps of pencil modules, and decreasing $d$
at fixed $c$ also gives a surjection with pencil kernel.
Exactness survives the external product with $W$ and positive
completion. Hence $F$ is nondecreasing in each argument and
\[
 F(d,c)=F(d,c')+F(d-c',c-c').
\]
For $\epsilon\log p=2^{-j}$, $j$ sufficiently large, division
into equal pieces and a possible shorter last piece gives
$F(d,c)\le\lceil c/\epsilon\rceil F(d,\epsilon)$.
Furthermore
\[
 \lim_{j\to\infty}\frac{F(d,\epsilon)}{\epsilon\log p}
          =d C_\omega .
\]
To see compatibility of this limit with evaluation at $L$,
write the positive line at $L$ as a kernel between finite sums
of high diagonal lines by the two successive embeddings of
\cite{OA}, \oasrc{42907}{42909}{824}. This one presentation works at
all the durations. In the system defining the residue category
tensor products and kernels are taken termwise before exact
localization. Thus the limit is precisely the residue length
just computed. We have proved
\begin{equation}\label{up:local}
 |\mathcal M_{d,c}(L)|_\omega\le c(\log p)d C_\omega .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{up:bound}]
The source in \eqref{up:map} is neutral. Each depth-one jet at
width $u>1$ is a quotient of a neutral bundle and has degree
at most $C'_E\log(eu)$ by Lemma~\ref{gr:horizontal} and
\cite[(6.19)]{OA} at the origin. Thus every quotient of
$\mathcal B$ has nonnegative degree, and
\[
 d(\mathcal B)\le
 6T C'_E\big(\log(3eT)+\log(3eTs^2)\big)
        \le 2T C_E\log(2pT).
\]
The kernel has nonpositive degree, and the degree of the
saturated image is bounded above by $d(\mathcal B)$. Apply
the loss inequality \cite[Lemma~5.24, (5.7)]{OA} and
average using \cite[Theorem~6.66]{OA}. With $b_0=c\log p$
this yields
\[
 \int_\Omega\big(b_0R_\sigma-
              |\operatorname{im} U_\sigma[-b_0,0]|_\omega\big)
                 \,d\Pr_p(\omega)
       \le 2T C_E\log(2pT).
\]
The integrand is nonnegative since the local image is contained
in the specialization of the generic image. On $\Omega$ substitute
\eqref{up:local} with $\alpha_\omega=\sqrt p\,q$ and divide by
$2T\eta b_0$. This is \eqref{up:ineq}.
\end{proof}

\section{The second place: interpolation at the origin}\label{sec:lower}

Keep the test $W$, the ordinary variables $z,w$ and the widths
of \eqref{up:L}--\eqref{up:B}. Take a different split prime $r$
and a single evaluation at a place over it. Let $\pi_r$ be the
Frobenius there and put $\beta=b_\omega(\pi_r)$, so
$|\beta|^2=r$. This section uses only this one evaluation.
For two rows of integers $(n_i,A_i,B_i)$ put
\[
 u_i=A_i+B_i\beta,\qquad
 G(x,y)=\frac T2|x-sq y|^2+a|x|^2+b|y|^2 .
\]
All inequalities between quaternionic forms below are strict
positive definiteness of the difference.

\begin{proposition}\label{lo:rank}
Suppose that
\begin{equation}\label{lo:condition}
 n_1u_2-n_2u_1\ne0,\qquad
 G(x,y)\ \succ\ 4\sum_{i=1}^2|n_i x-u_i y|^2 .
\end{equation}
There is a section $\sigma$ of the line of width $B-L$ on the
original four marks such that
\[
                  R_\sigma\ge \frac{2T}{32}.
\]
\end{proposition}

The entries of $u_i$ involve the endomorphism of a special fibre.
To implement the two rows by section maps we add an ordinary
variable $w'$ with divided mark $y'=[m_0]w'$ and impose the graph
of $\pi_r$ on $(w',w)$. The added variable will cost a factor
of two in the rank comparison.

\subsection{Two equations on a graph}

Work in the residue category at $r$. Use a rational thickness
$0<\delta<1/4$, to be made small after fixing the data in
\eqref{lo:condition}. Let $V$ be the ordinary section module in
$z$ externally tensored with $G_\delta$ for the graph
$w'=\pi_r w$ constructed in Section~\ref{up:graphs}.
For diagonal widths $(A_z,A_w,A_{w'})$ its length is
$\delta A_z(A_w+rA_{w'})$. Its length form has null row
$y'-\beta y$. In the three ordinary variables write
\[
 \ell_i=n_i x-A_i y-B_i y',\qquad D_i=4\ell_i^2 .
\]
The sections used on these variables are the following model
sections at scale $\kappa$:
\begin{equation}\label{lo:walls}
 f_i=\theta\big([n_i]z-[A_i]w-[B_i]w'\big)^{4\kappa},
\end{equation}
where $\theta$ cuts out the origin and its rigidification uses a
unit differential at $r$. In particular the width increment is
$D_i$. We use these varying sections as maps between translated
modules in the residue category. Only the final $\sigma$ will
be a fixed section on the tower.

Here are details of the models and their exactness. Let $Z$ be
the graph with the $z$-coordinate free, inside the special fibre
of the threefold, and $\mathcal I$ its ideal in the model. For a
variable horizontal width $C$ use sections of the line of width
$C$ on
\[
       \OO/(\mathcal I^m,r^k),\qquad
       m=\lfloor\delta\kappa\rfloor,\quad k=\lfloor c\kappa\rfloor,
                       \qquad 0<c<\delta .
\]
This model gives $V^0(C)$ after passing to the residue category
whenever the restriction of the line to $Z$ is ample. Indeed the
two filtrations in Section~\ref{up:graphs} give $m-j$ copies of
the restriction to $Z$ in layer $r^j$. The graph has trivial
normal line in the special fibre, and $Z$ is an abelian surface.
The restrictions of the lines are symmetric. Higher cohomology
vanishes by pulling back by multiplication by a large integer
prime to $r$ and taking the trace. The generator bound is
$O(\kappa^3)$, and shortening the duration is reduction to the
shorter interval. This gives a pencil module on the indicated
domain, which contains the positive diagonal widths. On those
widths the model is the external product by the free $z$ factor
and base change of sections. The identification follows by
uniqueness of the left exact extension. At a fixed finite level
all line identifications for \eqref{lo:walls} are integral
isomorphisms at $r$ by rigidification. Their products commute
with the fixed tower actions, and restriction to shorter
durations commutes with the multiplications. Thus the maps
are natural in $C$ on a common large diagonal tail, including
the finitely many shifts used below.

For a shift $D_0$ write $V[-D_0](C)=V^0(C-D_0)$. On the common
tail we obtain the exact complex
\begin{equation}\label{lo:koszul}
 0\to V[-D_1-D_2]\xrightarrow{(-f_2,f_1)}
 V[-D_1]\oplus V[-D_2]\xrightarrow{(f_1,f_2)}
 V\longrightarrow R\to0 .
\end{equation}
To prove this, restrict the two equations to $Z$. The underlying
homomorphism of abelian surfaces has rows
\[
 \big([n_i],-([A_i]+[B_i]\pi_r)\big).
\]
Its determinant in the commutative ring $\Z[\pi_r]$ is nonzero
by \eqref{lo:condition} and the compatibility of
Proposition~\ref{gr:coords}. The adjugate shows it is an
isogeny. Thus the two divisors intersect in dimension zero, and
their local equations form a regular sequence wherever they meet,
also after taking powers. This proves exactness on every graded
piece of the two filtrations, including identification of the
last term with the restriction to the common zero scheme.
Choose the diagonal tail large enough that all four line
restrictions to $Z$ are ample. Higher vanishing then gives
exactness on taking sections, including surjectivity to the last
term. Explicitly one splits the Koszul resolution at the ideal
of the zero scheme and uses vanishing in degrees one and two.
The filtered complex is exact in negative degrees by the same
assertion on its graded pieces, and the successive quotients of
its last cohomology are the last cohomologies of those pieces.
This proves \eqref{lo:koszul} at finite duration and then in the
residue category.

We need two facts about $R$. First, its length is constant in
the horizontal widths. On each graph layer the length of the
zero scheme is $(4\kappa)^2$ times the degree of the above
isogeny. Sum over $m-j$ layers at $r^j$, divide by $\kappa^3$
and average over $0\le j<k$ before letting $c\log r$ tend to
zero through dyadic values. This gives $16\delta$ times that
degree. Second, there is a quotient
\begin{equation}\label{lo:jets}
                    R\twoheadrightarrow P,\qquad |P|=\delta,
\end{equation}
where $P$ is cut out on the same thickened graph by
$\theta(z)^\kappa,\theta(w)^\kappa$. Indeed on $Z$ these
two coordinate equations intersect at just the origin with
the reduced parameters forming a regular sequence. The same
calculation gives length $\delta$. At the point supporting $P$,
the maximal ideal is generated by $\mathcal I$ and local
parameters $z_0,w_0$, as these give coordinates on $Z$. Thus
\[
 (\mathcal I,z_0,w_0)^{4\kappa}
                   \subseteq\mathcal I^m+(z_0^\kappa,w_0^\kappa).
\]
Both $f_i$ vanish in the latter quotient. Restriction to this
quotient gives \eqref{lo:jets} since the intersection schemes
are finite over the Artin base. These descriptions work on all
horizontal widths for $R,P$ and the kernel of \eqref{lo:jets}:
on the finite schemes section functors are exact, and the length
is independent of the line. Equivalently, apply the constant
length argument following Lemma~\ref{wd:complex} on the common tail.

\subsection{The mixed width}

Set $c'=2\delta$, $L'=L+c'(y')^2$, $B'=B+c'(y')^2$, and let
$\mathcal F=V\boxtimes W$, with the coordinates reordered as
$(X,Y,x,y,y')$. Tensor \eqref{lo:koszul} externally by $W$.
We verify the hypotheses of Lemma~\ref{wd:complex} at $L'$.
For the four translated copies of $\mathcal F$ the compression
matrix is
\begin{equation}\label{lo:compression}
 A=\begin{pmatrix}
    q&0&0\\1&0&0\\0&1&0\\0&0&1\\0&0&\beta
   \end{pmatrix}.
\end{equation}
In fact $\mathcal F$ is a pencil module on all positive
definite real symmetric rational widths by positive completion
from the split widths. The rows $X-qY$ and $y'-\beta y$ are
null at a split width by Remark~\ref{wd:product} and span the
left kernel of $A$. Compress
$L'-\sum_{i\in J_0}D_i$ by \eqref{lo:compression} for any
$J_0\subseteq\{1,2\}$. The $Y$ diagonal entry is $2T$ and its
Schur complement on $x,y$ is
\[
       G(x,y)+c'r|y|^2-4\sum_{i\in J_0}|n_i x-u_i y|^2 .
\]
This is positive definite by \eqref{lo:condition}, so
Proposition~\ref{wd:compress} applies to all four terms.
The translated external products indeed give the indicated
shifts of $\mathcal F^0$: precomposing by the line twist
preserves left exactness, and we have the identification on a
common high diagonal tail.

For $R,P$ and the kernel in \eqref{lo:jets}, their products with
$W$ are exact on every width with positive definite test block.
One can start at a split width with sufficiently negative
horizontal diagonal and small positive test diagonal, and add a
positive definite matrix. The length of $P\boxtimes W$ at $L'$
is $2T\delta$. For example bound $L'$ above and below by split
matrices with test blocks $(T\pm\epsilon)I_2$ and horizontal
diagonals of large positive and negative entries respectively.
Use monotonicity and let $\epsilon$ decrease to zero.
Lemma~\ref{wd:complex} and \eqref{lo:jets} now give a surjection
\begin{equation}\label{lo:small}
         \mathcal F^0(L')\longrightarrow(P\boxtimes W)^0(L').
\end{equation}

\subsection{Comparison with the generic map}

Let $H'$ denote the ordinary section module in $w'$ and use
subscripts $\omega$ for the residue functor. We claim, after
choosing $\delta$ sufficiently small, that
\begin{equation}\label{lo:ordinary}
          \mathcal V_\omega(L)\otimes H'_\omega(c')
                    \longrightarrow\mathcal F^0(L')
\end{equation}
is surjective. At split widths the two ordinary factors in
$w,w'$ map onto the graph module whenever
\begin{equation}\label{lo:thin}
               \delta\left(\frac r{A_w}+\frac1{A_{w'}}\right)<1 .
\end{equation}
In fact on the special fibre subtract $i$ times the graph from
the line of degrees $\kappa A_w,\kappa A_{w'}$ for
$0\le i\le\lfloor\delta\kappa\rfloor$. The self-intersection
divided by $2\kappa^2$ is
$A_w A_{w'}-(i/\kappa)(A_w+rA_{w'})>0$, also along the segment
from zero to $i$. The class is ample: every irreducible curve on
an abelian surface has nonnegative square by translation, hence
pairs positively with the component of the positive cone
containing the polarization, by the Hodge index theorem. Apply
the surface criterion for ampleness. The vanishing and lifting
in Section~\ref{up:graphs} give the claimed surjection, with
pencil kernel on the domain \eqref{lo:thin}.

Fix a rational $h_0>0$ so small that $L-h_0 I_4\succ0$.
Take $A_w=h_0$, $A_{w'}=3\delta/2$ and choose
$\delta r/h_0<1/3$. These satisfy \eqref{lo:thin}.
The diagonal having the four old entries $h_0$ and the new
entry $3\delta/2$ lies strictly below $L'$.
Taking the external product with the ordinary $z$ factor and
$W$, and using positive completion of the short exact sequence,
proves \eqref{lo:ordinary}. The same comparison works at $B'$.
No condition of the form \eqref{lo:thin} is required at the
negative shifts in \eqref{lo:koszul}.

\begin{proof}[Proof of Proposition~\ref{lo:rank}]
Write $B-L$ as a sum of at most four positive rational multiples
of rational squares by elimination. For each take a pair of tower
sections with no common zero. The at most sixteen products
$\sigma_j$ act jointly injectively from
$(P\boxtimes W)^0(L')$ to copies of $(P\boxtimes W)^0(B')$.
Indeed each step is the first map in the pencil sequence for
that square, which is injective by left exactness on bundles.
The products use only the original four marks. By
\eqref{lo:ordinary} and \eqref{lo:small} the resulting map from
$\mathcal V_\omega(L)\otimes H'_\omega(c')$ has image length
$2T\delta$.

By naturality we may first multiply by $\sigma_j$, then restrict
at $B'$. The model restriction $V\to P$ exists at all split
positive widths and agrees with the Koszul quotient followed
by \eqref{lo:jets} on the large diagonal tail. Full faithfulness
of left exact extension in \cite[Theorem~8.7]{OA} identifies
the two restrictions also at $B'$. At this split width the map
to $P$ factors through the
two ordinary jet quotients tensored with $H'_\omega(c')$:
in the finite models this is exactly the restriction modulo
$z_0^\kappa,w_0^\kappa$ followed by restriction to the graph
thickening. The jet quotients agree with the reductions of the
integral quotients as in Section~\ref{sec:upper}. Thus the
$j$th component factors through $(U_{\sigma_j})_\omega\otimes 1$.
Since the integral map factors through the saturated bundle of
its generic image, its residue rank is at most $R_{\sigma_j}$.
The extra factor has length $c'=2\delta$, so
\[
                2T\delta\le 2\delta\sum_j R_{\sigma_j}.
\]
At least one $R_{\sigma_j}$ is at least $T/16$, as required.
\end{proof}

\section{Excluding a common circle}\label{sec:axis}

We now show how the two rank estimates apply to the same
maps. Here a circle means a maximal torus in the group of unit
quaternions.

\begin{theorem}\label{thm:axis}
Fix a non-CM label $i$. Among the primes split completely in
$F$ one can choose two different retained primes $p,r>4$,
with places $v\mid p$ and $u\mid r$ of $F$, such that both
traces of $E_i$ are nonzero and the supports of the two
conditional laws of its normalized rotations at $v,u$ are
not contained in a common circle. One may exclude any further
finite set and require splitting in any prescribed finite
Galois extension of $\Q$.
\end{theorem}

\begin{proof}
\emph{Choice of places.}
Write $E=E_i$. Let $F_0$ be the compositum of $F$ with the
prescribed extension. First choose $r$ split completely in
the normal closure of $F_0(E[3])$ and a place $u$ above it.
The trace $a_r$ is $2$ modulo $3$. Write
$D_r=4r-a_r^2>0$. By the open image theorem for $E/F_0$
\cite{Serre,Lombardo}, for all sufficiently large primes
$\ell$ the image on $E[\ell]$ is $\GL_2(\F_\ell)$.
Choose such an odd $\ell$ split in $\Q(\sqrt{-D_r})$ and
prime to $rD_r$. In the image choose an element with
characteristic polynomial
\[
            X^2-X+(1-d_0)/4,\qquad d_0\in\F_\ell^\times
                                      \text{ a nonsquare}.
\]
Lift it to $\Gamma_{F_0}$, then restrict that lift to the normal
closure of $F_0(E[\ell])$ over $\Q$. Chebotarev provides a
prime $p$ and a place above it with this element as arithmetic
Frobenius. We may avoid $r,\ell$ and the given finite set.
In fact we first obtain the conjugacy class, then choose the
place. Thus $p$ splits completely in $F_0$. At the induced place
$v$ of $F$ the trace $a_p$ is $1$ modulo $\ell$, and
$-D_p=a_p^2-4p$ is a nonsquare modulo $\ell$. It follows that
\begin{equation}\label{ax:fields}
 D_p=4p-a_p^2>0,\qquad
 \Q(\sqrt{-D_p})\ne\Q(\sqrt{-D_r}).
\end{equation}
Both inequalities $D_p,D_r>0$ also follow directly from the
Hasse bound since the primes are not squares.

\emph{Two independent rows.}
Suppose both conditional laws are supported on the same circle.
The sector of each chosen place has positive measure. Choose
an evaluation at $u$ in this circle for which
$\beta=b_\omega(\pi_r)$, and use the imaginary unit $\iota$
in the direction of its imaginary part. At $v$ the real part
of the normalized rotation is fixed. There are only two possible
points of the circle with this real part. At least one, say $q$,
has positive mass $\eta$ in the sense of \eqref{up:atom}.
Thus
\[
 \beta=\tfrac12(a_r+\iota\sqrt{D_r}),\qquad
 \alpha=\sqrt p\,q=\tfrac12(a_p\pm\iota\sqrt{D_p}).
\]
Both evaluations use the frame of Section~\ref{sec:graphs}.
The test of label $q$ belongs to the same system as the test
used at $r$, since all unit labels were provided simultaneously.

Set $\lambda=\pm\sqrt{D_p/D_r}$ with the indicated sign.
By \eqref{ax:fields} this is a quadratic irrational. There is
a constant $0<c_0<1$ such that
\[
             |j\lambda-k|\ge c_0/j\qquad(j\ge1,\ k\in\Z).
\]
Indeed for an error below one, factor
$D_pj^2-D_r k^2$, a nonzero integer, and use
$|j\lambda+k|\le(2|\lambda|+1)j$.
For an integer $N$ choose by the pigeonhole principle
$1\le j_1\le N$ and $k_1\in\Z$ with
$|j_1\lambda-k_1|\le1/N$. Make the same choice with
$N'=\lceil3N/c_0\rceil$ to obtain $j_2,k_2$.
Then $j_2\ge c_0N'>N$. Proportional pairs would give a
second error at least the first, which is at least $c_0/N$,
contrary to the bound $1/N'$.

In Proposition~\ref{lo:rank} take
\[
 n_i=2j_i,\qquad A_i=j_i a_p-k_i a_r,\qquad B_i=2k_i,\qquad
 u_i=A_i+B_i\beta,\qquad i=1,2 .
\]
The imaginary part of $n_1u_2-n_2u_1$ is
$2(j_1k_2-j_2k_1)\iota\sqrt{D_r}\ne0$. Moreover
$|n_i|\ll N$ and $|n_i\alpha-u_i|\ll N^{-1}$. All constants
may depend on the two fixed places.

\emph{Comparison.}
Take positive rational $s$ with $|s-\sqrt p|\le N^{-2}$.
The preceding bounds imply
\[
 4\sum_i|n_i x-u_i y|^2
     \le C_1 N^2|x-sq y|^2+C_1 N^{-2}|y|^2
\]
for a fixed $C_1$ and all quaternionic $x,y$.
Choose an integer $C_2>2C_1+2$ and take
\[
              T=C_2 N^2,\qquad a=b=C_2/N^2 .
\]
For all large $N$ these satisfy the width conditions, including
\eqref{lo:condition}. At the second place we obtain a section
$\sigma$ with $R_\sigma/(2T)\ge1/32$.
At the first place apply \eqref{up:ineq} to every section,
with $c=N$ and $d=N+3$. It gives
\[
 \frac{R_\sigma}{2T}\ll_{p,r,E}
                 \frac1N+\frac{\log(2N)}{\eta N},
\]
which tends to zero. For each $N$ all widths, rows and the
auxiliary thickness are fixed before forming the inner limit
in $\kappa$. In particular the bound at $p$ applies to the
section chosen using $r$. This contradiction proves the theorem.
\end{proof}

The role of \eqref{ax:fields} is visible in this proof. For a
rational $\lambda$, sufficiently small errors would force the
two approximations to be exact and proportional. The intersection
on the graph at $r$ would then fail to be zero dimensional.

\section{The group generated by the local rotations}\label{sec:generation}

Let $\mathcal S_p$ be the support in $K$ of the law of $k_{p,\omega}$
at the fixed prime $p$. Put
\[
 J=\overline{\Big\langle\bigcup_{p\in\mathcal P}\mathcal S_p
                         \Big\rangle},\qquad J_1=J\cap N .
\]
Choose one label in each geometric isogeny class, writing $A$ for
the non-CM representatives and $B$ for the CM representatives.
In the coordinates of Section~\ref{sec:matching} we have
\[
 N=S\times T,\qquad
 S=\prod_{i\in A}\SU(2)_i,\qquad T=\prod_{j\in B}\T_j .
\]
For $p\in\mathcal P$ split completely in $F$, we have
$\mathcal S_p\subseteq J_1$. Each place $w\mid p$ has positive
probability. By \eqref{ma:split} the conditional law at $w$ is
supported on the closed subset of $\mathcal S_p$ where the block
traces are simultaneously $a_w(E_i)/\sqrt p$, with
$a_w(E_i)=p+1-\#E_i(\F_p)$.

\begin{theorem}\label{gr:generate}
We have $J_1=N$ and $J=K$. The same holds after deleting any
finite set of primes from $\mathcal P$.
\end{theorem}

\begin{proof}
The finite coordinate at $p$ lies in the Frobenius class of $p$.
By Chebotarev the image $U$ of $J$ in $\Sigma$ meets every conjugacy
class. If $U$ were proper, every element of
$\Sigma$ would fix a point in the transitive action on $\Sigma/U$,
and the identity would fix more than one. This contradicts the
average of one fixed point, obtained by counting pairs of a coset
and an element of its stabilizer. Thus $J$ maps onto $\Sigma$.

\smallskip
\noindent\emph{The individual non-CM factors.}
Fix $i\in A$ and let $H_i$ be the projection of $J_1$ to
$\SU(2)_i$. Theorem~\ref{thm:axis} supplies completely split
primes $p>4$ and places with nonzero trace for which the supported
rotations in this coordinate cannot all lie in one circle.
Each such rotation has infinite order. Indeed, finite order would
make its trace an algebraic integer, hence $a_w(E_i)^2/p$ an
integer. Then $p\mid a_w(E_i)$, contrary to
$0<|a_w(E_i)|\le 2\sqrt p<p$.

The closed group $H_i$ is therefore infinite. If it were proper,
its identity component would be a circle. In fact the Lie bracket
on the imaginary quaternions is twice the cross product, so there
is no two-dimensional subalgebra. The whole group would normalize
this circle. In a basis diagonalizing the circle, every element of
its normalizer outside the circle is antidiagonal and has trace
zero. Thus all the rotations just chosen would lie in the circle,
a contradiction. This proves $H_i=\SU(2)_i$.

\smallskip
\noindent\emph{Separation of two factors.}
For $i,j\in A$ distinct we claim that at some completely split
$p\in\mathcal P$ and some $w\mid p$ one has
\begin{equation}\label{gr:separation}
            a_w(E_i)^2\ne a_w(E_j)^2 .
\end{equation}
Let $F'=F(E_i[3],E_j[3])$. Over $F'$ the two rational $3$-adic
Tate modules are semisimple and nonisomorphic by Faltings'
theorems \cite{Faltings}, since the curves are geometrically
nonisogenous. By Brauer--Nesbitt there is a $\sigma\in\Gamma_{F'}$
on which their traces differ. Both traces are $2$ modulo $3$,
so their sum is nonzero and their squares still differ modulo
$3^n$ for some $n$.

Take a finite Galois extension of $\Q$ containing $F'$ and the
$3^n$-torsion of both curves. By Chebotarev we can choose
$p\in\mathcal P$, $p\ne3$, and a place of this extension above
$p$ at which arithmetic Frobenius is the restriction of $\sigma$.
Here one first prescribes the conjugacy class and then chooses
the place to obtain the specified element. Since $\sigma$ fixes
$F$, the prime $p$ splits completely in $F$. Restricting the place
to $w$ on $F$ and comparing Frobenius on the two torsion modules
proves \eqref{gr:separation}.

\smallskip
\noindent\emph{The product of the non-CM factors.}
Let $H$ be the projection of $J_1$ to $S$. Its Lie algebra
$\mathfrak h$ projects onto every summand of
$\bigoplus_{i\in A}\mathfrak{su}_2$. If $\mathfrak h$ is proper,
two coordinates satisfy
\[
        X_j=\alpha X_i\qquad (X\in\mathfrak h)
\]
for a Lie algebra isomorphism $\alpha$. To see this, project away
the last summand and apply induction if the image is proper.
Otherwise the kernel, viewed in the last summand, is an ideal
there by surjectivity to that summand. It must be zero, since a
full kernel would give the full product. Thus $\mathfrak h$ is the
graph of a surjection from the preceding sum to the last summand.
The images of its summands are commuting ideals in a simple
nonabelian Lie algebra, so exactly one maps isomorphically onto it.

Every $h\in H$ preserves $\mathfrak h$ by conjugation. Consequently
$\operatorname{Ad}(h_j)\alpha=\alpha\operatorname{Ad}(h_i)$,
including for $h$ outside the identity component. Since
$\Tr\operatorname{Ad}(u)=(\Tr u)^2-1$ on $\SU(2)$, these two
coordinates have equal squared traces throughout $H$. The place
in \eqref{gr:separation} contradicts this by the simultaneous
trace formula. Hence $\mathfrak h$ is full and $H=S$ by
connectedness.

In fact $S\times\{1\}\subseteq J_1$. Lift any two elements of
$S$ to $J_1$ and take their commutator. Its $T$ coordinate is
trivial, and every element of $S$ is a commutator. In each factor
one can diagonalize the element and take the commutator of a
diagonal square root with
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.

\smallskip
\noindent\emph{The CM factors.}
Write $T'$ for the projection of $J_1$ to $T$. For $j\in B$,
let $M_j\subset F$ be the imaginary quadratic field of complex
multiplication. At a completely split prime the corresponding
circle coordinate is $\lambda/\sqrt p$ with $\lambda\in M_j$
an algebraic integer of norm $p$, by the local comparison in
Section~\ref{sec:matching}. The ideals of $\lambda$ and
$\bar\lambda$ in $\OO_{M_j}$ are the two distinct primes above
$p$. Thus $(\lambda/\sqrt p)^2=\lambda/\bar\lambda$ has nontrivial
fractional ideal and the coordinate has infinite order. The projection of
$T'$ to this circle is therefore surjective.

The fields $M_j$ are distinct, since two elliptic curves with CM
by the same field have commensurable complex lattices after
rescaling. Write $\chi_j:\Sigma\to\{1,-1\}$ for the associated
quadratic characters. Each CM class is stable under $\Sigma$,
and a lift of $g\in\Sigma$ acts on its circle by
$z_j\mapsto z_j^{\chi_j(g)}$. Since $J_1$ is normal in $J$ and
$J$ maps onto $\Sigma$, the group $T'$ is stable under all these
actions. For $z\in T'$ and $j\in B$ the element
\[
                 \prod_{g\in\Sigma}(g\cdot z)^{\chi_j(g)}
                      \ \in T'
\]
has $j$th coordinate $z_j^{|\Sigma|}$ and all other coordinates
one by character orthogonality. As $z_j$ ranges over the circle,
so does this power. Hence $T'=T$. Together with
$S\times\{1\}\subseteq J_1$ this gives $J_1=N$, and surjectivity
to $\Sigma$ gives $J=K$. All prime choices above allow finitely
many exclusions.
\end{proof}

\begin{corollary}\label{gr:characters}
Every continuous one-dimensional character of $K$ factors through
$\Sigma$.
\end{corollary}
\begin{proof}
It is trivial on $S$ by the commutator calculation. A lift of
complex conjugation in $\Sigma$ inverts each CM circle, so the
character is trivial on all squares in $T$, hence on $T$.
\end{proof}

\section{Haar measure and interpolation}\label{sec:haar}

Theorem~\ref{gr:generate} uses the rotations at all retained primes.
In the interpolation argument we encounter the primes in translates
of a bounded interval of log frequencies. To relate the two sets of
primes we keep the log frequency as a group coordinate. A subgroup
containing the support of one limiting measure will give integral
projections on the source of evaluation. Crossing at a single fixed
prime then tests membership in the subgroup.

\subsection{Profiles and the loss of rank on a distant band}

We first work with a compact metrizable group $G$. We use a full
restriction family of positive multiplier, with the Borel projections,
specializations and transport \eqref{mk:transport} of
Section~\ref{sec:marks} on $G$, and the separation estimate of
Lemma~\ref{mk:sep} on $G$. These hypotheses apply first to $K_0$
before the change of phase in that section, and then to $K$.
Divide ranks, lengths and degrees by the multiplier. On $Z=\R\times G$
put
\[
 \mathcal M=\sum_{p\in\mathcal P}\frac{\log p}{p}\,
       \delta_{\log p}\otimes\operatorname{law}(k_p),\qquad
 \mathcal M_Y=\big((t,x)\mapsto(t-Y,x)\big)_*\mathcal M .
\]
The prime number theorem and partial summation bound the mass of every
strip of unit length uniformly and give vague convergence of the first
marginal of $\mathcal M_Y$ to $dt$ as $Y\to+\infty$.

A profile $P$ is a bounded nonnegative Borel function of compact
support on $Z$. Write $\lambda$ for the rank measure, with marginal
$dt\,du$ on log frequency and age, and put
\[
 m_\lambda(P)=\int_{0\le u<P(t,x)}d\lambda,\qquad
 M_\lambda(P)=\int_{0\le u<P(t,x)}e^t\,d\lambda .
\]
For a profile supported in one box, its slot kernel imposes vanishing
to thickness $P(t,x)$. For a simple profile use the corresponding age
prefixes on a common Borel partition of $Z$. Refining the partition
shows that maxima and minima give intersections and sums of slot
kernels. The rank distance equals the $\lambda$-measure of the symmetric
difference of the strict subgraphs. Increasing dyadic approximation
therefore defines the slot kernel for every profile, even if the graph
has positive measure. These constructions commute with subdivision,
change of width and specialization. Indeed the finite partitions have
these properties by the projection and restriction rules, and the
operations are continuous in rank distance. At a fixed prime one can
change width locally by a radix at another prime.

Pull the slot kernels back by evaluation to the generic fibre of
$T(w)$ and intersect over a subdivision into disjoint short bands.
Denote this kernel by $K_w(P)$ and its rank by $r_w(P)$. Thus
$r_w(0)=w$, maxima give intersections, and
\begin{equation}\label{ha:loss}
  0\le r_w(P)-r_w(Q)\le m_\lambda(Q)-m_\lambda(P)
                  \qquad(P\le Q).
\end{equation}
The upper bound is the rank of the extra conditions in the slots.
In particular the map to the generic kernel is $1$-Lipschitz for
subgraph distance. Full boxes on disjoint bands of total area at least
$w$ give kernel zero by maximal generic rank.

We recall the cost formula of \cite[Definitions~9.31--9.34 and
(9.33)]{OA}, \oasrc{45221}{45261}{916}. Regularity means that the slot
kernels are rational. It is independent of the enclosing boxes and
width, since one can check rationality after pullback by a generically
surjective integral map, and the slot radices are isogenies. Regular
profiles are closed under finite maxima and minima. For a regular
profile in one box let $C_w(P)$ be the degree of the slot minus the
degree of its kernel. Then
\begin{equation}\label{ha:affine}
 C_w(P)=wM_\lambda(P)+\xi(P),\qquad
 \xi(P)=\lim_{v\to\infty}\big(-d(K_v(P))-vM_\lambda(P)\big).
\end{equation}
Indeed the quotient splits over subbands and is invariant under the
radices, so \cite[Lemma~6.55(1)]{OA}, \oasrc{34764}{34771}{567}, gives
the slope by integration against its ranks on subbands. At large
width the loss from the saturated evaluation quotient to the slot
tends to zero by fullness. The loss on passing to the further
quotient for $P$ lies between zero and this loss. This proves the
limit and shows that $\xi(P)$ is independent of the enclosing box.
We use the formula on individual bands.

For a continuous profile put
\[
 D_P(Y,g)=\int P(Y-t,gh^{-1})\,d\mathcal M(t,h).
\]
Uniform continuity of $P$ and the strip bound give a common modulus
of continuity in $Y,g$ for all translates of this function.

\begin{lemma}\label{ha:excess}
Fix a continuous profile $P$, $w,\epsilon>0$ and $g\in G$. There are
a length $\ell>0$ and a closed neighbourhood $V$ of $g$ such that,
whenever $Y$ is sufficiently large and $D_P(Y,g)>w+\epsilon$,
adjoining $b\one_{(Y,Y+\ell)\times V}$ to $P$ by maximum costs at
most $O(b^2+e^{-Y})$ in the rank of $K_w(P)$. The bound holds for
all sufficiently small $b>0$, uniformly in these $Y$.
\end{lemma}
\begin{proof}
We give the comparison of \cite[Lemma~9.37]{OA},
\oasrc{45333}{45361}{919}, with the present projections. For small fixed
$\delta>0$ choose a regular $\widetilde P$ between $(P-\delta)_+$
and $P$. Cover $\{P\ge\delta\}$ by finitely many short rectangles
of oscillation less than $\delta/2$. Use Lemma~\ref{mk:sep} with
heights just below the infima and with smaller closed phase
neighbourhoods still covering the set, then take the maximum.
It suffices to bound the loss on the larger rational cut
$K_w(\widetilde P)$.

On the distant band use a regular test quotient for a profile of
height $b$ on $V$, bounded by $b$ and zero off a slightly larger
open neighbourhood $O$ of $g$. Write $a$ for the rank of the
saturated image of $K_w(\widetilde P)$ in this quotient. At an
evaluation at $p$ the map vanishes through duration
\[
  e^Y\frac{\log p}{p}
       \big(P(Y-\log p,gk_p^{-1})-2\delta-b\big)_+ .
\]
In fact on the band translated back by $\log p$ and on $O k_p^{-1}$,
the available thickness is at least $P(Y-\log p,gk_p^{-1})-2\delta$
if $\ell,O$ are sufficiently small. This follows uniformly in $k_p$
by using a bi-invariant metric on $G$. The inclusion expressing
vanishing specializes, and \eqref{mk:transport} carries it to the
test quotient. The lower frequency in the crossing is $e^Y/p$.

For each contributing prime use an interval long enough for all
evaluations. Projection to the suffix of the indicated duration
gives a lower bound of $a$ times that duration for the evaluated
cokernel length in the saturated image. The weights $\log p/p$
on the translated support have bounded sum, so the truncation costs
$O(2\delta+b)$ in $D_P$. The source has fixed finite degree and
the kernel has nonpositive degree by neutrality of $T(w)$. The
degree inequality thus gives the lower bound
$-O(1)+a e^Y(w+\epsilon/2)$ for the image degree.

At width $\ell b$ the test quotient has degree $O(e^Y b^2)$ by
separation, and all its further quotients have nonnegative degree
by generic surjectivity from a neutral source. This bounds the
degree of the image cut transported to that width. Returning to
$w$ by one fixed good radix increases it by at most
$a e^{Y+\ell}(w+O(b))$ by the upper depth bound on subquotients.
Consequently
\[
  a\big(w+\epsilon/2-e^\ell(w+O(b))\big)\ll b^2+e^{-Y}.
\]
Choose $\delta$ small enough for the truncation, then $\ell,O$
small enough for the continuity estimate and
$e^\ell w<w+\epsilon/8$. Fix $V$ inside $O$ before taking $b$
small. The coefficient of $a$ is then at least $\epsilon/4$,
and the claimed loss is at most $a$.
\end{proof}

\subsection{Projections attached to a limiting measure}

\begin{lemma}\label{ha:frames}
Let $\mathcal M_{R_n}\to\mu$ vaguely with $R_n\to+\infty$, and
let $L$ be a closed subgroup of $Z$ containing $\supp\mu$. Set
$X=Z/L$ and $c(z)=zL$. For each Borel $B\subset X$, the slot
projections for $c^{-1}(B)$ extend to an integral idempotent of
the restriction family. In every box the rank of this projection
is the area of the box times $\eta(B)$, for a single probability
measure $\eta$ on $X$.
\end{lemma}
\begin{proof}
The projection of $\supp\mu$ to $\R$ is closed by compactness of
$G$ and is the whole line by the first marginal. Thus every coset
has a representative $(0,g)$, so $X$ is compact. Use on $Z$ the
sum of the real distance and a compatible bi-invariant distance on
$G$. On $X$ take the distance between the cosets, equivalently
$d_X(c(z),c(y))=\inf_{l\in L} d_Z(z,yl)$. This is a metric since
$L$ is closed and right translations are isometries. It is invariant
under the left action of $Z$, and $c$ is $1$-Lipschitz.

For nonnegative functions $f\in C_c(\R)$ and $\psi\in C(X)$,
let $P(t,x)=f(t)\psi(c(t,x))$. Uniformly for $g\in G$,
\begin{equation}\label{ha:cosetlimit}
  D_P(R_n,g)\longrightarrow \psi(c(0,g))\int_\R f(t)\,dt .
\end{equation}
Indeed $(0,g)(v,h)^{-1}L=(0,g)L$ on $\supp\mu$. Vague convergence
gives the formula pointwise and equicontinuity gives uniformity.
This identity lets us use the frame argument of
\cite[Lemma~9.39]{OA}, \oasrc{45368}{45397}{921}, along this one sequence
even when the coset depends on the log frequency.

At width $w>0$ a frame consists of disjoint short bands with constant
thicknesses of total area $w$. Evaluation on a frame is a generic
isomorphism. In two frames let $U_1,U_2$ be the kernels of the
conditions over $B$, and let $U'_1$ be the kernel for $X\setminus B$
in the first frame. We claim that
\begin{equation}\label{ha:modular}
                     (U_1+U_2)\cap U'_1=0 .
\end{equation}
Push $\lambda$ on bounded ranges of frequency and age slightly
larger than both frames to $X$ by $c$. For this finite measure take
compact subsets of $B$ and its complement leaving arbitrarily small
mass uncovered. Choose a continuous $q:X\to[0,1]$ equal to one and
zero on the respective compact sets. Then $\psi=\min(1,2q)$ and
$\psi'=\min(1,2-2q)$ agree with the two indicators there, and their
closed sets of value one, $A,A'$, cover $X$. Approximate the two
thickness functions by nonnegative continuous functions $f_1,f_2$
of compact support with integrals slightly above $w$. The profiles
$f_1\psi(c),f_2\psi(c),f_1\psi'(c)$ approximate the three kernels
in rank distance. Off the discarded part of $X$ the subgraph errors
are bounded by the $L^1(dt)$ errors in the thicknesses, by the
$(t,u)$ marginal.

For the first two profiles \eqref{ha:cosetlimit} gives a fixed
positive margin above $w$ on $\{g:c(0,g)\in A\}$ at all sufficiently
late $R_n$. For the third it does so on $\{g:c(0,g)\in A'\}$.
Cover these two compact subsets of $G$ by finitely many of the
neighbourhoods in Lemma~\ref{ha:excess} for the respective profiles.
Take a common shorter length $\ell$. On the same
$\lceil w/(\ell b)\rceil$ disjoint bands starting at late $R_n$,
impose vanishing to thickness $b$ on the first subset for the
first two kernels and on the second for the third. These phase
sets use $c(0,g)$ throughout each band. The sum of the first two reduced
kernels meets the third only in zero, since the intersection
vanishes on full bands of total area at least $w$. In each kernel
the loss is at most the sum of the individual losses measured from
that kernel, by subadditivity of codimension. This is
$O(b)+O(\sum_n e^{-R_n})$ with the sum over the selected indices.
First take $b$ small, then choose the indices late enough, and
finally let the approximation errors tend to zero. Continuity of
sum and intersection in rank distance proves \eqref{ha:modular}.

Since $U_1+U'_1=T(w)_{\rm gen}$, the modular law yields
$U_1+U_2=U_1+((U_1+U_2)\cap U'_1)=U_1$. Interchange the two
frames and repeat for the complement. The resulting generic
projection on $T(w)$ is independent of the frame. Comparing single
boxes shows that the mass over $B$ depends only on the area.
Comparing two disjoint boxes with one of the same total area gives
additivity. The mass is between zero and the area, hence proportional
to it. One fixed box gives countable additivity of $\eta$.

For integrality take a frame of one band of fixed short length
and fixed thickness, and let its left endpoint $y$ tend to
$-\infty$. Choose a compact $A_1\subset B$ and an open $O_1\supset B$
with $\eta(O_1\setminus A_1)$ arbitrarily small. We can separate
their preimages on this band at slot cost $O(e^y)$ uniformly in $y$.
Indeed, for $\delta=d_X(A_1,X\setminus O_1)>0$, subdivide into
equal shorter bands of length less than $\delta/4$. Cover $G$ by
finitely many compact sets with open enlargements of diameter less
than $\delta/4$. For each shorter band and compact set whose product
meets $c^{-1}(A_1)$ use Lemma~\ref{mk:sep} at full thickness with
that enlargement. The enlarged rectangles lie in $c^{-1}(O_1)$
by the Lipschitz bound. Only finitely many lengths and phase sets
are used. Equation~\eqref{ha:affine} gives the same $O(e^y)$ bound
at width $w$ in the enclosing box. Taking the maximum preserves
this bound by submodularity and nonnegativity there. Band endpoints
are null. For empty $A_1$ or $O_1=X$ use the empty or full profile,
respectively.

By proportionality the error in rank is at most
$w\eta(O_1\setminus A_1)$. Generic surjectivity bounds the cost
of the kernel on $T(w)$ by the slot cost. Taking $y$ sufficiently
negative for each accuracy and using upper semicontinuity of degree
shows that the common kernel has degree zero. The complementary
kernel also has degree zero. The direct sum of their saturated
representatives maps to $T(w)$ by a generic isomorphism of loss
zero, giving an integral splitting.

Every generic evaluation respects the splitting. Subdivide its box
until each piece has area at most $w$, and complete each piece to
a frame. Commutation with radices on the source now follows by
testing in a frame at the target width, since slot projections
commute with changes of width. These are equalities of integral
maps by faithfulness on generic fibres. By fullness and
\cite[Lemma~6.55(3)]{OA}, \oasrc{34803}{34808}{567}, the source maps
extend uniquely to an endomorphism of the family. Its slot maps
equal the original projections generically by wide evaluation and
change of width, hence have the prescribed specialized graphs.
\end{proof}

\subsection{Crossing at a fixed prime}

We now take $G=K$, so $Z=\R\times K$.

\begin{lemma}\label{ha:support}
For every vague limit $\mu$ of $\mathcal M_Y$ as $Y\to+\infty$,
the closed subgroup generated by $\supp\mu$ is $Z$.
\end{lemma}
\begin{proof}
Let $L$ be this subgroup and keep $c:Z\to X=Z/L$ and the metric
of Lemma~\ref{ha:frames}. We first show that for each
$p\in\mathcal P$,
\begin{equation}\label{ha:fixed}
 (\log p,h)\in L\qquad
       \big(h\in\supp\operatorname{law}(k_p)\big).
\end{equation}
Fix two short bands related by translation by $\log p$, with
thicknesses $2$ on the earlier and $1$ on the later band. Fix a
positive duration within the crossing bound. The crossing $C$
from the earlier to the later slot is locally surjective, and the
target has positive evaluated length. By
\cite[Definition~6.25 and Lemma~6.55(1)]{OA},
\oasrc{33820}{33846}{555}, \oasrc{34764}{34767}{567} and
\oasrc{34865}{34874}{568}, morphisms of
restriction families commute with the crossing. Thus for each
Borel $B\subset X$ the two local projections of
Lemma~\ref{ha:frames} satisfy
\[
                   C P_B^- = P_B^+ C .
\]
Here $-$ and $+$ refer to the earlier and later slots.
Choose a sequence of finite Borel partitions of $X$ of mesh
tending to zero. The commutation identities for the fixed
projections in these countably many cells hold on a common set
of evaluations of full measure. For transport by an element
depending on the evaluation, apply \eqref{mk:transport} at
that evaluation: approximation there uses the sum of the source
measure and the pullback of the target measure, as in
Section~\ref{sec:marks}.

At such an evaluation put $a=(\log p,k_p)$. If $a\notin L$,
then $d_X(c(z),c(za))=d_X(L,aL)>0$ for every $z$. Take a
partition of smaller mesh. By \eqref{mk:transport} the earlier
labels over each cell $B$ move entirely outside that cell, so
$P_B^+ C P_B^-=0$. Commutation gives $C P_B^-=0$. Summing over
the partition contradicts surjectivity. Thus $a\in L$ almost
surely, and closedness gives \eqref{ha:fixed}.

The projection of $L$ to $K$ is now dense by
Theorem~\ref{gr:generate}. Its projection to $\R$ is surjective
by the first marginal. To rule out a relation between the two
coordinates, put $B_0=\{x:(0,x)\in L\}$. This closed subgroup
is normal in the dense projection and hence in $K$. The fibre of
$L$ at $t$ determines a single coset in $K/B_0$. These cosets
define a homomorphism $\R\to K/B_0$ with dense image. It is
continuous, since for $t_j\to t$ any limit of representatives
along a subsequence represents the coset at $t$, by compactness
and closedness. Thus $K/B_0$ is a connected compact abelian Lie
group. If nontrivial, it has a character with infinite image,
contradicting Corollary~\ref{gr:characters} after pullback to $K$.
Consequently $B_0=K$ and $L=Z$.
\end{proof}

\subsection{Propagation using the gaps between distant bands}

Let $dg$ be Haar probability on $K$, and set
$m(P)=\int P(t,g)\,dt\,dg$.

\begin{theorem}\label{ha:compact}
With the first limit taken vaguely as $Y\to+\infty$, we have
\begin{equation}\label{ha:law}
 \mathcal M_Y\longrightarrow dt\,dg,\qquad
 d\lambda=dt\,dg\,du,\qquad
 r_w(P)=(w-m(P))_+ .
\end{equation}
The last formula holds for every profile and $w\ge0$.
\end{theorem}
\begin{proof}
We adapt the argument of \cite[proof of Theorem~7.1]{First}, keeping
both coordinates of the support in $\R\times K$.
Suppose that for a continuous profile $P$ and $g_0\in K$,
\begin{equation}\label{ha:start}
                  \limsup_{Y\to\infty}D_P(Y,g_0)>w>0 .
\end{equation}
Choose $Y_i$ increasing with successive gaps tending to infinity
and $D_P(Y_i,g_0)>w+2\epsilon$ throughout for some $\epsilon>0$.
After passing to a subsequence there is one measure $\mu$ such that
\begin{equation}\label{ha:gaps}
       \mathcal M_{Y_j-Y_i}\longrightarrow\mu
              \qquad(i\to\infty,\ j>i\ \text{arbitrary}).
\end{equation}
Indeed the translates have compact metrizable closure in the vague
topology by the strip bound and compact exhaustion. For each $n$
cover the closure by finitely many sets of diameter less than $1/n$
and colour a pair by the first set containing its gap measure.
An infinite homogeneous subsequence exists for each finite colouring.
Successively choose one index and retain an infinite tail joined to
it in a single colour, then take the chosen indices with the same
recurring colour. Applying this construction on nested subsequences
and taking a diagonal subsequence makes the gap measures Cauchy
uniformly over pairs in each tail. This proves \eqref{ha:gaps}.

Write $S_\mu=\supp\mu$. The products of elements of $S_\mu$,
including the empty product, are dense in $Z$. Indeed, for
$s\in S_\mu$ choose $s'\in S_\mu$ with opposite real coordinate,
using the first marginal and compactness of $K$. Then
$ss'\in\{0\}\times K$, so $(ss')^{-1}$ is a limit of nonnegative
powers of $ss'$ by compactness. Thus $s^{-1}=s'(ss')^{-1}$ lies
in the closure of the products, and Lemma~\ref{ha:support} applies.

For a continuous profile $Q$ define the open set
\[
   \mathcal U(Q)=\{(v,g)\in Z:\liminf_i D_Q(Y_i+v,g)>w\}.
\]
Openness follows from the common modulus of continuity. We claim
that for compact $A\subset\mathcal U(Q)$, finite $S_0\subset S_\mu$
and $\delta>0$, there is a continuous profile $Q'\ge Q$ with
\begin{equation}\label{ha:propagate}
  r_w(Q')\ge r_w(Q)-\delta,\qquad
  A\cup AS_0\subset\mathcal U(Q').
\end{equation}
Fix $a=(v,g)\in A$ and $s=(u,h)\in S_0$. For all sufficiently
late $i$ there is a fixed positive margin above $w$ at $(Y_i+v,g)$.
Use half this margin in Lemma~\ref{ha:excess} to obtain $\ell,V$.
Now shift the left endpoint $Y_i+v$ to the left by a fixed
$0<\tau<\ell/2$ so small that the half margin remains. Choose
a continuous function $0\le B_a\le1$ supported inside
$(v-\tau,v-\tau+\ell)\times V$ and equal to one near $a$.
The bump $bB_a(t-Y_i,x)$ costs $O_a(b^2+e^{-Y_i})$ in rank
when adjoined to $Q$.

At $(Y_j+y,x)$ the contribution of this bump to $D$ equals
\[
       b\int B_a(y-t,xk^{-1})\,d\mathcal M_{Y_j-Y_i}(t,k).
\]
For $(y,x)=as=(v+u,gh)$ the integrand equals one near $(u,h)$.
On a neighbourhood $W_{a,s}$ of $as$ it has a common nonnegative
continuous minorant of compact support positive at $s$. By
\eqref{ha:gaps} the contribution is at least $b c_{a,s}$ there,
where $c_{a,s}>0$ is independent of $j>i$ for sufficiently late $i$.

Cover $AS_0$ by finitely many such neighbourhoods. For each chosen
pair use $\lceil(w+1)/(b c_{a,s})\rceil$ different late indices,
all the resulting bands mutually disjoint and clear of the support
of $Q$. Take $Q'$ to be the maximum of $Q$ and all the bumps.
Their contributions add, so at every later $j$ the lower bound
on each neighbourhood is at least $w+1$. Every rank loss is
measured relative to the same $K_w(Q)$, hence their sum bounds
the combined loss. With the finite cover fixed, first take $b$
so small that the $O(1/b)$ quadratic errors sum to less than
$\delta/2$, then choose the indices so late that the exponential
errors sum to less than $\delta/2$. This proves \eqref{ha:propagate}.

Take a compact neighbourhood $A_0$ of $(0,g_0)$ inside
$\mathcal U(P)$. By density the right translates of its interior
by products from $S_\mu$ cover $Z$. Finitely many cover
$\{0\}\times K$. With $S_0$ the finite set of letters in those
products and $n$ their maximum length, the compact sets
$A_j=A_0(S_0\cup\{1_Z\})^j$ therefore satisfy
$A_n\supset\{0\}\times K$. Apply \eqref{ha:propagate} successively
to $A_0,\ldots,A_{n-1}$ with arbitrarily small total loss. The
resulting $Q$ has $\{0\}\times K\subset\mathcal U(Q)$.
Compactness and equicontinuity give a uniform positive margin for
all $g$ and all sufficiently late $Y_i$. Use a finite cover from
Lemma~\ref{ha:excess} with a common shorter length $\ell$. On
$\lceil w/(\ell b)\rceil$ disjoint late bands impose the condition
of thickness $b$ on the entire group. As in the proof of
\eqref{ha:modular} the loss can be arbitrarily small, while full
box interpolation kills the kernel. This proves
\begin{equation}\label{ha:kill}
       \limsup_{Y\to\infty} D_P(Y,g_0)>w>0
                           \quad\Longrightarrow\quad r_w(P)=0 .
\end{equation}

For $x\in K$ the profile $P_x(t,g)=P(t,x^{-1}g)$ satisfies
\eqref{ha:start} at $xg_0$. Thus $m_\lambda(P_x)\ge w$ by
\eqref{ha:loss} and \eqref{ha:kill}. Averaging in $x$ uses only
the $(t,u)$ marginal of $\lambda$ and gives $m(P)\ge w$.
Letting $w$ increase to the limsup shows that
$\limsup_Y D_P(Y,g)\le m(P)$ everywhere. Apply this bound to
$\max_{x\in K}P(t,x)-P(t,g)$ and use convergence of the first
marginal for the reverse inequality. At $g=1$ this proves the
first assertion of \eqref{ha:law} by inversion on $Z$.

For continuous $P$ of mass greater than $w$, \eqref{ha:kill}
now gives $m_\lambda(P)\ge w$. Hence $m_\lambda(P)\ge m(P)$.
Approximate $b\one_O$ increasingly by continuous profiles for
relatively compact open $O\subset Z$. For every $b>0$ the measure
$\lambda(\,\cdot\,\times[0,b))$ therefore dominates $b\,dt\,dg$
by regularity. Equality holds on bounded full strips by the marginal,
so the measures agree. Varying $b$ gives the second assertion.
Now \eqref{ha:loss} gives continuity of $r_w$ in $L^1(dt\,dg)$.
Density gives rank zero for all profiles of mass greater than $w$,
and continuity gives the same at mass $w$. For smaller mass,
compare both with zero and with an enlargement to mass $w$ in
\eqref{ha:loss}. This proves the last assertion.
\end{proof}

\section{Prime sums for the monomial group}\label{sec:estimates}

For a continuous finite dimensional unitary representation $U$ of $K$ put
\[
 b_U(p^a)=\E_p\Tr U(k_p^a)\qquad(p\in\mathcal P,\ a\ge1).
\]
The expectation is over the local evaluations at $p$. We take the
power at one evaluation, including all its changes of label, before
averaging. The estimates apply directly to these averages.

\begin{theorem}\label{thm:analytic}
Suppose $U^K=0$. For $x\ge2$ one has
\begin{align}
 \sum_{\substack{p\in\mathcal P,\ a\ge1\\p^a\le x}}
        (\log p)b_U(p^a)&\ll_U\sqrt x\log^2(2x),\label{aa:powers}\\
 \sum_{\substack{p\in\mathcal P\\p\le x}} b_U(p)
        &\ll_U\sqrt x\log(2x).\label{aa:prime}
\end{align}
The series in the exponent of
\begin{equation}\label{aa:euler}
 F_U(s)=\exp\left(\sum_{p\in\mathcal P}\sum_{a\ge1}
                       \frac{b_U(p^a)}{a p^{as}}\right)
\end{equation}
converges locally uniformly for $\Re s>1/2$. Thus $F_U$ is holomorphic
and nonzero there. The system and the omitted primes are fixed.
\end{theorem}

For a general representation take the orthogonal complement of the
invariants. This subtracts their dimension from every power trace.
By Proposition~\ref{ma:local} the traces in our application are
independent of the evaluation. Thus the determinant expansion identifies
\eqref{aa:euler} with the incomplete Euler product of the complement
on $\Re s>1$.

\subsection{Degree at the interpolation threshold}

Write $d\kappa=dt\,dg$ with $dg$ Haar probability on $K$, and
$m(Q)=\int Q\,d\kappa$, $M(Q)=\int e^tQ\,d\kappa$.
For a finite sum $Q=\sum_i Q_i$ of regular profiles on disjoint short
bands we claim
\begin{equation}\label{aa:degree}
 \mathcal R(Q):=\sum_{p\in\mathcal P,\ a\ge1}(\log p)
    \int e^t Q(t,g)\,\E_p Q(t+a\log p,gk_p^a)\,d\kappa
       \le m(Q)M(Q)+\sum_i\xi(Q_i).
\end{equation}
Only finitely many shifts occur. At width $w=m(Q)$ the map to the
direct sum of the slot quotients is generically an isomorphism by
Theorem~\ref{ha:compact}. Its degree loss is the right hand side
by \eqref{ha:affine}. We verify the local hypotheses of the area
comparison in \cite[Proposition~9.46]{OA} and \cite[Lemma~8.2]{First}.

Fix $p$ and an evaluation. Round the heights down and align the bands
modulo $L_p=\log p$. On one strip of length $L_p$ take the common
refinement of the translated level sets and a fine partition in $t$,
using powers of $(L_p,k_p)$ for the translations. Translating each
cell back gives a row of cells of equal $\kappa$-mass $m_0$, since
right translation preserves $dg$. In increasing order let $a_i$ be
their heights and $\eta_i=L_p\inf_{t\in I_i} e^t$ for their respective
frequency intervals $I_i$. Omit zero heights.

In a common thick slot the dual packet $J_i(b,d)$ of thickness $b$
on a prefix of duration $d$ has length $m_0bd$, with strict restriction
under cutting. For $i<j$ each packet of thickness $b$ lies in the other
at thickness $b+d/\eta_i$ on every interval of duration $d$,
by \eqref{mk:packet}. Indeed \eqref{mk:transport} uses the same $k_p$
throughout the row. These are precisely the conditions for the
rectangle calculation of \cite[(9.43)]{OA}
(\oasrc{45601}{45617}{929}, \oasrc{45663}{45677}{929}). Thus for
$D_0\ge\sum_i\eta_i a_i$, with $J_i=J_i(a_i,D_0)$,
\[
     \sum_i |J_i|-\left|\sum_i J_i\right|
                \ge m_0\sum_{i<j}\eta_i a_i a_j .
\]
The rounded targets are local quotients of the given targets. On
duals each row map factors through the sum of its packets by
compatibility with evaluation. Hence the displayed defect contributes
to the cokernel length, and the row kernels add in direct sum.
For fixed $p$ the support and height bounds allow a single $D_0$
for all subdivisions and evaluations. As the mesh and rounding errors
tend to zero each forward pair occurs once with weight $L_p e^t$
at its earlier frequency. Bounded convergence gives the claimed
integral before expectation as a lower bound for each evaluation.
This integral is measurable in $k_p$, so we can average the bound
without choosing subdivisions measurably. Summing over $p$ proves
\eqref{aa:degree}.

\subsection{Tests on a short band}

Fix a sufficiently small $h<\log 2$. On $J=(T,T+h)$ put
$H=4e^{-T/2}$ and $w_0=hH$. Let $v$ range over zero and the signed
real and imaginary parts of the matrix entries of $U$ in a fixed
orthonormal basis. We use the following form of
\cite[Lemma~8.3]{First}. For each $v$ there are two regular profiles
$P_v^\pm$ supported on $J$, between zero and $H$, with
\begin{equation}\label{aa:levels}
 \frac{P_v^++P_v^-}{2}=\one_J e^{-t/2}(2+v(g)),\qquad
 \sum_{J'} C_{w_0}(P_v^\pm\one_{J'})\ll_U\log(2n)
\end{equation}
for every partition of $J$ into $n$ intervals $J'$, uniformly in $T$.
Throughout these partitions we may discard the endpoints, which have
zero rank measure by the log frequency marginal.

Take the complex algebra of polynomials in the real matrix coordinates
of the monomial action and the indicators on $\Sigma$. The indicators
distinguish elements of $\Sigma$ inducing the same permutation.
The algebra separates points of $K$ and is dense in $C(K)$ by
Stone--Weierstrass. Matrix multiplication is linear in either argument
with the other fixed, and translations permute the finite indicators.
Thus all translates of a polynomial span a finite dimensional
subspace of the algebra. It follows that convolution with
$d_\rho\overline{\chi_\rho}$ by right translation preserves the
algebra for every irreducible representation $\rho$ of dimension
$d_\rho$ and character $\chi_\rho$. This projection maps the dense
algebra onto the whole finite dimensional coefficient space by
Schur orthogonality. In particular each $v$ is such a polynomial.

At width $w_0$ write $c_B=C_{w_0}/(hH)$ for the cost per unit
of box rank, allowing infinite cost for an irrational cut.
The integrated estimate in \eqref{mk:layer} for
$\{\pm f-\delta u/H>s\}$, with any fixed $\delta>0$ and $s$ in
a bounded interval, is $O(e^T H)$ for the generators. It holds
also for $e^{-(t-T)/2}$ by the subband and age prefix bounds.
We recall the closure argument of \cite[(8.9) and its proof]{First}.
Integrated cost of positive levels of nonnegative variables is
subadditive by sorting sums of indicators by maxima and minima,
then using step approximations and lower semicontinuity. Bounded
shifts cost at most a constant times the full box cost. Distributing
the age term among the summands gives the estimate for linear
combinations, and submodularity gives it for maxima and minima.
For $|f|\le b$ with $b>0$ use
\[
 f^2=2\int_0^b\big((f-y)_++(-f-y)_+\big)\,dy .
\]
Assign age coefficient $\delta/(4b)$ to each term in the
Riemann sums, using a maximum for a positive part and a minimum
for its negative. The bounds are uniform in $y$ and pass to the
limit by lower semicontinuity and Fatou's lemma. Polarization
therefore gives the estimate for products.

Apply this with $\delta=1$ to
$f=e^{-(t-T)/2}(2+v)/4$, which stays uniformly inside $(0,1)$.
Integrating the costs at levels $s$ and $-s$ over a fixed small
positive interval gives a common $s$ for which both costs per unit
rank are $O_U(e^T H)$. Thus $P_v^\pm=H\one_J(f\pm s)$ have bounded
cost since $h e^T H^2=16h$. For either profile $P$ put $B'=H\one_J$
and abbreviate $C_{w_0}$ to $C$. By submodularity,
\[
 \sum_{J'} C(P\one_{J'})-C(P)
       \le \sum_{J'} C(B'\one_{J'})-C(B').
\]
Indeed, compare the current profile and the full height on one
piece. Their meet is the restriction of the current profile to that
piece, and their join fills it to height $H$. Each replacement can
only increase the difference. At this width the costs are
nonnegative. The slot bound
\cite[(6.2)]{OA} (\oasrc{33805}{33808}{554}) and \eqref{ha:affine}
give $C(B'\one_{J'})\ll_h |J'|(h+\log(2/|J'|))$. Concavity gives
\eqref{aa:levels}.

\subsection{Modulation and extraction of the prime powers}

\begin{proof}[Proof of Theorem~\ref{thm:analytic}]
For $l=a\log p$, $p\in\mathcal P$, write
$c_l=p^{-a/2}(\log p)b_U(p^a)$. We first prove
\begin{equation}\label{aa:mod}
 \Re\sum_{0<l<X}c_l e^{-i\alpha l}(X-l)
       \le C_U X\log(2+|\alpha|)\qquad (X\ge1,\ \alpha\in\R).
\end{equation}
We combine the two averages of \cite[\S8.3]{First}.
Take $A(t,g)$ to be the real or imaginary part of
$e^{-i\alpha t}U_{ij}(g)$. Cover $(0,X)$ by consecutive bands of
length $h$, retaining a full last band and cutting it at $X$.
Independently on each band we construct a random profile $Q$ of mean
\[
       P(t,g)=\one_{(0,X)}e^{-t/2}\big(2+A(t,g)/4\big).
\]
Write $A=d_1(t)v_1+d_2(t)v_2$, with $v_1,v_2$ the real and imaginary
parts of $U_{ij}$ and $d_1,d_2$ signed sines or cosines. Partition each
band into $O_h(1+|\alpha|)$ intervals $(a',b')$ with
$|\alpha|(b'-a')\le1$. On each interval, for $r=1,2$ give the
constant choice $\operatorname{sgn}(d_r(a'))v_r$ probability
$|d_r(a')|/4$ and the choice $\one_{t>y}\operatorname{sgn}(d'_r(y))v_r$
probability density $|d'_r(y)|\,dy/4$ on $(a',b')$.
These alternatives are mutually exclusive and their total probability
is at most $(2+2|\alpha|(b'-a'))/4\le1$. Choose zero otherwise.
The mean is $A/4$ by integration. Independently choose a fair sign
for the band and on each resulting piece use the
restriction of $P_v^\pm$ for its chosen function $v$ and this sign.
Set $Q=0$ beyond $X$. Equation~\eqref{aa:levels} gives the stated
mean. It also bounds the sum of the $\xi$ of the pieces by
$O_U(X\log(2+|\alpha|))$ for every outcome, since each $\xi$ is
at most its cost at $w_0$ and we may sum the nonnegative costs over
the finite list of profiles.

Apply \eqref{aa:degree} to these pieces and replace the cost sum by
its uniform upper bound before averaging. Every lag $l\ge\log 2$
connects different bands, so the average of $\mathcal R(Q)$ equals
$\mathcal R(P)$. In the average of $m(Q)M(Q)$ only pairs within
one band require a correction. On that band the mass and moment are
$O_h(e^{-T/2})$ and $O_h(e^{T/2})$, so the average is
$m(P)M(P)+O_h(X)$.

All linear terms in $A$ vanish since $\int_K U(g)\,dg=0$ and $dg$
is right invariant. For $P_0=2\one_{(0,X)}e^{-t/2}$ one has
\[
 m(P_0)M(P_0)-\mathcal R(P_0)
  =4\left(\int_{-X}^{X}(X-|u|)\cosh(u/2)\,du
         -\sum_{0<l<X}(\log p)p^{-a/2}(X-l)\right)=O(X)
\]
by the scalar rectangle estimate \cite[Lemma~11.13, (11.8)]{OA}
(\oasrc{47119}{47141}{972}). Each omitted prime changes the expression by
$O_p(X)$ by geometric summation. Thus the quadratic term satisfies
\[
 \frac1{16}\sum_{0<l<X}(\log p)p^{-a/2}
 \int_0^{X-l}\!\!\int_K A(t,g)\,\E_p A(t+l,gk_p^a)\,dg\,dt
          \le C_U X\log(2+|\alpha|).
\]
Add this inequality for both parts of each entry, then sum over
$i,j$. Writing $W(t,g)=e^{-i\alpha t}U(g)$, at each evaluation we have
\[
   \Re\sum_{i,j}\overline{W_{ij}(t,g)}\,W_{ij}(t+l,gk_p^a)
        =\Re\big(e^{-i\alpha l}\Tr U(k_p^a)\big).
\]
The integral now contributes a factor $X-l$. This proves \eqref{aa:mod}.

To recover complex sums, put
$T_X(\alpha)=2\Re\sum_{0<l<X}(1-l/X)c_l e^{-i\alpha l}$.
In the convention $\widehat f(y)=\int f(t)e^{-iyt}\,dt$, take a
nonnegative Schwartz function $k\ge1$ on $[-1,1]$ with $\widehat k$
supported in $(-\log 2,\log 2)$. One can square the modulus of the
Fourier transform of a nonnegative smooth bump of sufficiently small
support about zero and rescale the result by a constant. Since every
frequency of $T_X$ lies outside this gap,
$\int k(\alpha-Y)T_X(\alpha)\,d\alpha=0$. By \eqref{aa:mod} the
weighted positive part has integral $O_U(\log(2+|Y|))$, and the
negative part has the same integral. Hence
\[
        \int_{Y-1}^{Y+1}|T_X(\alpha)|\,d\alpha
                     \ll_U\log(2+|Y|).
\]
For $f\in C_c^\infty((0,\infty))$ integrate $T_X(\alpha)$ against
$\widehat f(-\alpha)/(2\pi)$. Fourier inversion removes the conjugate
terms since $f(-l)=0$. Only finitely many $f(l)$ contribute, so
letting $X\to\infty$ gives
\[
 \left|\sum_l c_l f(l)\right|
 \ll_U\sum_{n\in\Z}\log(2+|n|)
       \sup_{n\le y\le n+1}|\widehat f(y)|.
\]

Set $m=\lfloor x\rfloor$, $Y=\log(m+1/2)$ and $\delta=1/(10m)$.
Multiply $e^{t/2}$ by a fixed smooth cutoff rising from zero to one
between $(\log 2)/2$ and $\log 2$ and by a smooth cutoff falling from
one to zero on $[Y-\delta,Y+\delta]$ by rescaling a fixed function.
The latter interval contains no logarithm of an integer. The resulting
$f$ thus gives exactly the sum in \eqref{aa:powers}. Its $L^1$ norm
and that of $f'$ are $O(\sqrt x)$, while $\|f'''\|_1\ll\sqrt x\,\delta^{-2}$.
Integration by parts gives
\[
       |\widehat f(y)|\ll\frac{\sqrt x}{1+|y|}(1+\delta|y|)^{-2}.
\]
Splitting the sum over $n$ at $1/\delta$ proves \eqref{aa:powers}.
The terms with $a\ge2$ cost $O_U(\sqrt x)$ by Chebyshev's estimate
and $|b_U(p^a)|\le\dim U$. Partial summation gives \eqref{aa:prime}
and locally uniform convergence of the $a=1$ series in
\eqref{aa:euler} on $\Re s>1/2$. The higher powers converge there
absolutely and locally uniformly.
\end{proof}

\section{Pure subquotients and the pole over the base field}\label{sec:cycles}

We first recover representations of $K_D$ from tensor constructions
that are given only over an extension of $D$. There are two
inductions in the argument. The first retains the descent data of
the representation. The second collects the primes of $D$ above
a rational prime.

\subsection{Comparison of fixed spaces}
Use the coefficient identification of Section~\ref{sec:matching}.
Write $H^j$ for geometric \'etale cohomology with rational
$\ell$-adic coefficients, extending scalars when necessary.
For a list of labels $i_1,\ldots,i_m$ put
\[
 B=\left(\bigotimes_{b=1}^m H^1(E_{i_b})\right)(a),\qquad
 B_0=\bigotimes_{b=1}^m V_{i_b}^{\vee},\qquad w=m-2a .
\]
Thus $B$ is a $\Gamma_F$-module and $B_0$ is an algebraic
$N^{\rm alg}$-module. On the double cover in \eqref{ma:lift}
their actions in the chosen bases satisfy
\begin{equation}\label{cy:norm}
            z^w B(\sigma)=B_0(t(\sigma,z))
            \qquad ((\sigma,z)\in\widetilde\Gamma_F).
\end{equation}
Indeed $H^1$ is the linear dual of the covariant Tate module
and the twist contributes $z^{2a}$. We use the same notation for
a finite direct sum of these spaces in one weight.

\begin{lemma}\label{cy:fixed}
If $w=0$ then $B^{\Gamma_F}=B_0^N$ in the comparison bases.
For any two such constructions $B,C$ of the same weight one has
\[
                \Hom_{\Gamma_F}(B,C)=\Hom_N(B_0,C_0).
\]
\end{lemma}
\begin{proof}
An $N$-invariant vector is $N^{\rm alg}$-invariant by Zariski
density, so \eqref{cy:norm} gives one inclusion in weight zero.
For the other, each summand is the K\"unneth component of
$H^{2a}(P)(a)$ with degree one on each factor of
$P=\prod_{b=1}^{2a}E_{i_b}$. The empty product gives the assertion
immediately. By \cite[Theorem~1.3 and \S2]{LZ}, invariant classes
on $P$ lie in the span of products of geometric divisor classes.

The product polarization identifies divisor classes with
Rosati symmetric rational endomorphisms, and the corresponding
alternating forms on the Tate module are obtained by inserting
these endomorphisms in the polarization pairing
\cite[Ch.~I, \S13 and Proposition~14.2]{MilneAV}.
Every block of each endomorphism commutes with the action of $N$
in the sense of \eqref{ma:K} with $g=1$. The group preserves the
pairing on every plane, hence the divisor classes, their products
and their projections to the specified K\"unneth components.
This proves the first assertion. Apply it to $B^\vee\otimes C$,
using $H^1(E_i)^\vee\simeq H^1(E_i)(1)$ and the same alternating
form on $V_i$.
\end{proof}

\subsection{Descent of the projector}
Let $M$ be as in Theorem~\ref{thm:pure}. Enlarge $F$ at the
outset so that $M|_{\Gamma_F}$ is a subquotient of $B$ as above.
Include all conjugate labels and all the homomorphisms required in
Section~\ref{sec:matching}. If every tensor is empty we may include
one unused elliptic curve. The direct sum of the $H^1(E_i)$ and the
cyclotomic character is semisimple over $F$ by Faltings
\cite{Faltings}, see also \cite[Ch.~IV, Theorem~1.2]{MilneAV}.
The identity component of the Zariski closure of its image is
reductive. Indeed its unipotent radical is normal in the entire
group and has a nonzero fixed vector in each irreducible summand,
so it acts trivially. Complete reducibility in characteristic zero
and averaging over the component group now give semisimplicity
of $B$. Hence $M|_{\Gamma_F}$ is a direct summand, and $M$ is
semisimple over $D$ by averaging splittings over $\Sigma_D$.

In particular $M$ is the image of an equivariant projector $P$ in
\[
 W=\Ind_{\Gamma_F}^{\Gamma_D} B .
\]
Indeed induction preserves the direct summand, and the induction
of $M|_{\Gamma_F}$ is $M$ tensored with the regular permutation
representation of $\Sigma_D$. On the algebraic group take
\[
 W_0=\Ind_{N^{\rm alg}}^{K_D^{\rm alg}} B_0 .
\]
This is a finite sum over components, with an algebraic action on
each component. Its pullback by $t$ is $z^w W$ on
$\widetilde\Gamma_D$. To see this, choose representatives of
$\widetilde\Gamma_D/\widetilde\Gamma_F$ and use their images for
$K_D^{\rm alg}/N^{\rm alg}$. Both coset sets are $\Sigma_D$.
The transition on a coset is given by an element of the subgroup,
where \eqref{cy:norm} applies. Tensoring by the character $z^w$
commutes with induction, which gives the asserted identification.

We check that $P$ commutes with $W_0$ on $N^{\rm alg}$. For a
representative $(x,z_x)$ write $t_x=t(x,z_x)$ and $g=x|_F$. On
the corresponding summand the action of $n\in N^{\rm alg}$ is
$B_0(t_x^{-1}nt_x)$. The block of $t_x$ from $i$ to $gi$ carries
the action of $t_x^{-1}nt_x$ at $i$ to that of $n$ at $gi$.
Taking inverse transposes and tensor products therefore puts this
summand in the bases for the labels $g i_b$. By \eqref{cy:norm}
this same change of basis identifies its pullback with the
normalized action on the conjugate tensor of the $H^1(E_{g i_b})$.
On a block between two summands the factors $z^w$ cancel.
Lemma~\ref{cy:fixed} thus gives commutation with $N$ for every
block of $P$, and Zariski density gives the claim.
Each component of $K_D^{\rm alg}$ contains an image under $t$ of a
lift in $\widetilde\Gamma_D$. The projector commutes with these
images since the normalizing factor $z^w$ is scalar. Therefore it
commutes with the whole group.

Write $R_0$ for the action on its image and take
$R=R_0^\vee|_{K_D}$, with a unitary structure obtained by averaging.
The action of $R_0(t(\sigma,z))$ is $z^w M(\sigma)$.
For even $w$ this equals $M(w/2)(\sigma)$, and Lemma~\ref{cy:fixed}
on the conjugate summands, followed by the same component argument,
identifies the fixed spaces on the image. For odd $w$ the
simultaneous $-1$ in $N$ acts by $-1$ on every summand.
Taking the dual preserves the multiplicity of the trivial
representation. We have proved
\begin{equation}\label{cy:fixedrank}
 \dim R^{K_D}=e(M)=
 \begin{cases}
  \dim M(w/2)^{\Gamma_D} & \text{if $w$ is even},\\
  0 & \text{if $w$ is odd}.
 \end{cases}
\end{equation}

\subsection{Primes of the ground field}
Fix a rational prime $p\in\mathcal P$ different from $\ell$.
Its inertia groups are contained in $\Gamma_F$ and act trivially
on $B$, hence on $M$.
For the place selected in Proposition~\ref{ma:local}, now denoted
by $\mathfrak w$, take $\sigma$ and $f$ as there. The cycles of
$f$ on $\Sigma/\Sigma_D$ are indexed by $v\mid p$ in $D$.
Indeed the decomposition group in $F/\Q$ is generated by $f$.
For $g\Sigma_D$ on such a cycle, lift $g$ to
$x\in\Gamma_{\Q}$ and to $k_g\in K$. Then
\[
 v=(x^{-1}\mathfrak w)|_D,\qquad
 f_v=[\kappa(v):\F_p]=\text{length of the cycle},\qquad
 k_v=k_g^{-1} k_p^{f_v} k_g\in K_D .
\]
The class of $k_v$ in $K_D$ is independent of the representative
and of its lift, since any other lift along this cycle is of the
form $k_p^a k_g k'$ with $k'\in K_D$.

The element $x^{-1}\sigma^{f_v}x$ is an arithmetic Frobenius lift
at $v$. With $q_v=p^{f_v}$ its image under \eqref{ma:lift}, using
$\sqrt{q_v}$, is conjugate to $k_v$ by $N^{\rm alg}$. Indeed if
$t(\sigma,\sqrt p)=c k_p c^{-1}$, the conjugating element is
$t(x,z_x)^{-1}c k_g$ with $z_x^2=\chi_\ell(x)$, whose finite
label is trivial. The action of $R_0$ therefore gives the
arithmetic matrix multiplied by $q_v^{w/2}$. Passing to $R$
takes its inverse transpose, whence
\begin{equation}\label{cy:poly}
 \det(1-ZR(k_v))=\det(1-ZT_v),\qquad
 T_v=q_v^{-w/2}\Frob_v^{\rm geom}|M .
\end{equation}
This computation takes place after projection to $M$. It applies
also when no individual tensor summand is defined over $D$.

For $U=\Ind_{K_D}^K R$, the same cycles on $K/K_D$ give
\begin{align}
 \det(1-ZU(k_p))&=\prod_{v\mid p}\det(1-Z^{f_v}T_v),
                                                    \label{cy:euler}\\
 \Tr U(k_p^a)&=\sum_{\substack{v\mid p\\ f_v\mid a}}
               f_v\Tr T_v^{a/f_v}.                  \label{cy:power}
\end{align}
On a cycle, successive changes of basis make all but the final
transition the identity. The last is $R(k_v)$, giving the first
identity. Only a multiple of the length can contribute to the
trace, and then each position contributes the same trace of the
corresponding power. Thus both identities hold for every evaluation
for which the comparison holds, before taking expectations.

\begin{proof}[Proof of Theorem~\ref{thm:pure}]
Split $R=\one^{\oplus e(M)}\oplus R'$ over $K_D$ using
\eqref{cy:fixedrank}. By Frobenius reciprocity
$U'=\Ind_{K_D}^K R'$ has no invariants. Each trivial summand of
$R$ induces to the permutation module on $\Sigma/\Sigma_D$.
Its contribution in \eqref{cy:euler} is the local denominator of
$\zeta_D$ and in \eqref{cy:power} it replaces each $\Tr T_v^{a/f_v}$
by $1$. Thus, first omitting all places above the discarded
rational primes and $\ell$, \eqref{aa:euler} for $U'$ gives
\[
        F_{U'}(s)=
        \frac{L^S(M,s+w/2)}{\zeta_D^S(s)^{e(M)}}\qquad(\Re s>1).
\]
Here we may remove $\ell$ from $\mathcal P$ at the outset.
Theorem~\ref{thm:analytic} extends the quotient as a holomorphic
unit on $\Re s>1/2$. Multiplying \eqref{cy:power} for the
complement by $\log p$ converts $f_v\log p$ into $\log q_v$.
Consequently \eqref{aa:powers} gives
\begin{equation}\label{cy:sum}
 \sum_{\substack{v\notin S,\ j\ge1\\ q_v^j\le x}}
       (\log q_v)\big(\Tr T_v^j-e(M)\big)
            \ll_{M,D,S}\sqrt x\log^2(2x).
\end{equation}
Finitely many further omissions change this sum by $O(\log(2x))$
and the quotient by a unit on $\Re s>0$, since \eqref{cy:poly}
gives eigenvalues of modulus one. Terms with $j\ge2$ in
\eqref{cy:sum} cost $O_{M,D}(\sqrt x)$ by Chebyshev's bound.
Partial summation therefore gives
\begin{equation}\label{cy:primes}
 \sum_{\substack{v\notin S\\ q_v\le x}}
           \big(\Tr T_v-e(M)\big)\ll_{M,D,S}\sqrt x\log(2x).
\end{equation}
\end{proof}

\subsection{Cycle classes and correspondences}
\begin{proof}[Proof of Theorem~\ref{thm:tate}]
Over a finite Galois extension of $D$ the given isogeny identifies
the rational cohomology of $A$ with that of an elliptic product.
Its cohomology in degree $d$ is the $d$th exterior power of its
first cohomology \cite[Ch.~I, Theorem~12.1]{MilneAV}.
Theorem~\ref{thm:pure} thus gives the quotient in every degree.

In degree zero the unit class gives the assertion. For $d=2r>0$,
a class in $H^{2r}(A)(r)^{\Gamma_D}$ becomes a linear
combination of cycle classes over the extension by
\cite[Theorem~1.3]{LZ} on the elliptic product. An isogeny has an
inverse on rational cohomology induced by its transpose graph
divided by its degree. Apply the field trace to the resulting
cycles on $A$ and divide by the extension degree. After restriction
this operation averages the conjugate classes, hence recovers the
given class. In characteristic zero Betti comparison identifies the
dimension of the cycle image with its rational rank modulo
homological equivalence \cite[(1.1.1)]{LZ}. Since $\zeta_D^S$ has a
simple pole at one, the pole of the degree $2r$ factor at $r+1$
has precisely this order.
\end{proof}

\begin{corollary}\label{cy:surjection}
Let $X/D$ be smooth and projective and fix a degree $d$. Suppose
rational algebraic correspondences over $\Qbar$ induce a surjection
\[
             \bigoplus_j H^{d+2a_j}(A_j)(a_j)
                    \longrightarrow H^d(X)
\]
with $a_j\in\Z$ and each $A_j$ geometrically isogenous to a product
of elliptic curves. Then the quotient and prime estimates of
Theorem~\ref{thm:pure} hold for $H^d(X)$. For $d=2r$ the pole order
of $L^S(H^{2r}(X)(r),s)$ at one equals the rational rank of
codimension $r$ cycles over $D$ modulo homological equivalence.
\end{corollary}
\begin{proof}
Take a common finite Galois extension on which all the data are
defined. The source is semisimple there by the tensor argument
above, and the target satisfies Theorem~\ref{thm:pure}. In even
degree twist by $r$ and lift a class fixed over $D$ to a class in
the source fixed over the extension. On the $j$th summand it comes
from cycles of codimension $r+a_j$ by Theorem~\ref{thm:tate}
over the extension. Push these cycles through the given
correspondences and take the normalized field trace as before.
\end{proof}

\section{Independence in Frobenius classes}\label{sec:joint}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Choose a finite Galois extension $F/\Q$ as in
Section~\ref{sec:matching}, containing $L$. For an irreducible
complex representation $\rho$ of $G$, take an algebraic model
and use the chosen coefficient identification. Apply
Theorem~\ref{thm:pure} to
\[
 M_\rho=\rho^\vee\otimes
        \bigotimes_{i=1}^h\Sym^{m_i}H^1(E_i).
\]
This is a tensor summand over $F$ of the kind in \eqref{in:tensors},
since $\rho$ then becomes trivial and the symmetrizers are defined
in characteristic zero. The distinct geometric classes in this
list have separate $\SU(2)$ factors in $N$, even when two of
the curves are conjugate over $\Q$. At least one acts through
a nontrivial irreducible symmetric power. Thus $e(M_\rho)=0$ by
the invariant comparison of Section~\ref{sec:cycles}.

As geometric Frobenius is inverse to the arithmetic class used
for $G$, the normalized trace at $v$ is
\[
  \chi_\rho(\Frob_v)\prod_{i=1}^h U_{m_i}(z_v(E_i)).
\]
Indeed the eigenvalues on the normalized plane are
$\exp(\pm i\arccos z_v(E_i))$. To remove the higher powers in
\eqref{in:powers}, use boundedness of the traces and
$\sum_{q_v\le y}\log q_v\ll_D y$. The latter bound follows by
grouping the places above each rational prime. The terms of
exponent at least two contribute $O_{D,M_\rho}(\sqrt x)$, since
the terms of exponent at least three cost
$O_{D,M_\rho}(x^{1/3}\log(2x))$. Partial summation now gives
$O(\sqrt x\log(2x))$ for the unweighted trace sum. Expand
$\one_C$ in the irreducible characters of $G$. Changing the fixed
finite exceptional set back to $S$ affects the sum by $O(1)$.
This proves \eqref{in:moments}.

For the constant product use the Chebotarev density theorem
in its prime counting form. The polynomials $U_m$ are orthonormal
for $\mu$ by the sine integral, and $U_0=1$. Products of these
polynomials span the polynomials in $h$ variables, which are
uniformly dense in the continuous functions on the cube.
Dividing the prime sums by $\pi_D(x)\sim x/\log x$ and passing
to uniform limits proves \eqref{in:law}.
\end{proof}

\section{A middle pole of order 95}\label{sec:example}

Let $t$ be a root of the polynomial below and put
\[
 f(X)=X^8+(1+432X)^2(1+37X^2),\qquad D=\Q(t),\qquad
 E/D:\quad y^2+xy=x^3+t .
\]
Let $A=\operatorname{Res}_{D/\Q}E$ be the restriction of scalars.
We use rational coefficients for cycles modulo homological equivalence.

\begin{proposition}\label{ex:middle}
The abelian variety $A$ has dimension eight and is simple over $\Q$.
None of its geometric elliptic factors is isogenous to a curve
defined over a totally real or CM field. For $A^2$ one has
\[
 -\ord_{s=9}L^S(H^{16}(A^2),s)
   =\dim_{\Q_\ell}H^{16}(A^2)(8)^{\Gamma_{\Q}}=95 .
\]
Products of divisors defined over $\Q$ span a subspace of dimension
$45$. We give a cycle $Z$ of codimension two over $\Q$ and a basis
of the quotient consisting of $50$ monomials in $Z$ and three
such divisors.
\end{proposition}

\begin{proof}
\emph{The conjugate curves.}
Write $F$ for the splitting field of $f$. The following computations
are in $\F_p[X]$. Set $r_0=X$, $r_j=r_{j-1}^p\bmod f$ and
$d_j=\deg\gcd(f,r_j-X)$. In all four rows $\gcd(f,f')=1$.
\[
\begin{array}{c|rrrr|l|l}
 p & d_1&d_2&d_3&d_4 & \text{roots in }\F_p &\text{factor degrees}\\
 \hline
  7&1&1&1&1&6&1,7\\
 11&2&2&2&2&2,6&1,1,6\\
 17&0&0&0&0&\varnothing&8\\
 37&3&5&6&5&19,28,32&1,1,1,2,3
\end{array}
\]
Indeed $d_j$ counts the roots of degree dividing $j$, and at most
one factor can have degree greater than four. Since the reductions
are separable, a Frobenius element permutes the eight roots with
the indicated cycle lengths. The row at $17$ gives transitivity
and $[D:\Q]=8$. The seven-cycle at $7$ gives double transitivity.
Cubing the permutation at $37$ gives a transposition, so its
conjugates give every transposition. Thus $\Gal(F/\Q)=S_8$.

Over $F$ we have $A_F=\prod_{i=1}^8 E_i$, where $E_i$ is obtained
by replacing $t$ by the $i$th root. The discriminant of the model
is $-t(1+432t)$, a unit since $t$ is a unit and $f(t)=0$.
At a single place of $F$ over $11$ two roots reduce to $2$ and $6$.
The traces of the two reductions over $\F_{11}$ are
\[
 a(u)=-\sum_{x\in\F_{11}}
     \left(\frac{4x^3+x^2+4u}{11}\right),\qquad
                  a(2)=2,\quad a(6)=4 .
\]
The polynomials $X^2-a(u)X+11$ have discriminants $-40$ and $-28$,
so their roots generate distinct quadratic fields. In each case
the roots have $11$-adic valuations $0$ and $1$, since their sum
is a unit and their product is $11$. Consequently their conjugate
powers remain distinct for every positive exponent, and each power
still generates the same quadratic field. A geometric isogeny
would be defined over a finite extension of $F$. At a place above
the chosen one it would identify the rational Tate modules for
$\ell\ne11$, hence the Frobenius polynomials after raising all roots
to the common residue degree over $\F_{11}$. This is impossible.
Double transitivity now gives pairwise geometric nonisogeny.
Complex multiplication would give all conjugates the same imaginary
quadratic endomorphism field. Each complex period lattice would
then span a line over that field after tensoring with $\Q$, making
the lattices commensurable after scaling. The resulting isogenies
are defined over $\Qbar$, since their kernels consist of torsion
points and the quotients have the prescribed $j$-invariants.
Thus all eight curves are non-CM.

It follows that $\End^0_{\Qbar}(A)=\Q^8$ with the permutation
action, so $\End^0_{\Q}(A)=\Q$. A proper nonzero abelian subvariety
over $\Q$ would give a nontrivial rational idempotent by taking
the complement under a polarization. This proves simplicity.
The stabilizer of the geometric isogeny class of $E_i$ is precisely
the stabilizer of its root. Any field of definition of a representative
therefore contains that root. There are no real roots, since
$f(x)>0$ for real $x$. Nor can a CM field contain a root. Complex
conjugation is central on the normal closure of a CM field, since
each embedding intertwines the CM involution with conjugation.
It would then be central on $F$, whereas it acts nontrivially
and $S_8$ has trivial centre.

\emph{Classes over the splitting field.}
Write $X_i=E_i^2$, so $(A^2)_F=\prod_i X_i$.
At a good place $v$ of $F$ let $x_i=2\cos\theta_{i,v}$ be
the normalized trace for $E_i$. By the exterior algebra formula
the polynomial of normalized traces on $H^d(X_i)$, with variable
$T$ recording $d$, is
\[
 (1+x_iT+T^2)^2
 =1+3T^2+T^4+2x_i(T+T^3)+(x_i^2-1)T^2 .
\]
Here $x_i=U_1(x_i/2)$ and $x_i^2-1=U_2(x_i/2)$.
Multiply the eight polynomials and take the coefficient of $T^{2j}$.
After subtracting $b_j=[z^j](1+3z+z^2)^8$, the prime sum of
the result is $O(\sqrt{x}\log(2x))$ by Theorem~\ref{thm:joint}
over $F$. Thus the Euler logarithm for $H^{2j}(A^2)(j)$ over $F$,
after subtraction of $b_j\log\zeta_F^S(s)$, converges locally
uniformly on $\Re s>1/2$ by partial summation and absolute
convergence of the higher prime powers. The pole at one has order
$b_j$, so Theorem~\ref{thm:tate} gives
$\dim H^{2j}(A^2)(j)^{\Gamma_F}=b_j$.

Let $O_i$ denote the origin on $E_i$. On $X_i$ take the five classes
\[
 1,\qquad D_{1i}=[O_i\times E_i],\qquad
 D_{2i}=[E_i\times O_i],\qquad D_{3i}=[\Delta_{E_i}],\qquad
 Z_i=[(O_i,O_i)] .
\]
The three divisors have self-intersection zero and pairwise
intersection one, so their intersection matrix is nonsingular.
The five classes are independent and their exterior products
over the eight factors give $b_j$ independent classes in codimension
$j$ by K\"unneth. They form a basis of the invariant space over
$F$ after extension of coefficients to $\Q_\ell$.

\emph{Descent and products.}
The group $S_8$ permutes the tensor positions without signs
because all entries have even cohomological degree. The orbit
sums therefore form a basis of the $\Gamma_\Q$-invariants. Each
is represented over $\Q$ by the trace of one representative from
$F$ divided by the size of its stabilizer.
Using pullbacks from $X_i$, put
\[
         D_a=\sum_{i=1}^8 D_{ai}\quad(1\le a\le3),
         \qquad Z=\sum_{i=1}^8 Z_i .
\]
In particular $D_1,D_2,D_3$ form a basis of the rational divisor
classes. In codimension $j$ a basis of rational classes is
\[
 D_1^{a_1}D_2^{a_2}D_3^{a_3}Z^s,\qquad
 a_1+a_2+a_3+2s=j,\qquad a_1+a_2+a_3+s\le8 ,
\]
where the exponents are nonnegative. Indeed, order orbit sums by
the number of occupied positions, those carrying a class other
than $1$. Assigning the factors of a monomial to distinct positions
gives its corresponding orbit sum with coefficient
$a_1!a_2!a_3!s!$. All other terms occupy fewer positions.
The resulting triangular matrix has nonzero diagonal.

For $j=8$ the length bound is automatic. Counting by the exponent
of $Z$ gives
\[
 \sum_{s=0}^{4}\binom{10-2s}{2}
          =45+28+15+6+1=95 .
\]
The term $s=0$ counts precisely the products of rational divisors.
The other $50$ monomials all use $Z$, although over $F$ each
$Z_i$ is itself $D_{1i}D_{2i}$. Theorem~\ref{thm:tate} over $\Q$
now gives the stated pole at $s=9$ before twisting.
\end{proof}

\end{document}